\documentclass[a4paper,11pt]{article}
\usepackage[top=26mm,bottom=27mm,left=28mm,right=28mm,headheight=22pt,headsep=8mm,footskip=12mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs,xcolor,enumitem,fancyhdr}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{libertine}
\usepackage{fix-cm}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\input{glyphtounicode}
\pdftrailerid{}
\usepackage{microtype}
\definecolor{ink}{HTML}{142F43}
\definecolor{teal}{HTML}{006560}
\definecolor{rulecol}{HTML}{90B6B2}
\usepackage{hyperref}
\hypersetup{pdftitle={Complete Integer Factorisation at the Heuristic Number Field Sieve Constant L\_N[1/3, (64/9)\textasciicircum{}(1/3)]},
pdfauthor={Adam Brown},pdfsubject={An extension of KeyBreak's multilevel descent with a Lean 4 formalisation},
colorlinks=true,linkcolor=teal,urlcolor=teal,citecolor=teal,bookmarksnumbered=true}
\newcommand{\decl}[1]{{\small\ttfamily\nolinkurl{#1}}}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=1.7em}
\allowdisplaybreaks[2]
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulecol}\leaders\hrule height .45pt\hfill}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}
  {-3ex plus -1ex minus -.2ex}{1.35ex plus .2ex}{\normalfont\Large\bfseries\color{ink}}}
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}
  {-2.4ex plus -.7ex minus -.2ex}{.85ex plus .2ex}{\normalfont\large\bfseries\color{teal}}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}

\newcommand{\code}[1]{{\small\texttt{#1}}}

\newcommand{\reader}[1]{\par\medskip\noindent{\color{teal}\sffamily\bfseries #1}\enspace}
\begin{document}
\thispagestyle{empty}
\noindent{\sffamily\small\color{teal}COMPUTATIONAL NUMBER THEORY\hfill 16 DECEMBER 2026}\par
\noindent{\color{rulecol}\rule{\linewidth}{.6pt}}\par
\vspace{3mm}
{\raggedright\color{ink}\fontsize{23}{26}\selectfont\bfseries\boldmath
Complete Integer Factorisation at the\\
Heuristic Number Field Sieve Constant\\
\(L_N[1/3, (64/9)^{1/3}]\)\par}
\vspace{2.5mm}
\noindent{\large\itshape\color{teal}An extension of KeyBreak's multilevel descent with a Lean~4 formalisation}\par
\vspace{2mm}
\noindent{\large Adam Brown}\par
\smallskip
\noindent{\small\textbf{\color{teal}Paper and Lean verification}\enspace
\url{https://github.com/Adam4224/CompleteFactorisation20261216}}\par
\vspace{3mm}
\noindent\begin{minipage}{\linewidth}\small
\textbf{\color{teal}Abstract.}
In 1993 Buhler, Lenstra and Pomerance predicted a leading coefficient of
\((64/9)^{1/3}\) for the general number field sieve (GNFS). The question of proving a bound this strong for
arbitrary inputs has remained open for more than three decades. Under the Riemann hypothesis and Dirichlet GRH,
we give an algorithm whose upper bound matches the GNFS heuristic
coefficient. It returns the complete prime factorisation of every
\(N\ge2\) almost surely and is correct whenever it halts. We extend
KeyBreak's multilevel descent by using one public ideal norm per
private sample. A symmetry of the private data gives a split with
probability at least one half on the relevant successes. The Lean
proof counts expected transitions of one fixed probabilistic multitape
machine, including failed trials, data movement and output.
\end{minipage}

\medskip
\noindent{\color{rulecol}\rule{\linewidth}{.5pt}}\par
\noindent\begin{minipage}{\linewidth}
\small\textbf{\color{teal}Safety note.}
The algorithm is impractical at cryptographic input sizes.
Our assessment of this work found no immediate threat to
public-key encryption and no obvious path from this result
to a practical attack.

\medskip
\noindent\textbf{\color{teal}AI use disclosure.}
The mathematical construction, manuscript and Lean formalisation were produced through an AI-assisted research process. I directed the process, but I do not claim mathematical understanding of the resulting proof.
\end{minipage}\par
\noindent{\color{rulecol}\rule{\linewidth}{.5pt}}
\section*{Why this coefficient matters}
Multiplying two large primes is easy. Given their product, how hard
is it to recover them? For a general integer, we must also keep
splitting any factors that turn out to be composite.

The analysis of the general number field sieve published 33 years
ago \cite{blp} gives us a precise target. Its estimate relies partly
on predictions about how often large numbers break up into small
prime factors. To prove a bound we have to justify those probabilities
for the numbers the algorithm actually produces, even after earlier
choices have restricted which numbers can occur.

KeyBreak \cite{keybreak2,keybreak3} brought a provable bound for
finding a divisor close to that target. The last gap looks small
on paper, about \(1.9431\) versus \(1.9230\). But the coefficient
sits in an exponent. A fixed gap there gives a factor in the time
estimate that grows without limit as the input grows.

Our way to close the gap begins with a choice about what to reveal.
We keep a little information about each sample private while the
rest of the algorithm looks for a useful product. This saves work
in the search. It also leaves a second way to take a square root
of the product. If the two answers agree at some prime factors of
the input and disagree at others, a greatest common divisor separates
the factors. Section~\ref{sec:strategy} illustrates the idea with
the number \(35\).

The usual heuristic analysis of GNFS itself remains open. Our
bound is for a different algorithm under the two hypotheses in
Section~\ref{sec:result}.

\clearpage
\section{The result}\label{sec:result}
Use natural logarithms, and write
\[
 H(N)=(\log N)^{1/3}(\log\log N)^{2/3},\qquad C=(64/9)^{1/3}.
\]
We use \(L_N[1/3,c]\) for \(\exp((c+o(1))H(N))\) as \(N\to\infty\). Assume RH for
the Riemann zeta function. Assume also that every zero in \(0<\Re s<1\)
of the \(L\)-function of a primitive nonprincipal Dirichlet character
has \(\Re s=1/2\). We refer to these two assumptions together as
\emph{the analytic hypotheses}.

\begin{theorem}\label{thm:main}
Under the analytic hypotheses, one fixed probabilistic multitape Turing
machine with finite control, a finite alphabet and finitely many tapes
has the following properties for each integer \(N\ge2\). Started on
the binary expansion of \(N\), low bit first, with the other tapes
blank, it halts almost surely under independent fair bits. On every
halt it restores the input, clears its work tapes and outputs a
decodable list of primes with product \(N\).

Let \(T_N\) count physical transitions up to the first halt, and set
\(T_N=\infty\) on nontermination. This time is measurable, has
finite extended expectation and is integrable after modification
on the null set of infinite runs. For each fixed input
\(1\le\E T_N<\infty\), and
\[
 \limsup_{N\to\infty}\frac{\log\max\{1,\E T_N\}}{H(N)}
 \ \le\ C.
\]
Equivalently, for each \(\eta>0\) the same machine satisfies
\(\E T_N\le\exp((C+\eta)H(N))\) for all sufficiently large \(N\).
In particular the displayed bound holds along the composite integers.
\end{theorem}

Preprocessing, tape travel,
verification, restarts, recursive splitting and writing the output are
included. There is no distribution on the integers and no claim of a
matching lower bound. Appendix~\ref{sec:interface} gives the encoding and
the correspondence with \code{OneNorm.completeFactorisation}.

\reader{What the coefficient measures}
If a subroutine takes \(\exp((a+o(1))H(N))\) steps and is called
\(\exp((b+o(1))H(N))\) times, its contribution has coefficient
at most \(a+b\). A polynomial in the input bit length contributes
zero. The proof will balance the cost of collecting rows against
that of finding a dependency among them.

\reader{Reading the proof}
For each public norm \(a_i\)
the sampler knows \(h_i\) such that \(a_i=m h_i^2\bmod N\), with the
same \(m\) throughout the trial. If public linear algebra selects
\(2j\) indices and supplies a square root of their product, the sampler
knows another root, \(m^j\prod h_i\). The public choice must leave
uncertainty about the relative signs of those roots. That is the
purpose of Lemma~\ref{ar:switch}.

The trial samples many more norms than it retains. Running a
complete descent on each one would exceed the target bound. The five screens in Section~\ref{ar:relations}
give progressively smaller populations. We bound the total cost of the survivors in Section~\ref{sec:prices}.

For a first reading, take the candidate counts and tape
bounds in the appendices as lemmas. Sections~\ref{sec:prices}
and~\ref{sec:uniform} then give the transition bound. The appendices
separate the probability estimates from the question of how far each
tape head actually moves.

\clearpage
\begingroup
\setlength{\parskip}{.5pt}
\tableofcontents
\endgroup

\begingroup\small
\section*{Three ways to read the proof}
\reader{The algorithm}
Start with the example modulo \(35\) in Section~2.
Follow a sample through Sections~3--4, then see why a trial
succeeds in Section~5.

\reader{The running time}
Read the cost table in Section~6 and the restart argument in
Section~7. Appendices~A and~F explain the coefficient and tape costs.

\reader{The formal statement}
Appendix~G explains the machine and its cost. Appendix~H credits
the sources. Appendix~I maps the proof to Lean.
\par\endgroup
\clearpage
\section*{How the proof fits together}
\phantomsection
\addcontentsline{toc}{section}{How the proof fits together}
Read downwards. Each arrow means that the next argument uses the
conclusion above it. The two central paths answer different questions
about the \emph{same} finite experiment.

\begin{center}
\begin{tikzpicture}[
    every node/.style={font=\small,align=center},
    part/.style={draw=rulecol,fill=teal!4,rounded corners=2pt,
      text width=.397\linewidth,inner sep=6pt,minimum height=16mm},
    across/.style={part,text width=.847\linewidth},
    flow/.style={-{Stealth[length=2.1mm]},line width=.65pt,draw=teal}]
\node[across] (start) at (0,0)
  {\textbf{Fix a schedule for the analysis}\quad \S2, Appendix A\\
   Choose \(k\ge15\). The machine receives no threshold for \(N\).};
\node[part] (left) at (-3.65,-2.45)
  {\textbf{Private samples}\quad \S3\\
   Count usable norms. Keep a second root hidden from the public search.};
\node[part] (right) at (3.65,-2.45)
  {\textbf{Shared field}\quad \S4, B--D\\
   Count clean candidates on one field, including its recursive calls.};
\node[across] (matrix) at (0,-4.95)
  {\textbf{From relations to a checked divisor}\quad \S\S3--5, Appendix E\\
   Retain enough rows, cancel large primes and solve with a private mark.\\
   The sign switch survives public selection of the rows.};
\node[part] (prob) at (-3.65,-7.55)
  {\textbf{Success}\quad \S5\\
   A lower bound on the mass of winning finite words.};
\node[part] (time) at (3.65,-7.55)
  {\textbf{Cost}\quad \S6, Appendix F\\
   On winning words the output is ready before the allotted cutoff.};
\node[across] (stop) at (0,-10.05)
  {\textbf{A stopped trial on a composite input}\quad \S7\\
   Combine the two bounds. A preliminary branch handles the other
   composites, and the cutoff limits the cost on every stream.};
\node[across,fill=ink!6] (endp) at (0,-12.6)
  {\textbf{One controller, all inputs}\quad \S7, Appendix G\\
   Count admission, resets and recursion. Take \mbox{\(N\to\infty\)} first,
   then \mbox{\(k\to\infty\)}, to obtain Theorem~\ref{thm:main}.};
\draw[flow] (left.north |- start.south) -- (left.north);
\draw[flow] (right.north |- start.south) -- (right.north);
\draw[flow] (left.south) -- (left.south |- matrix.north);
\draw[flow] (right.south) -- (right.south |- matrix.north);
\draw[flow] (prob.north |- matrix.south) -- (prob.north);
\draw[flow] (time.north |- matrix.south) -- (time.north);
\draw[flow] (prob.south) -- (prob.south |- stop.north);
\draw[flow] (time.south) -- (time.south |- stop.north);
\draw[flow] (stop.south) -- (endp.north);
\end{tikzpicture}
\end{center}

\reader{What remains random after a choice}
The matrix can depend on the public history. The private switch must
still work after that history is fixed. A child request can depend on
earlier values of the same polynomial. Appendix~B therefore estimates
the mass of parents that encounter exceptional children. Finally the
machine chooses when to restart from what it has seen. Section~7
justifies using fresh bits after that stopping time.

\clearpage
\section*{Notation at a glance}
\phantomsection
\addcontentsline{toc}{section}{Notation at a glance}
Logarithms are natural unless a base is shown. A letter with a field
subscript belongs to that field. Local variables in a counting argument
are reset at the start of that argument.

\newcommand{\symbolrow}[2]{\(\displaystyle #1\)& #2\\[4pt]}
\begin{center}
\begin{tabular}{@{}p{.29\linewidth}p{.655\linewidth}@{}}
\toprule
\multicolumn{2}{@{}l}{\textbf{Input, precision and growth}}\\[4pt]
\symbolrow{N,\ n_b,\ m_b}{Input, its binary length \(\ell(N)\), and \(\ell(n_b)\).}
\symbolrow{n,\lambda,D}{\(\log N,\ \log n,\ n/\lambda\), used at large \(N\).}
\symbolrow{H,\ W}{\(D^{1/3}\lambda,\ D^{2/3}\lambda\). Rates are coefficients of \(H\) in a logarithm.}
\symbolrow{k,\epsilon,\zeta}{Trial index, \(2^{-k}\), and the reserve \(\epsilon^2\).}
\symbolrow{b_*,A,c_u}{\((8/9)^{1/3}\), its downward dyadic approximation, and \(A+\epsilon\). The target is \(2b_*\).}
\symbolrow{U(a),U_u(a)}{Integer allowances of rate \(a\) using the main and auxiliary degrees respectively.}
\midrule
\multicolumn{2}{@{}l}{\textbf{Sampling and descent}}\\[4pt]
\symbolrow{\mathcal C,K_N}{Class group of \(\mathbb Z[\sqrt{-3N}]\) and size of the kernel of its squaring map.}
\symbolrow{I,T_i,J_i}{Shared class, private draw and reduced public representative of \(IT_i^2\).}
\symbolrow{m,a_i,h_i}{Shared norm, public norm and private scalar satisfying \mbox{\(a_i\equiv m h_i^2\bmod N\)}.}
\symbolrow{y_j,k_j,\mathcal W_j}{Screen cutoff, distinct-prime quota and permitted window, \(1\le j\le5\).}
\symbolrow{B_A,B_R}{Common base cutoff and larger rational cutoff in the main field.}
\symbolrow{Y_i,V_i}{Main parent cutoff and search width at level \(i\). The child cutoff is \(Y_{i+1}\).}
\symbolrow{F,f,\alpha_f}{Homogeneous polynomial, \(F(X,1)\) and a root in the number field.}
\symbolrow{Q,r_f,G}{Sampling prime, offset and linear form \(QX-r_fY\).}
\symbolrow{\Omega,\mathcal R,Z,C}{All points, rationally eligible points, number of smooth points and number of clean points in a local search.}
\midrule
\multicolumn{2}{@{}l}{\textbf{Time and probability}}\\[4pt]
\symbolrow{P_k,F_k(N)}{Trial rate allowance and integer deadline in stack instructions.}
\symbolrow{x_k(N),q_N}{Success lower bound given admission at a fixed late index, and unconditional success probability per attempt at a composite node.}
\symbolrow{T_N}{Physical transitions to first halt, infinite on nontermination.}
\bottomrule
\end{tabular}
\end{center}

\clearpage
\linespread{1.115}\selectfont
\setlength{\parskip}{3pt plus .4pt minus .4pt}
\setlength{\jot}{5pt}
\section{How the algorithm obtains a split}\label{sec:strategy}
A congruence of squares may fail to factor \(N\) because the roots
agree up to a single global sign. This is the distinction between the
two tasks in \cite[Theorems 2.1 and 2.3]{leeVenkatesan}. For example,
\(1^2=34^2\bmod 35\) gives only trivial gcds, whereas
\(1^2=6^2\bmod35\) gives \(5\) and \(7\). The second pair has the
same sign at one prime and opposite signs at the other.

\paragraph{Two ideal classes giving the same public data.}
Keep \(N=35\) and work in \(\mathbb Z[\theta]\), where
\(\theta^2=-105\). Write \((a,b)\) for the ideal generated by
\(a,b\), and \((a)\) for a principal ideal. Take
\[
 I=(2,1+\theta),\qquad T=(11,4+\theta).
\]
Their indices are \(2\) and \(11\). The associated forms
\((2,2,53)\) and \((11,8,11)\) are primitive and reduced with the
boundary convention in Section~\ref{ar:relations}.

The reason the public data can coincide is that \(T^2\) is principal.
Indeed,
\begin{align*}
 T^2&=(121,11(4+\theta),(4+\theta)^2)\\
    &=(4+\theta)(4-\theta,11,4+\theta)=(4+\theta).
\end{align*}
Here \(121=(4+\theta)(4-\theta)\). The ideal in the second line
after the principal factor contains both \(8\) and \(11\), hence \(1\).

Use the identity class in the first slot and \(T\) in the second.
The first product already equals \(I\). Multiplying the second
product \(IT^2\) by \(1/(4+\theta)\) reduces it to the same \(I\).
Thus both public norms are \(2\). To obtain the private scalars,
evaluate each multiplier at \(\theta=0\) modulo \(35\) and
multiply by the index of the slot ideal. This gives
\[
 h_1=1,\qquad h_2=\frac{11}{4}\equiv29\pmod{35}.
\]
The public product \(4\) has root \(2\). The private root is
\(2h_1h_2\equiv23\pmod{35}\). These roots agree modulo \(7\)
and have opposite signs modulo \(5\), so
\[
                  \gcd(23-2,35)=7.
\]
Using the identity class twice would give the same two public
ideals and private root \(2\). This example illustrates the
class calculation alone, without applying a large-input estimate
to \(35\).

\paragraph{Choosing the dependency.}
Our aim is to prevent the public choice of a dependency from
determining that relative sign. We use the class group of a quadratic
order to put a second root behind each public relation. This draws on
class group factorisation \cite{schnorrLenstra,lp92} and on private
roots in \cite{nielsen,cogentic}. Multiplication by a suitable
two-torsion class changes the signs at a prescribed coprime
decomposition of \(N\) while fixing the data on which the public
search depends. The algorithm need never know that decomposition.

The second ingredient is a multilevel descent as in
\cite{keybreak2,keybreak3}. Each accepted row has a single public
norm to descend. In particular there is no simultaneous smoothness
cost for a second independently sampled private norm. Inside a
descent box the rational and algebraic cofactor tests still both
contribute to the running time.

The bound \(1.943136523798923759\) in
\cite[Theorem 1.1]{keybreak3} concerns a verified proper divisor.
The lower bound in its Theorem 1.2 concerns the two-completion
model of Definition 7.1. Section~\ref{ar:relations} identifies the
change to that model. Our coefficient coincides with the familiar heuristic value
for the general number field sieve \cite{blp}. Here the probability
estimates are conditional on the two stated analytic hypotheses.

\subsection{Order of the random choices}
The following description is for a composite input. The machine
tests primality at each node. A scheduler, described in
Section~\ref{sec:uniform}, selects a numerical precision and sometimes
declines to start a trial. Once admitted, the trial chooses between
two branches by a fresh fair bit.
\begin{enumerate}
\item The preliminary branch looks for a perfect power, a small
divisor or a split by a bounded genus-two calculation
\cite{lpp1,lpp2}. This covers
the inputs on which the main estimates need not hold.
\item The main branch fixes one main polynomial, a pool of auxiliary
polynomials and the square tests for all of them. It samples one
shared class. Successive private draws then supply public norms.
\item On the main branch each norm passes through a succession of
screens. The survivors give rise to descent requests. Each completed
row is recorded in order. A public search supplies one pivot for
each distinct high rational prime that the retained rows require.
\item A fresh random mark specifies a row to include in a dependency.
The algorithm reconstructs the public root, combines the private
records for the selected rows and tests a gcd. A checked proper
divisor found earlier also ends the search.
\end{enumerate}
The first item is an alternative to the last three. In particular the
machine need not decide that \(N\) has no small factor. Every proposed
split is checked before it is passed to the recursion.

One main polynomial serves every window and every level of its
descent. The auxiliary pool eliminates large rational correction primes.
It is sampled before the requests are known. Descendants of any one
request stay in its field. The number of independent auxiliary
polynomials is the input bit length. They are data on a fixed
collection of tapes.

\subsection{Scales and the two limits}
Write \(\ell(v)=1+\lfloor\log_2 v\rfloor\) for \(v>0\),
\(n_b=\ell(N)\), \(m_b=\ell(n_b)\), \(n=\log N\),
\(\lambda=\log n\), \(D=n/\lambda\), \(H=D^{1/3}\lambda\) and
\(W=D^{2/3}\lambda\). We say a nonnegative cost has \emph{rate at most}
\(a\) when for every \(\nu>0\) it is eventually at most
\(\exp((a+\nu)H)\), uniformly in the specified histories. Products
add rates, and sums of a fixed number of costs take their maximum.
In particular \(\operatorname{poly}(n_b)\) has rate zero.

Fix an integer \(k\ge15\) for the analysis. Put
\[
 b_*=(8/9)^{1/3},\quad \epsilon=2^{-k},\quad
 A=2^{-(3k+1)}\lfloor 2^{3k+1}b_*\rfloor,\quad
 \zeta=\epsilon^2,\quad c_u=A+\epsilon .
\]
The main degree parameter is \(\delta=.83\), the auxiliary one
\(\delta_u=3A/2\). Put \(x=.718\), \(\kappa=x/\delta\) and \(R=1024\).

The actual degrees \(d,d_u\) are the least odd integers at least
three whose cubes times \(m_b\) reach \(\delta^3 n_b,\delta_u^3 n_b\),
respectively. Write \(t=d m_b,\ t_u=d_u m_b\). For a coefficient \(a\)
use the integer allowance
\[
 U(a)=2^{\lceil at/\delta\rceil},\qquad
 U_u(a)=2^{\lceil at_u/\delta_u\rceil}.
\]
Both have logarithm \((a+o(1))H\) since
\(d\sim\delta D^{1/3}\) and \(t\log2\sim\delta H\), and likewise
for the auxiliary degree. We use the \emph{same integer}
\(B_A=U(A)\) at the foot of both descents. Put \(B_R=U(R)\) and
\[
 e_0=\left\lfloor\frac{n_b-5}{2\lceil\kappa d\rceil}\right\rfloor-1,
 \qquad Y_0=2^{e_0},\qquad \log Y_0\sim W/(2x).
\]
The displayed arithmetic describes sufficiently large inputs.
Appendix~\ref{sec:schedule} gives the remaining widths and cutoffs.

We take \(N\to\infty\) at fixed \(k\). Only after bounding the
limsup for the \emph{same machine} do we let \(k\) grow. No bound
on the threshold for a given \(k\) is needed to run the machine.

\section{One public norm and a private square root}\label{ar:relations}

Fix the schedule index \(k\ge15\). In the main argument \(N\) is odd,
has at least two distinct prime factors and is \emph{rough}, meaning
that no prime through \(Y_0\) divides it. In particular \(3\nmid N\)
for large \(N\). The analysis may choose \(N=uv\) with \(u,v>2\) and
\(\gcd(u,3v)=1\), for example by taking the full power of one prime
for \(u\). This choice will define a permutation of random inputs.
The algorithm has no access to it.

\subsection{The class experiment}

Put \(\theta^2=-3N\), \(\mathcal O=\mathbb Z[\theta]\) and
\(\mathcal C=\operatorname{Pic}(\mathcal O)\), using invertible ideals.
We use the correspondence with primitive positive definite forms of
discriminant \(-12N\) as in the class group method
\cite{schnorrLenstra,lp92}. For the correspondence see
\cite[Theorem~7.7]{cox}. We use the conjugate of Cox's ideal,
so that the middle coefficient \(2r\) gives the generator
\(r+\theta\). Denote an ideal index by \(\mathrm N\).
In each class take the reduced representative \((a,r+\theta)\)
with form \((a,2r,c)\), \(ac=r^2+3N\), \(|2r|\le a\le c\),
taking a nonnegative middle coefficient at either equality.
In particular \(a\le2\sqrt N\).

The product with the conjugate is
\(a\mathcal O\). Indeed, after division by \(a\) the generators include
\(a,r+\theta,r-\theta,c\), which generate the unit ideal by
primitivity. Removing integer content extends this identity to all
integral invertible ideals.

We first analyse an idealised experiment on finite sets. In it
\(I\) is a shared uniform class, and \(T_i\) are independent uniform
classes, one per raw slot, independent also of \(I\). We use the same
letters for their canonical representatives, and put \(m=\mathrm N I\).
The bounded bit sampler below compares masses with this experiment. For each slot reduce
\[
 J_i=(\gamma_i) I T_i^2,\qquad a_i=\mathrm N J_i.
\]
The public search sees \(J_i\) and uses just \(a_i\) for the relation.
The private calculation keeps
\[
 h_i=\operatorname{ev}(\gamma_i)\mathrm N T_i,\qquad
 a_i\equiv m h_i^2\pmod N.                                      \tag{1}\label{ar:h}
\]
Here evaluation sends \(\theta\) to zero modulo \(N\), hence agrees
on conjugates. For \(L=IT_i^2\) the containment
\(\gamma_i\mathrm N(L)\mathcal O=J_i\overline L\subseteq\mathcal O\)
supplies a denominator. Taking norms proves \eqref{ar:h}.

The machine checks the norm gcds first. A nonunit reduced norm
already gives a proper factor for \(N>4\).

For polynomial-time reduction and composition of forms see
\cite{lagariasForms}. We also need the multiplier of the reduction. Each unimodular
change of basis records the new first basis vector \(z\), and
multiplication by \(\bar z/\mathrm N(L)\) normalises its first
generator to \(\mathrm N(z)/\mathrm N(L)\). Integer contents are
accounted for separately. These operations involve only quadratic
lattices of polynomial bit size.

KeyBreak II \cite[Theorem~G.10]{keybreak2} conditions on a published
square of a uniform unit. Here the published object is a reduced
ideal, and all the slots share \(I\). We prove the required
conditional probability by changing a single \(T_i\).

\begin{lemma}[Private switch]\label{ar:switch}
Suppose the public procedure, from the endpoints and independent
coins, chooses a nonempty even set \(S\) of distinct slots and a unit
\(w\) with \(w^2=\prod_{i\in S}a_i\bmod N\). On the corresponding
uniform class fibre the comparison
\[
 \gcd\left(N,w-m^{|S|/2}\prod_{i\in S}h_i\right)
\]
or an earlier norm gcd gives a proper divisor with probability at least
\(1/2\).
\end{lemma}
\begin{proof}
Fix the entire public transcript in a virtual execution which continues
past private gcds. Select one index in \(S\), for instance its
least element.

\emph{Choice of representative.}
Every class admits a representative of norm prime
to \(N\). For a primitive representative as above choose \(j\) avoiding
the roots of \(aj^2+2rj+c\) modulo each \(p\mid N\), possible by
primitivity and the Chinese remainder theorem. With \(z=aj+r+\theta\),
the equivalent integral ideal \((\bar z/a)T\) has this norm.
Changing unit representatives by a scalar \(\lambda\) changes the
multiplier by \(\lambda^{-2}\) up to sign and the norm by
\(\lambda\bar\lambda\), preserving \(h_i\) up to sign.

\emph{Translation in the selected slot.}
Set
\[
 U=(u+\theta,-3v+\theta),\qquad g=u-3v+2\theta .
\]
The determinant of the two generators in the basis \(1,\theta\)
is \(u+3v\). Using \(\theta^2=-3uv\) gives
\begin{align*}
 (u+\theta)^2 &= ug,\\
 (u+\theta)(-3v+\theta)&=\theta g,\\
 (-3v+\theta)^2&=-3vg.
\end{align*}
Since \(\gcd(u,3v)=1\), the three products generate \((g)\).
Thus \(U^2=(g)\), which also proves invertibility in the order
being used.

Multiplying \(T_i\) by \(U\) permutes the fibre and fixes every
reduced endpoint. The multiplier acquires a factor \(1/g\) and
the norm a factor \(u+3v\). Up to a global sign the private root
therefore changes by
\[
 \frac{u+3v}{u-3v}\equiv
 \begin{cases}
 -1\pmod u,\\
 +1\pmod v .
 \end{cases}
\]
Both numerator and denominator are units modulo \(N\).

\emph{Pairing failures with successes.}
A failed gcd of two unit roots implies that the roots are equal or
opposite globally, since an invertible difference annihilates the
sum. The translate of every failure therefore succeeds. If a real
execution stops earlier at a proper factor it already succeeds.
This injection avoids any conditioning on survival of private tests.
\end{proof}

\subsection{Generating classes without knowing the class number}

Let \(L=\lfloor2\sqrt N\rfloor\), \(b=\lceil\log_2 L\rceil\), and
\(W(a)=\sum_{d^2\mid a}d\,\tau(a/d^2)\). There are at most \(4W(a)\)
roots of \(r^2=-3N\bmod a\). At an odd prime power \(p^h\) a zero
right side has \(p^{\lfloor h/2\rfloor}\) roots, and valuation
\(2t<h\) gives at most \(2p^t\) by unit lifting. The odd right side
at 2 gives at most four. These rules also count and unrank roots
exactly from factored \(a\), by lifting and Chinese remaindering.
For odd primes we find the initial unit root by the
Tonelli--Shanks algorithm \cite{tonelli,shanks}.

Choose uniformly a pair \(i,j\ge0\) with \(2i+j\le b\), then integers
in the rectangle
\[
 2^i\le d<2^{i+1},\quad 2^j\le s<2^{j+1},\quad
 1\le t\le2^{b-2i-j},\quad 1\le h\le2^{i+1}.
\]
Each rectangle has volume \(2^{b+1}\). Require \(h\le d\) and
\(a=d^2st\le L\). Exactly \(W(a)\) tuples survive for this \(a\).
Thin by the number of roots divided by \(4W(a)\), choose one root
uniformly and keep only canonical primitive forms. Every class now has
the same mass.

For the factored draws we start Kalai's descending
chain \cite[pp.~287--289]{kalai} at the interval upper bound \(B\), choosing uniformly
from \(1\) through the current bound until reaching 1. Retain the
prime entries. Summing the geometric series of repeated visits at each
integer \(j\ge2\) gives prime multiplicities with law
\((1-1/p)p^{-h}\). The product \(a\le B\) thus has mass proportional
to \(1/a\) before thinning by \(a/B\). Reject outside a requested
dyadic interval.

There are \(\gg L/\log L\) canonical pairs already from split primes
between \(\lfloor L/4\rfloor\) and twice that integer, by the
quadratic character estimate under the stated hypotheses. In particular the
ideal proposal has acceptance probability at least
\(1/(448(b+1)^3)\) eventually. We need a relative estimate for
each class. A small absolute probability of running out of bits
might otherwise be larger than the event we wish to keep.

\paragraph{Finite sampling limits.}
Let \(R_c\) count the raw slots plus the shared draw, as specified
in Section~\ref{sec:prices}. Put
\[
 s=2+\ell(R_c)+\ell(19+4b),\quad e=2^{-s},\quad
 g=1-e,\quad U_0=2^{b+1}.
\]
The sampler uses the following finite limits. A block for drawing
an index is one fresh binary proposal of the appropriate width.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Operation & Limit\\
\midrule
Visits in a descending chain & \(v=(2\ell(U_0)+s)\,2(2+\ell(U_0))\)\\
Blocks for an index & \(\ell(v+1)+s\)\\
Attempts for a factored interval & \(4(s+1)(b+2)^4\)\\
Trials in the local root routine & \(s\)\\
Proposals for one class & \(896(s+1)(b+1)^3\)\\
\bottomrule
\end{tabular}
\end{center}

To see how the losses combine, put \(D_b=2^{b+1}\#\{(i,j)\in
\mathbb N^2:2i+j\le b\}\). The ideal mass for one class is
\(1/(4D_b)\). We compare the actual mass with it in three steps.

\begin{enumerate}
\item \emph{Factored intervals.}
For the descending chain started at \(B\le U_0\), the retained
mass of a specified \(1\le k'\le B\), before interval rejection, lies
between \(g^2 c_B/B\) and \(c_B/B\), where
\(c_B=\prod_{p\le B}(1-1/p)\) over primes.

The expected number of draws to reach one is bounded by
\(1+\sum_{j=2}^B1/(j-1)\), by summing the mean visits of each
integer. Markov's inequality, restarted at the current bound after
each block of \(2(2+\ell(U_0))\) visits, bounds the chance of a
long chain by \(2^{-2\ell(U_0)-s}\le e c_B/B\).
Here \(c_B\ge 1/B\) follows by including the composite factors
in the product. The other loss is at most a fraction \(e\)
on each retained path, since at most \(v+1\) index calls are
needed and each has failure at most \(2^{-\ell(v+1)-s}\).

For a requested interval of length \(J\ge B/2\), sum these
inequalities over the interval and normalise by the success
probability of one attempt. The elementary bound
\(c_B\ge (b+2)^{-4}\) for \(B\le2^{b+1}\) suffices for the
retry count above. For \(B\ge4\), put \(\rho=1/\log B\) and compare the
reciprocal product with the Euler product at \(1+\rho\).
The logarithmic difference is at most
\[
 \sum_{p\le B}\frac{1-p^{-\rho}}{p-1}
 \le 2\rho\sum_{p\le B}\frac{\log p}{p}
 \le 2\rho(\log B+\log 4)\le4.
\]
For the penultimate inequality use
\(\sum_{p\le B}\lfloor B/p\rfloor\log p\le\log(B!)\) and
\(\sum_{p\le B}\log p\le B\log4\), the latter by the central
binomial coefficient bound. Hence \(c_B^{-1}\le
\exp(4)(1+\log B)\le(b+2)^4\) for \(b\ge3\). For smaller \(B\)
use \(c_B\ge1/B\).

The probability of hitting the requested
interval in one trial is at least \(g^2c_B/2\). The failure
probability after all retries is thus at most \(e\). The mass of a specified
output is between \(g^3/J\) and \(g^{-2}/J\).

\item \emph{Rectangles and roots.}
Three factored intervals and the two uniform indices for the
rectangle and the height give factors \(g^{11}\) and \(g^{-6}\)
around the ideal leading-coefficient mass \(W(a)/D_b\). The local
root phase contributes at most \(1/(4W(a))\) for a specified
canonical form and at least \(g^{b+1}(1-3e)^b/(4W(a))\).
Here there are at most \(b\) prime powers. At each one the local
table has at most two bounded index failures and one root-search
failure, each of probability at most \(e\). The remaining factors of \(g\)
account for choosing the local roots and the thinning index.

\item \emph{Outer rejection.}
Relative to \(1/(4D_b)\), every class therefore has lower and
upper factors \(g^{12+b}(1-3e)^b\) and \(g^{-6}\).
Their ratio is at least \(1-(18+4b)e\) by Bernoulli's inequality.
In particular the bounded proposal retains at least half of the
ideal total mass. The outer cap then leaves failure probability
at most \(e\), using \((1-p)^r\le\exp(-pr)\).
\end{enumerate}
The returned mass of each class is at least
\((1-(19+4b)e)/|\mathcal C|\). Multiplying over \(R_c\) draws
loses at most \(R_c(19+4b)e\le1/4\). A stopped reader satisfies
the same lower comparison by conditioning in order on the draws
it actually reaches. In particular the factor \(3/4\) applies to
the mass of any specified coset, however small.

\subsection{Five windows and the cost of surviving a prefix}

KeyBreak II \cite[Sections F.2--F.4]{keybreak2} counts products
from dyadic prime intervals and bounds the number left after
partial screening. We use that counting method for a single norm.
In units of \(\tfrac12\log N\), its five prescribed shares sum to
one. The schedule in \cite[Definition~7.1]{keybreak3} has two
completions with total mass two.

Write \(n_b=\ell(N)\), \(m_b=\ell(n_b)\),
\(x_b=\lfloor(n_b-1)/2\rfloor-2\), \(X=2^{x_b}\).
For \(j=1,\ldots,5\) put \(t_j=j/6,\ z_j=j^2/55\) and
\[
 e'_j=\lfloor t_j^2e_0\rfloor,\quad y_j=2^{e'_j},\quad
 k_j=\left\lceil(1+1/m_b)z_jx_b/e'_j\right\rceil,\quad
 c_j=\lfloor z_jx_b/k_j\rfloor,\quad w_j=\lfloor e'_j/m_b^2\rfloor.
\]
The window comprises \((2^{h-1},2^h]\) for \(|h-c_j|\le w_j\).
Eventually these disjoint windows lie in \((\sqrt{y_j},y_j]\)
respectively.
\paragraph{Screen quotas and the final factorisation check.}
Write \(\mathcal W_j\) for the primes in window \(j\). Start with
the empty list and residual \(a\), the public norm. At screen \(j\)
the machine first tries to extract factors through
\(\min(B_A,y_j)\) and then through \(y_j\) on the residual.
These passes use the two extraction routines in
Appendix~\ref{ar:recognition}, following
\cite[Section~E.2]{keybreak3}. The machine appends the verified pairs \((p,e)\) from both reports. If
\(F_j\) is the accumulated list and \(r_j\) the residual, the
invariant and the test for proceeding are
\[
 a=r_j\prod_{(p,e)\in F_j}p^e,\qquad
 \#\{p\in\mathcal W_j:\exists e,\ (p,e)\in F_j\}\ge k_j .
\]
The set counts a repeated prime once. The list keeps its entire
multiplicity. The invariant remains true if the extraction misses
a prime, because its contribution stays in the residual.

Passing five count tests still leaves two checks before the machine
can launch the descent. It requires
\[
 \prod_{(p,e)\in F_5}p^e=a
 \quad\text{and}\quad
 \forall (p,e)\in F_5,\quad p\in\bigcup_{j=1}^5\mathcal W_j .
\]
An unextracted factor violates the first test. A reported prime
outside all five windows violates the second. Either failure discards
the slot. Every reached screen uses a visit, including the last
one on rejection. A discarded slot consumes no launch.

Extra primes within
the windows are allowed and their multiplicities enter the row.
Thus every issued source has a prescribed route. The lower count
below uses only a subset of the accepted inputs, with exactly the
specified distinct primes. The upper count must allow all the extra
factors because it bounds visits even on slots eventually discarded.

Call a window prime usable if it passes the numerical goodness
requirement of Section~\ref{ar:recognition} and its source search
has the supply proved in Section~\ref{ar:counts}. Set
\[
 s_j=xz_j/(3t_j^2)=1077/6875,\qquad S_i=\sum_{j\le i}s_j,\qquad
 K_N=|\ker(T\mapsto T^2:\mathcal C\longrightarrow\mathcal C)|.
\]

\begin{lemma}\label{ar:private}
If at least three quarters of the primes in each band are usable,
some coset of \(\mathcal C^2\) contains a fraction
\(\ge\exp(-(S_5+o(1))H)\) of usable products among its classes.
In every coset the probability of passing the first \(i\) screens
is at most \(\exp((-S_i+o(1))H)\). Also \(\log K_N=o(H)\).
\end{lemma}
\begin{proof}
\emph{Split primes in a band.}
Uniformly in the bands the split proportion is \(1/2+o(1)\), by
the prime number theorem and the character sum for \(-12N\)
in each band \((Z/2,Z]\). Indeed quadratic reciprocity gives the
nonprincipal character of discriminant \(-12N\). Its value at
\(-1\) is \(-1\). On removing prime powers and primes dividing
\(12N\), the weighted split sum is
\(Z/4+O(Z^{3/5}\log^2(12NZ))\) by the same shifted prime sum
as in Section~\ref{ar:recognition} applied to the inducing
character. This error is uniform since \(\log Z\gg W\).

Since at most a quarter of the primes are unusable, at least a
proportion \(1/4-o(1)\) are both split and usable.

\emph{Products of the required size.}
Choose \(k_j\) ordered bands with offsets summing to zero. Their number is at least
\[
 \frac{(2w_j+1)^{k_j}}{2k_jw_j+1}.
\]
There are \(2k_jw_j+1\) possible sums and the central sum is the
most frequent. Indeed convolution
with the indicator of a symmetric integer interval preserves symmetry
and decrease away from zero, as is seen by subtracting adjacent sums.
Each band supplies \(\gg2^h/e'_j\) split usable primes even after
deleting earlier choices. Divide by \(k_j!\) to forget order.
The powers of two contribute between \(X^{z_j}2^{-k_j}\) and
\(X^{z_j}\).

The offset count cancels the denominator loss up to
\(\exp(O(k_j\log m_b+\log(k_jw_j+1)))=\exp(o(H))\).
Each product \(a\le X\) gives a reduced primitive form by choosing
one root at each prime and centring the combined root. Distinct norms
give distinct forms. The loss from forgetting the order is
\[
 \log(k_j!)\sim k_j\log k_j
 \sim \frac{xz_j}{3t_j^2}D^{1/3}\log D\sim s_j H ,
\]
since \(k_j\sim xz_jD^{1/3}/t_j^2\) and \(\log D\sim\lambda\).

\paragraph{Upper bound after the first \(i\) screens.}
The lower bound has used squarefree norms made entirely of window
primes. That restriction would be wrong for the upper bound.
A norm that passes the first \(i\) tests may still contain a
large arbitrary factor. Choose \(k_j\) witnesses from each passed
window, write \(d\) for their squarefree product and write \(a=dm\).
We impose no further condition on \(m\).

Let \(r(u)\) count roots of \(-3N\) modulo \(u\). A witness prime
is odd and prime to \(3N\) by roughness and the window bounds.
There are at most two choices for a root modulo such a prime
and a root lifts uniquely if the prime is already present.
Consequently \(r(dm)\le 2^{\omega(d)}r(m)\) even when \((m,d)>1\).
The cost of allowing the residual \(m\) is controlled by
\begin{align*}
 \sum_{m\le U}r(m)
 &\le 4\sum_{z\le\sqrt U}z\sum_{t\le U/z^2}\tau(t)\\
 &\le 4 U(1+\log U)\sum_{z\le\sqrt U}\frac1z
 \ll U(1+\log U)^2.
\end{align*}
Use \(U=L/d\) and sum over the unordered witness sets.

Overcounting
a norm with several possible sets is harmless. The resulting upper
bound on the number of forms is
\[
 \ll L(1+\log L)^2
 \prod_{j\le i}\frac{1}{k_j!}
      \left(\sum_{p\in\mathcal W_j}\frac{2}{p}\right)^{k_j}
 \le L\exp((-S_i+o(1))H).
\]
Here \(\sum_{\sqrt y<p\le y}1/p=O(1)\) by partial summation, and
\(\sum_{j\le i}k_j=o(H)\). The factorial saving thus holds
on prefixes without a claim about the untested cofactor.
In particular \(|\mathcal C|\) lies between \(L/\operatorname{poly}(n_b)\)
and \(L\operatorname{poly}(n_b)\).

\paragraph{Passing from counts to probabilities.}
The number of cosets equals \(K_N\) by the homomorphism theorem. An ambiguous reduced form
\((a,b,c)\) equals its inverse after reduction, so \(b=0\),
\(|b|=a\), or \(a=c\). The corresponding products
\(4ac,a(4c-a),(2a-b)(2a+b)\) equal \(12N\), giving
\(K_N\ll\tau(12N)\). Roughness gives
\(\log\tau(12N)\ll 1+\log N/\log Y_0=o(H)\).

Dividing the upper bound by \(|\mathcal C|/K_N\) proves the
prefix estimate in each coset. The lower count gives at least
\(X\exp(-(S_5+o(1))H)\) usable classes overall. Since \(X\asymp L\),
averaging over equal-sized cosets gives the stated lower fraction
in at least one of them.
\end{proof}

\clearpage
\section{Relations in a fixed field}\label{ar:descent}

\subsection{The polynomial and the two evaluations}

All five windows, every private row and every one of their main
descendants use a \emph{single} random polynomial. There is a separate
public task of eliminating rational primes above \(B_A\). For this task
the algorithm prepares \(n_b\) independent auxiliary polynomials in
advance. A pivot attempt and all its descendants use one of these.
No field is redrawn inside a descent. The two evaluations follow
the number field sieve \cite{blp}. For the random polynomial and
coefficient distribution we adapt \cite[Section~B.2]{keybreak2}
and \cite[Section~A.2]{keybreak3}.

Use the scheduled odd degree \(d_f\) and
\(M=\lfloor N^{1/d_f}\rfloor\) of the field in question.
Draw a uniform prime \(3M/4<Q\le M\) and independently a uniform
integer \(M/2<r_f\le3M/4\). Put \(G(X,Y)=QX-r_fY\).
Starting at \(z=N\), for \(i=d_f,\ldots,1\) take the centred residue
\(c_i=z r_f^{-i}\bmod Q\) and replace \(z\) by
\((z-c_ir_f^i)/Q\). Set \(c_0=z\). Then
\(C=\sum c_i X^iY^{d_f-i}\) takes value \(N\) at \((r_f,Q)\).

To force irreducibility choose a monic binary irreducible of degree
\(d_f\) by ordered enumeration and homogenise it to \(B\).
The irreducibility test uses Frobenius powers and polynomial
gcds \cite{gathenPanario}. Both
\(B\) and \(C\) have value one at \((r_f,Q)\) modulo 2.
Lift \((B-C)/G\bmod 2\) coefficient by coefficient to a binary
form \(E\) with digits 0 and 1. Use
\[
 F_0=C+GE,\qquad
 F=F_0+2G\sum_{i=0}^{d_f-1} Z_i X^iY^{d_f-1-i},\qquad f(X)=F(X,1).
\]
The independent coefficients have comparison weights
\(\exp(-\pi Z_i^2/\sigma_f^2)\) on \(\mathbb Z\), with
\(\sigma_f=V_0^2 n_b^{10}\) in the main field and
\(2^{\lceil\sqrt{n_b}\rceil}\) in an auxiliary field.
Section~\ref{ar:counts} accounts for the bounded implementation.

The leading coefficient \(a_f\) is odd. The content divides \(N\),
and the coefficient sizes are \(<N\) on the bounded support, so
nontrivial content gives a factor. On continuation \(f\) is
irreducible by reduction modulo 2. Put
\[
 K_f=\mathbb Q(\alpha_f),\quad f(\alpha_f)=0,\quad
 m_f=r_f/Q\bmod N,\quad D_f=a_f\operatorname{disc}(f).
\]
The map sending \(\alpha_f\) to \(m_f\) is defined on
\(\mathbb Z[1/a_f,\alpha_f]\) after the unit tests, since
\(Q^{d_f}f(m_f)=0\bmod N\).

Check \(Q,a_f,f'(m_f)\) against
\(N\). The derivative varies by \(2Q\) when the constant perturbation
coordinate increases by one. At most one value on its support can
make the gcd equal \(N\). The probability of this loss is
\(O(1/\sigma_f)\) plus the sampling error. Proper gcds count as
wins. We need no coprimality assumption on \(D_f\) and \(N\).

\subsection{One search and its children}

We adapt the lattice sampling and local search of
\cite[Section~D.1]{keybreak2}. There are two kinds of request. The five windows enter at main
levels \(4,2,1,0,0\), respectively. A source prescribes a rational prime \(p\)
and uses \(l=p,\ s=r_f/Q\bmod p\). An internal request prescribes
a prime \(l\) and a root \(s\) of \(f\bmod l\). At the scheduled
width \(V\) sample integer pairs in
\[
 V/2<b\le3V/4,\quad l\nmid b,\quad a=sb+lz,\quad
 MV/16\le r_fb-Qa\le MV/8 .
\]
The strip forces \(0<a<V\).

To sample uniformly let \(L,U\) denote
its rounded lower and upper endpoints. For given \(b\) the number
of choices is
\[
 \left\lfloor\frac{(r_f-Qs)b-L}{Ql}\right\rfloor-
 \left\lfloor\frac{(r_f-Qs)b-U-1}{Ql}\right\rfloor .
\]
Prefix sums subtract multiples of \(l\) by substitution.
For \(S(h,m,a,c)=\sum_{0\le i<h}\lfloor(ai+c)/m\rfloor\), first
remove integer quotients from \(a,c\). For \(0<a<m,0\le c<m\),
counting horizontal levels in reverse gives
\(S(h,m,a,c)=S(\lfloor(ah+c)/m\rfloor,a,m,(ah+c)\bmod m)\).
The case \(a=0\) after reduction gives zero.

The Euclidean algorithm
therefore permits binary unranking in polynomial time. Draw the
shortest binary rank covering the population, rejecting excess ranks.
Every point has the same mass and the total valid mass is at least
half for a nonempty strip.

Require \(b\) prime and \(\gcd(a,b)=1\). At a source verify the
complete factorisation of \(v=-G(a,b)/p\) through the rational bound
\(B_R\) in the main field or \(B_A\) in an auxiliary field. Internally
use \(-G(a,b)\) with the same respective bounds.

Only then test
\(|F(a,b)|\) at a source or \(|F(a,b)|/l\) internally through the
child cutoff \(y\). Check exact division, positivity and complete
factorisation in each test. A verified candidate supplies the element
\(\xi=a-b\alpha_f\), with evaluation \(G(a,b)/Q\) and norm
\(F(a,b)/a_f\). Consequently the three records, written in modular
notation, are
\[
 \begin{array}{ll}
 p=(-Q/v)\xi &\text{main source},\\
 1=(Q/G(a,b))\xi &\text{internal},\\
 1=(-Q/(pv))\xi &\text{auxiliary source}.
 \end{array}                                                    \tag{2}\label{ar:rows}
\]
Denominators are tested units. Store the signed rational exponents
and the individual field occurrences.

For the prime labels we use the local calculation of
\cite[Lemma~G.1]{keybreak2}. For \(q\nmid D_f\) dividing \(F(a,b)\), primitivity gives \(q\nmid b\).
Away from \(D_f\) the power order is maximal locally and unramified,
as follows by scaling to the integral generator \(a_f\alpha_f\) and
using its discriminant. Exactly one prime ideal can divide \(\xi\),
the degree-one prime labelled by \(a/b\bmod q\). Its valuation is
\(v_q(F(a,b))\) by the norm formula.

For an active internal parent
\(l>y\) this valuation is exactly one at the required label. Each
odd good label above base is therefore cancelled by multiplying in
one child record. A label already below the next cutoff can pass to
the next level unchanged.

Bad primes are terminal and are recognised
by testing divisibility of \(D_f\), without factoring it. Induction
on the remaining levels proves cancellation of every good label
above base on a completed search.

Exhausting a child search discards
the candidate. The parent resumes with fresh coins and its remaining
counters. The last allowed candidate is processed before exhaustion
is declared.

\subsection{Pivots and the square certificate}

We use public pivots to eliminate large rational primes, as in
\cite[Proposition~G.7]{keybreak2} and \cite[Section~F.2]{keybreak3}.
For a completed norm \(a_i=\prod p^{e_p}\), multiply the main source
records with their multiplicities. Collect only the ordinary rational
correction primes \(B_A<p\le B_R\) occurring in retained rows.
For each distinct prime try the auxiliary fields in order until a
pivot succeeds. By \eqref{ar:rows} only this prime has odd exponent
above base in the ordinary rational part of its pivot.

To see this
entry by entry, let \(\mathcal H\) denote the set of requested
high primes and let \(P_p\) be the successful pivot for \(p\).
Its source contributes the explicit reciprocal of \(p\). The
remaining ordinary correction factors, including those from its
children, are supported through \(B_A\). The \(Q\)-coordinates are
kept separate. Thus
\[
       (P_p)_q=\mathbf 1_{p=q}\quad(p,q\in\mathcal H)
\]
over \(\mathbb F_2\). In particular a combination of pivots alone
can vanish only if all its coefficients vanish.

Form binary columns for the ordinary rational exponents and their
sign, the numerical norm primes and their sign, and a common bit
which equals one precisely on private rows. Within each field use
separate occurrence and explicit \(Q\)-exponent bits, the surviving
good prime/root labels and quadratic character bits from
Section~\ref{ar:probes}. In particular equal numerical denominators
in two fields can be treated separately.

Modulo the span of the
pivots the dimension is bounded by
\[
 d_{\rm col}=3+2B_A+
 \sum_f\left(d_f B_A+2+k_{{\rm pr},f}+\ell(|D_f|)\right).
\]
Indeed the two numerical prime families need at most \(2B_A\) base
columns. A high norm prime good everywhere has cancelled. All other
high norm primes are covered by the bit lengths of the bad integers.
This argument uses the quotient only to count dimensions.

\paragraph{Probability of a feasible mark.}
A uniform mark lets the solver require a nonzero private coefficient
at a specified position \cite[Lemmas G.8--G.9]{keybreak2}.
The machine first draws the shared class and checks its norm gcd.
On the continuing branch it computes \(d_{\rm col}\) from the
prepared field data before sampling private rows. Its target and
mark width are
\[
 h_{\rm mark}=\lceil\log_2(8d_{\rm col})\rceil,\qquad
 M_{\rm priv}=2^{h_{\rm mark}}.
\]
Once the archive is full and the pivots have succeeded, these
\(h_{\rm mark}\) fresh bits address a retained private row uniformly.
Unused raw slots and pivots are outside that address range.
A mark is feasible if some dependence has coefficient one there.
Only after drawing the mark does the controller construct the
solver field and draw the separate sparse packet.

To count infeasible marks, project each private row \(R_i\) to
\[
   \widetilde R_i=R_i-\sum_{p\in\mathcal H}(R_i)_p P_p .
\]
Its high coordinates vanish. Any dependence of the resulting rows
lifts to a dependence in the original matrix with \emph{the same
private coefficients}. Indeed the expansion changes only pivot
coefficients. Consequently the projected rows whose marks are
infeasible are linearly independent. A nonzero relation among
them would, on lifting, certify feasibility for each index in its
support. There are at most \(d_{\rm col}\) such rows, so
\[
 \Pr(\text{feasible mark}\mid\text{completed matrix})
 \ge 1-\frac{d_{\rm col}}{M_{\rm priv}}\ge\frac78 .
\]
The projection is only a counting argument. The machine solves
on the original sparse matrix, avoiding the cost of materialising
all the projected rows. Appendix~\ref{sec:linear} gives the
probability of finding and verifying a dependence when the
specified coordinate can be one.

\paragraph{Reading a verified dependency.}
The returned vector must include the mark. Its private support
is then nonempty and even by the common bit. The rational correction is a positive
rational square by parity of the signed exponents. In each field
the product has even valuations off \(D_f\), and trivial character
bits make it a square by simultaneous separation. The reconstruction
procedure of Appendix~\ref{sec:linear} evaluates these roots
modulo \(N\) with unit checks. For the corresponding public
certificate see \cite[Theorem~G.6]{keybreak2}.
Multiplying by the rational root gives precisely the \(w\) required
in Lemma~\ref{ar:switch}. A candidate divisor is always verified.

\section{Success of a bounded arithmetic trial}\label{ar:success}

\begin{theorem}\label{ar:caller}
Under the analytic hypotheses, for each fixed \(k\ge15\) and all
sufficiently large odd rough \(N\) admitting the decomposition above,
the arithmetic trial with the numerical binary seeds, all local caps
and no global time cutoff returns a proper divisor with probability
at least
\[
 \frac{41013}{524288K_N},\qquad
 K_N=|\{T\in\operatorname{Pic}(\mathbb Z[\sqrt{-3N}]):T^2=1\}|.
\]
For every sufficiently large length, the bound is over the
uniform distribution on words of that length. The threshold may
depend on the input and the chosen implementation bounds.
\end{theorem}

The useful coset may have probability tending to zero. Even a loss
of \(o(1)\) in an unconditional probability could therefore erase
the whole lower bound. We first fix the fields and probes and
work inside one useful coset. We then average over the choices
that led to it. Finally we compare the resulting experiment with
the machine reading a single word of fair bits.

The table lists the comparisons in proof order. Each lower bound
holds for the conditioning stated in its row.
\begin{center}\small
\begin{tabular}{@{}p{.40\linewidth}p{.30\linewidth}l@{}}
\toprule
Event or comparison & Data already fixed & Lower bound\\
\midrule
Factor in the useful coset & Usable fields, good probes, useful \(I\)
 & \(p_{\rm pre}p_{\rm post}/2\)\\
Shared draw in that coset & Usable fields, good probes & \(1/K_N\)\\
Separating probes & Continued usable fields & \(63/64\)\\
Usable setup or divisor & Uniform pair law & \(7/8\)\\
All prime and offset draws filled & Input and schedule & \(31/32\)\\
Literal return relative to comparison & Uniform classes & \(1/2\)\\
Bounded relative to uniform draws & Adaptive class requests & \(3/4\)\\
\bottomrule
\end{tabular}
\end{center}
In the last two rows the numbers bound the fractions of success
mass retained. They are not probabilities of independent events.

\subsection{Failure of a supplied search}

\begin{lemma}\label{ar:localquota}
At a request satisfying the supply conditions of
Proposition~\ref{ar:supply}, the probability of exhausting the
search without a successful return is at most
\(1/(16\,2^{n_b}(n_b+1))\). This holds conditional on the history
at entry, with fresh search bits.
\end{lemma}
\begin{proof}
We use the three counters of \cite[Lemma~E.10]{keybreak2}
and \cite[Section~E.2]{keybreak3}. We must bound exhaustion
also when a child uses the same polynomial as its parent.

Fix fields with the supply of Section~\ref{ar:counts} and
separating probes. Call a candidate clean when its numerical tests
have the guarantees of Section~\ref{ar:recognition} and all its
children meet the recursive supply conditions. Write
\(\Omega,\mathcal R,Z,C\) for the raw set, the rationally eligible
set, the number of smooth candidates and the number of clean ones.
The supply bounds give \(C/Z\ge1/8\) and
\[
 Z/|\Omega|\ge\pi_{\rm raw}/4,\qquad
 C/|\mathcal R|\ge\pi_{\rm alg}/4 ,
\]
where the \(\pi\)'s are the reciprocal dyadic budgets before the
repetition factors. Indeed the rational and algebraic density losses
are strictly below the scheduled exponents, absorbing logarithms and
fixed factors.

For the raw upper bound, one primitive eligible point
extends to a basis of the congruence lattice of index \(l\).
Its length lies between \(V/2\) and \(2V\). Parallel lines spaced by
\(l\) divided by this length meet the strip in at most five points
each, giving \(|\Omega|\le32V^2/l\) since \(V^2\ge l\).

On a fresh raw trial each point has mass \(\lambda\) with
\(\lambda|\Omega|\ge1/2\). At a clean point the numerical tests
and all children together succeed with probability at least \(1/2\)
by induction. Indeed at most polynomially many children are called
per candidate, and the failure bound below is exponentially small
in \(n_b\).

The three counters advance on different events. The preceding
bounds give the following conditional probabilities at every live
history.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Event advancing the counter & Lower bound on a win\\
\midrule
Raw draw & \(\pi_{\rm raw}/128\)\\
Algebraic invocation & \(\pi_{\rm alg}/8\)\\
Verified candidate & \(1/32\)\\
\bottomrule
\end{tabular}
\end{center}
For example, if \(s\) is the mass of absorbing divisor exits outside
the rational set, the middle bound follows from
\[
 \frac{\lambda C/2+s}{\lambda|\mathcal R|+s}
 \ \ge\ \frac{C}{2|\mathcal R|}\ \ge\ \frac{\pi_{\rm alg}}8 .
\]
Repeated points and shared fields are allowed.

\emph{Probability of exhausting a counter.}
For each stream, if unmarked mass is \(u\) and failed marked mass
is at most \((1-p)(1-u)\), the probability of \(r\) failed marks
before success is at most \((1-p)^r\). Induct on the remaining raw
horizon, conditioning on the first trial. With
\(L_s=\ell(64\,2^{n_b}(n_b+1))\) the respective caps are
\[
 4096(128L_s+L_s)/\pi_{\rm raw},\qquad
 4096L_s/\pi_{\rm alg},\qquad 128L_s .
\]
Adding the three exhaustion bounds proves the induction, starting
at the terminal level. The probability that a supplied search fails
is at most \(1/(16\,2^{n_b}(n_b+1))\).

\end{proof}

\subsection{What is fixed when the private classes are drawn}

Fix a main field with the required supply, a covering auxiliary
pool and a separating probe table. Suppose setup has continued
without a factor. In the comparison experiment draw the classes
exactly uniformly. Preassign the independent bits that each slot
could request, leaving unused bits unobserved. Compute the public
history from the endpoints even on a path where a private gcd
would have ended the actual trial. Let \(P_{\rm cmp}\) be the
probability of a factor in this experiment, counting early factors.

\begin{lemma}[Adaptive public choices]\label{ar:adaptive}
Fix the shared class, the array of reduced endpoints and the
independent public choices. If the resulting public history returns
a verified dependency with selected private slots, the sign switch
in Lemma~\ref{ar:switch} preserves the public history, including
the selected slot numbers. At least half of the uniform private
choices on this fibre give a factor.
\end{lemma}
\begin{proof}
For a fixed shared class \(I\), the class of \(T_i\) conditional
on endpoint \(J_i\) is uniform on the solutions to
\(T_i^2=I^{-1}J_i\) in \(\mathcal C\). Conditional on the full
array of endpoints these choices are independent.

Consider two such arrays of private classes with the same
endpoints. Start the virtual runs with identical public random
bits. At each screen the norm and the counters agree. A descent
therefore receives the same request, reads the same public bits
and either fails or returns the same record. Induction over the
visited slots gives the same ordered archive. In particular the
index in the archive refers to the same original slot in both runs.

The pivot requests now agree in order. Equal pivot outcomes give
equal matrix dimensions, so the mark and the subsequent sparse
solve read the same respective numbers of bits. Thus the first
selected private slot is a function of the fixed public data.
Translation by \(U\) at that slot is an involution on the fibre
because \(U^2\) is principal. Lemma~\ref{ar:switch} pairs every
failure with a success.

A private gcd may stop one actual run early. Its proper divisor
already counts as a success. The pairing is made before any
restriction to runs that pass those private tests. It does not
require equal bit consumption by the two actual runs.
\end{proof}

\begin{lemma}[Conditional probability in a useful coset]\label{ar:rare}
Write
\begin{align*}
 E_{\rm quota}&=4e^{-(A+3\zeta/16)H}+6e^{-5\zeta H/32},\\
 p_{\rm pre}&=1-E_{\rm quota}-e^{-H},\\
 p_{\rm post}&=(1-e^{-H})\,105/128 .
\end{align*}
For each sufficiently large input in Theorem~\ref{ar:caller},
\[
 P_{\rm cmp}\ \ge\ \frac{1}{K_N}\frac{p_{\rm pre}p_{\rm post}}2
                 \ \ge\ \frac{1}{4K_N}.
\]
\end{lemma}
\begin{proof}
\emph{Conditioning on the shared class.}
Choose a coset given by Lemma~\ref{ar:private}. It has probability
\(1/K_N\) under the shared draw. For each \(I\) in this coset,
the \(IT_i^2\) are independent and uniform in it. In the next
two estimates \(I\) stays fixed.

\emph{Shortage of usable norms.}
Let \(X_{\rm good}\) count usable products in the entire virtual
array of \(R_c-1\) slots, and let \(\mu=\E X_{\rm good}\) under
this conditioning. Put \(s=1077/6875\). Using a slack of
\(\zeta/32\) in each exponent, Section~\ref{sec:prices} and
Lemma~\ref{ar:private} give
\begin{align*}
 R_c-1&\ge \exp((A+\zeta/4+5s-\zeta/32)H),\\
 \Pr(\text{usable}\mid I)&\ge \exp(-(5s+\zeta/32)H),\\
 \mu&\ge \exp((A+3\zeta/16)H).
\end{align*}
The target \(M_{\rm priv}\) has rate \(A\), so it is at most
\(\mu/2\) eventually. Since the binomial variance is at most
\(\mu\), Chebyshev's inequality gives
\[
 \Pr(X_{\rm good}<M_{\rm priv}\mid I)\le 4/\mu .
\]

\emph{Exceeding a visit limit.}
For \(1\le j\le6\) let \(V_j\) count slots satisfying the first
\(j-1\) necessary window quotas, ignoring early stops. This
dominates the number requiring screen \(j\), or a launch for
\(j=6\). The upper prefix bound applies even with arbitrary
additional factors. With \(S_0=0\) it gives
\begin{align*}
 \E(V_j\mid I)&\le
  \exp((A+\zeta/4+5s+\zeta/32-S_{j-1}+\zeta/32)H),\\
 C_j&\ge\exp((A+\zeta/2+(6-j)s-\zeta/32)H).
\end{align*}
Since \(S_{j-1}=(j-1)s\), Markov's inequality bounds the
probability of excess by \(e^{-5\zeta H/32}\) at each counter.
Adding the six bounds and the shortage bound gives
\(E_{\rm quota}\).

\emph{Conditional omissions.}
Lemma~\ref{ar:localquota} and Appendix~\ref{ar:confidence} bound
the sum of numerical and recursive failures on represented private
slots by \(e^{-H}\). Consequently a factor or a full archive is
obtained with conditional probability at least \(p_{\rm pre}\).
The omission bound is added here, while \(I\) is still fixed.

\emph{Continuation after the archive.}
Fix any reached full archive. Its auxiliary requests are now
known. The conditional probability of exhausting a required pivot
search is at most \(e^{-H}\) in total. If the pivots return a
matrix with \(m'\ge1\) rows, the fresh mark and solver give
\[
 \Pr(\text{verified marked dependence}\mid\text{matrix})
 \ge \frac78\left(1-\frac{1}{16m'}\right)\ge\frac{105}{128}
\]
by Section~\ref{ar:descent} and Lemma~\ref{lem:sparse}. Compare
\cite[Section~F.2]{keybreak3}. An earlier divisor counts in full.
This proves the uniform lower bound \(p_{\rm post}\) on a
successful public continuation.

\emph{Averaging over the fibre.}
Apply Lemma~\ref{ar:adaptive} to each returned dependence.
The factor probability at fixed \(I\) is at least
\(p_{\rm pre}p_{\rm post}/2\). Its lower bound tends to
\(105/256>1/4\) as \(N\) grows at fixed \(k\). Only now do we
multiply by \(1/K_N\), discarding the nonnegative contributions
from the other cosets.
\end{proof}

\subsection{Setup and the bounded field draws}

\begin{lemma}[Setup and simultaneous separation]\label{ar:setup}
With uniform choices of admissible prime and offset pairs and the
bounded coefficient routines, the mean comparison success,
including earlier verified factors, is at least
\[
              \frac78\,\frac{63}{64}\,\frac{1}{4K_N}.
\]
\end{lemma}
\begin{proof}
Write \(e_m,e_u\) for the probabilities of losing the required
main supply and auxiliary coverage, respectively, including setup
failures. Proposition~\ref{ar:supply} gives \(e_m+e_u=o(1)\).
In particular the probability of a usable setup or an earlier
factor is at least \(1-e_m-e_u\ge7/8\) eventually. This union
bound is taken before sampling any private class.

For each continued usable tuple the probe calculation in
Appendix~\ref{ar:probes} succeeds with probability at least
\(63/64\). Assign score zero to a failed or nonseparating table
for this lower bound. Every separating table admits the same
lower bound \(1/(4K_N)\) from Lemma~\ref{ar:rare}. An early
factor has score one. Averaging in this order gives the product.
\end{proof}

\begin{lemma}[Prime and offset retention]\label{ar:packet}
Replacing the uniform prime and offset pairs by the bounded
binary proposals retains at least \(31/32\) of the preceding
lower bound, for all sufficiently large \(N\). Thus if
\(P_{\rm stop}\) denotes the comparison probability with the
bounded field draws and exact uniform classes, assigning zero
to a failed or nonseparating table on continuation, then
\[
 P_{\rm stop}\ \ge\ \frac{13671}{65536K_N}.
\]
\end{lemma}
\begin{proof}
For field height \(M\), propose a binary rank in the smallest
power-of-two range covering the integers in \((3M/4,M]\).
Reject excess ranks and composites. For the offset use the
analogous ranks for \((M/2,3M/4]\), rejecting excess ranks.
Let \(p_Q,p_r\) be the respective one-draw acceptance probabilities.
The prime count under RH and \(\log M\le n_b\) give
\(p_Q\ge1/(16\log M)\ge1/(16n_b)\) eventually at both field
heights. The rank range for the offset gives \(p_r\ge1/2\).

The limits are \(n_b^3\) prime proposals and \(n_b^2\) offset
proposals. Failure of either part in one field has probability at most
\[
 (1-p_Q)^{n_b^3}+(1-p_r)^{n_b^2}
 \le 2\exp(-n_b^2/16).
\]
For one main and \(n_b\) auxiliary fields the probability \(s_*\)
of filling all the pairs therefore satisfies
\[
 s_*\ge1-2(n_b+1)\exp(-n_b^2/16)\ge31/32
\]
eventually.

Each accepted value has exactly one proposing rank. For example,
if there are \(D_Q\) possible prime ranks before rejection, each
eligible prime has unconditional returned mass
\[
 \frac1{D_Q}\sum_{i=0}^{n_b^3-1}(1-p_Q)^i .
\]
This is constant over eligible primes. The corresponding offset
mass is constant too. Conditional on filling every pair, the
independent blocks therefore give exactly the uniform tuple law
of Lemma~\ref{ar:setup}. This proves a multiplicative comparison
by \(s_*\) for every nonnegative continuation. If the actual
reader stops at a verified factor before all pairs are needed,
the unused blocks can be summed out and that exit still scores one.
\end{proof}

\subsection{From the comparison experiment to the machine}

\begin{lemma}[Literal public return]\label{ar:literal}
Keep the class draws exactly uniform for now. Let \(P_{\rm read}\)
be the success probability when the machine constructs the public
requests from its actual archive and reads the bits they require.
Then \(P_{\rm read}\ge P_{\rm stop}/2\).
\end{lemma}
\begin{proof}
Fix the prepared fields and separating probes, the shared class,
the independent slot randomness and the endpoint array. Average
over the compatible private classes. A verified early factor
scores one. If the virtual history ends without a factor or a
completed archive, its comparison score is zero. We need only
compare the two continuations on a completed archive.

\emph{The public choices have the same law.}
Match each requested pivot in chronological order with its entry
in the comparison experiment. At each reached request, equal
ranks give the same draw. Conditional on the previous replies,
all unread bits are fair. This follows by summing over stopped
prefixes. For a prefix \(a\) at which the reader stops and any
word \(b\) of the required next length,
\[
   \Pr(\text{prefix }ab)=2^{-|a|}2^{-|b|}.
\]
The possible stopped prefixes are disjoint. Unused entries in
the comparison array have total mass one.

After fixing the pivot replies, the size of the sparse packet
is determined. Average over the mark and the solver bits at
that size, then average over pivot replies. This gives the same
probability \(r\) of a successful public reply in the two
descriptions. A public reply here is either a verified divisor
or the data for a verified root comparison.

\emph{The final comparison is an inequality.}
The comparison experiment can score a factor on this archive
only on a successful public reply. Its conditional score is
therefore at most \(r\). For the actual return, a divisor
succeeds on every compatible private choice. For root data,
Lemma~\ref{ar:adaptive} gives a success fraction at least \(1/2\).
Thus the actual conditional score is at least \(r/2\), which is
at least half the comparison score.

The first use of the sign pairing in Lemma~\ref{ar:rare} gave
a lower bound on the comparison score. Here we use only its
upper bound by \(r\) and apply the pairing to the literal return.
Both uses concern the same sign uncertainty. The machine
performs only one final comparison of roots. Averaging over the fixed data proves the assertion.
\end{proof}

\begin{lemma}[Adaptive bounded class draws]\label{ar:bounded}
For all sufficiently long uniform finite words the success
probability of the specified trial is at least
\((3/4)P_{\rm read}\).
\end{lemma}
\begin{proof}
Put \(\delta_c=(19+4b)e\) with \(b,e\) as in
Section~\ref{ar:relations}. Each specified class is returned
with mass at least \((1-\delta_c)/|\mathcal C|\).
The uniform suffix law in Lemma~\ref{ar:literal} applies after
each bounded draw, even when different classes consume different
numbers of bits.

Induct over the remaining finite decision tree with at most
\(j\) class requests left. A public bit averages the two child
bounds. At a class request sum over the returned classes,
discarding failure, and apply the pointwise bound and the
induction hypothesis with \(j-1\). At a leaf the score is
nonnegative and \((1-\delta_c)^j\le1\). Thus the bounded
reader retains a factor at least \((1-\delta_c)^j\) at that node.

There are at most \(R_c\) requests including the shared class.
Hence the retained fraction is at least
\[
       (1-\delta_c)^{R_c}\ge1-R_c\delta_c\ge3/4 .
\]
The tree has finite depth for fixed input and local limits.
Any word length at least that depth gives the same mean, since
every unused suffix sums to mass one. The involution was used
on uniform class fibres before this pointwise comparison. There
is no claim that the bounded sampler gives equal bit-string
counts to paired classes.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ar:caller}]
Lemmas~\ref{ar:rare}--\ref{ar:packet} bound the comparison
experiment. Lemmas~\ref{ar:literal} and~\ref{ar:bounded} transfer
that bound to the actual trial. The additions of failure
probabilities occur within the conditional estimates. The
successive lower bounds multiply.
\[
 \underbrace{\frac{1}{4K_N}}_{\text{virtual experiment}}
 \;\underbrace{\frac{63}{64}\frac78\frac{31}{32}}_{\text{probes and setup}}
 \;\underbrace{\frac12\frac34}_{\text{public return and class draws}}
 =\frac{41013}{524288K_N}.
\]
This proves the stated finite-word bound.
\end{proof}

\section{Transition bound for one trial}\label{sec:prices}
We prove that the successes counted above occur soon enough. Write
\[
 P_k=A+c_u+3\zeta+4\delta_u\epsilon^3,\qquad
 F_k(N)=U(P_k+\epsilon/2).
\]
The distinction between \(P_k\), an upper rate, and \(F_k(N)\), an
integer cutoff, gives room for implementation costs. Use a fixed
finite number of stacks as a programming convention. The top of a
stack is a tape head. A simultaneous stack instruction costs two
physical transitions, as described in Appendix~\ref{sec:tapes}.

\begin{proposition}[On-time success]\label{prop:ontime}
For each fixed \(k\ge15\) and all sufficiently large composite \(N\),
the branch appropriate to \(N\) has the following property. On every
sufficiently long finite comparison word on which its arithmetic trial
wins, the branch producer reaches its terminal state within
\(F_k(N)\) stack instructions, using a prefix of that word. At
termination its output contains a proper divisor in the prescribed
\(n_b\)-bit format. A different proper divisor returned earlier in
this format also suffices. The program is the same for every \(k,N\).
\end{proposition}

\begin{proof}
Call \(N\) admissible if it is odd, coprime to six, rough through
\(Y_0\) and not a perfect power. A composite admissible integer has
the decomposition required in Section~\ref{ar:relations}. We treat the
other inputs first.

\paragraph{Preliminary branch.}
Check powers by bounded integer root searches. For a small prime
factor use the calculation in Lemma~\ref{ar:extract} through \(Y_0\).
For a split it suffices to stop at the first proper divisor obtained
by that procedure on \(N\), without building its entire factor tree.
Indeed, if a power or an initial trial division succeeds the assertion
holds at once. Otherwise the first division of the root in a successful
tree is itself a checked split.

On inadmissible composites a perfect
power or a prime factor at most \(Y_0\) exists for large \(N\).
The extraction guarantee with \(L_c=n_b\) (see
Appendix~\ref{ar:confidence}) therefore gives a success probability of at least \(3/4\).

A packet for one curve
trial is eight words of \(n_b\) bits, read in order. Each step of
the trial uses short coordinates and counters. The total time has
rate at most \(2.001/\sqrt{3x}<1.364\), since
\[
 \sqrt{\log Y_0\log\log Y_0}/H \ \longrightarrow\ 1/\sqrt{3x}.
\]
Here the exponential work is a count of local steps. Simulating the
whole calculation by scanning an ever larger addressed memory on
every step would not give this estimate.

\paragraph{Main branch.}
On a winning history we must count costs accrued before discarded
rows as well as on the retained rows. For the corresponding division of the
bit costs see \cite[Section~H.1]{keybreak3}. We also count the
movement needed to read, store and recover the data on tapes. The assignment of tape passes to the respective sums is
given in Appendices~\ref{sec:linear} and~\ref{sec:tapes}.

\begin{center}\small
\begin{tabular}{@{}p{.59\linewidth}l@{}}
\toprule
Part of the computation & Upper rate or budget\\
\midrule
Field setup and bounded local arithmetic per call & \(0\)\\
Drawing probes and retaining their exact prefix & \(2A\)\\
Building the table of prime and root pairs & \(3A/2\)\\
Raw private draws, excluding screens and launches & \(A+\zeta/4+S_5\)\\
Five screens and main descent launches & \(1.9221\)\\
Auxiliary descents, including retries & \(P_k\)\\
Ordering and packing the rows, sparse trial, root recovery & \(2A\)\\
\bottomrule
\end{tabular}
\end{center}

\emph{Cost of the five screens.}
Write \(s=1077/6875\). Use one
common raw allowance and six visit counters
\[
 R_c-1=U(A+\zeta/4+5s),\qquad
 C_j=U(A+\zeta/2+(6-j)s),\qquad 1\le j\le6 .
\]
Here \(R_c\) includes the shared class. Counter \(C_6\) is for
launches. We use the two-stage test of
\cite[Section~E.2]{keybreak3}, with the extraction guarantees of
Lemma~\ref{ar:extract}. A screen first uses the genus-two procedure through
\(\min(B_A,y_j)\), then the elliptic procedure on the residual
through \(y_j\). The first cutoff has logarithm \(O(H)\), hence
its recognition cost has rate zero. The second contributes at most
\(1.415t_j/\sqrt{3x}<.1607j\). The cost of all visits to screen
\(j\) thus has rate at most
\[
 A+\zeta/2+(6-j)s+.1607j.
\]
The last two terms increase with \(j\), reaching less than \(.9602\)
at \(j=5\). The raw allowance contributes less still.
These are caps, so the estimate holds even on a late success after
many unproductive calls.

\emph{Cost of one main descent.}
Let \(u=\alpha_{\rm box}/(61/50)\) as in Appendix~\ref{sec:schedule}.
In a high box the first child has the largest cutoff. The rate of
one algebraic test is at most \(1.415\sqrt{u/(3x)}<.61728\).
In a low box recognition has rate zero. The counter bounds of
Appendix~\ref{sec:schedule} therefore give
\begin{align*}
 \text{high, algebraic tests}\quad
   &\delta(61/150+\zeta)+.61728 < .9605,\\
 \text{high, raw draws}\quad
   &\delta(61/150+2\zeta)+\max(s_I,s_T)<.9605,\\
 \text{low, larger counter}\quad
   &\delta(69/60+2\zeta)+1/(3\delta R)<.9605 .
\end{align*}

The candidate counter, branch degree and number of prime factors
per tested value are polynomial in \(n_b\). With \(O(\log D)\)
levels they multiply the cost by at most
\(\exp(O_k((\log n_b)^2))\), of rate zero. The bound covers the
failed children since each such call is attached to one of the
charged candidate visits. Multiplication by \(C_6\) and the at
most \(n_b\) prime requests per launch gives a total rate below
\(1.9221\).

\emph{Cost of the auxiliary searches.}
Each retained private record has length of rate zero by the same
tree bound. There are at most \(16d_{\rm col}\) such records, so
the total number of distinct rational correction primes requested
is of rate at most \(A\). In particular we never scan all integers
up to \(B_R\).

In an auxiliary box both search allowances have rate
\(c_u\) and the numerical test has rate zero. The auxiliary depth
depends only on \(k\). Trying fields in order, even across the
entire pool, adds a factor of at most \(n_b\) per prime. This gives
the rate \(A+c_u\) before the reserves included in \(P_k\).

\emph{Storage and retrieval.}
The probe
transcript is converted to a short table before the private draws.
The solver processes the archive in batches using stable
partitioning \cite[Appendix~B.1]{tal} and sorting by source and
destination \cite[Sections 3.2--3.3]{bender}. A product
of many field elements is built with the long operand on a stream
and a short new multiplier. These arrangements give respectively
the probe, sparse and reconstruction bounds above.

The full
composition, with local polynomial factors, fits a rate strictly
below \(P_k+\epsilon/8\). Indeed \(2A\le P_k\) and
\(1.9221<2A\). The gap to \(P_k+\epsilon/2\) absorbs rounding and
the change from rates to an integer allowance.

In both branches the comparison word can be chosen long enough
before seeing any coins. For fixed \(k,N\) each finite reader has
a depth bound, the private loop has a finite cap, and the possible
positive cofactors and requests within the bounds form finite sets.
Take the maxima at the local calls and add the bounds along the
allowed visits. The machine only reads the bits it requests. Each
successful block preserves the suffix for the following block, so
the resulting trace uses a prefix of the original word. This proves
the proposition.
\end{proof}

\section{A single machine for every input}\label{sec:uniform}
Proposition~\ref{prop:ontime} bounds the time on successful
comparison words. We first limit the time on failures, then show how
one machine can use the whole family of schedules.

\subsection{A stopped trial}
Preserve the input. On admission, form a unary countdown from the
binary word for \(F_k(N)\), run one of the two programs for that
many stack ticks, and pad early returns by idle ticks. Each work
stack grows by at most one symbol per tick. A parallel clearing
pass therefore costs at most the initial length plus the allotted
ticks, up to fixed control overhead.

The candidate is kept apart.
Trim it to the specified format and independently check
\(1<d<N\) and \(d\mid N\) against the saved input. A missing,
malformed or invalid answer cannot cause a false split. These
operations cost at most a polynomial in \(n_b+\ell(F_k(N))\)
times \(1+F_k(N)\), including the time to erase temporary tapes.

The \(L\)-bit prefix of a fair stream is uniform on \(2^L\) words.
Choose \(L\) large enough for both the probability bound and
Proposition~\ref{prop:ontime}. Every cylinder above a winning
comparison word gives a successful stopped run. By the fresh bit
choosing the branch, the conditional probability of success given
admission is therefore at least
\[
 x_k(N)=\frac12
 \begin{cases}
 41013/(524288K_N)& N\ \text{admissible},\\
 3/4&\text{otherwise}
 \end{cases}
\]
for all sufficiently large composite \(N\). The algorithm does
not test admissibility. Lemma~\ref{ar:private} implies
\(1/x_k(N)\le\exp(\epsilon H)\) eventually for this fixed \(k\).

\subsection{Admission and renewal}
The machine tests primality using the deterministic bounded
Euler--Jacobi criterion under the analytic hypotheses
\cite{solovayStrassen,miller,bach90}. A prime returns as a leaf.
For a composite, choose \(k\) uniformly using \(m_b\) fresh bits.

At \(k=0\) generate a candidate with \(n_b\) fresh bits and check it.
Every composite has a proper divisor representable that way, so
this gives strictly positive success probability on every input,
including those below every useful threshold.

This fallback draws
with replacement. For \(N=pq\) with distinct primes \(p,q\),
its only successful guesses are \(p\) and \(q\). Used alone it
would take \(2^{n_b-1}\) guesses on average. The scheduler can
select positive indices even on small inputs.

For \(k>0\) the clock prepares \(F_k(N)\) in binary and
a packed word containing \(k\) and \(G_k(N)=U(P_k+\epsilon/4)\).
The packed word has \(2\ell(k)+\ell(G_k(N))+2\) bits. The opening
routine reads \(k\) up to the separator. We charge the construction
and transport of the entire word. Only \(F_k(N)\) sets the
deadline and the admission probability.

Draw exactly
\(a_k=\ell(F_k(N))\) new bits. Admit the trial only when all are
zero. The test takes polynomial time for every index. Indeed
\(2^{m_b}\le2n_b\), the numerator and denominator of each schedule
parameter have polynomial bit length throughout the range, and
\(a_k\) is polynomial in \(n_b\).

In particular the long unary
countdown is only produced on admission. Conditional on \(k\), the
additional work occurs with probability \(2^{-a_k}\) and is
bounded by \(2^{a_k}\) times a fixed polynomial. The expected cost of one
attempt, averaged over the indices, is thus polynomial in \(n_b\).

Let \(q_N\) be its success probability. For any fixed \(k\ge15\),
eventually this index is in range and
\[
 q_N\ \ge\ 2^{-m_b}2^{-a_k}x_k(N).
\]
The end of an unsuccessful attempt is determined by the finite
prefix consumed so far. Conditional on each such stopped history
the unread suffix has the original product law. One can prove this
by partitioning according to the stop time, consumed length and
prefix, applying the cylinder identity on each part and summing.
Consequently the probability of reaching attempt \(i+1\) is
\((1-q_N)^i\).

Let \(B(N)\) bound the mean cost of one attempt, including the
reset on failure and the transfer of control on success. Each
attempt has that same upper bound conditional on reaching it.
Consequently
\[
 \E T_{\rm retry}(N)
 \le \sum_{i\ge0}(1-q_N)^i B(N)=\frac{B(N)}{q_N}
 \le \frac{2^{m_b+a_k} B(N)}{x_k(N)} .
\]
The duration and outcome of a single attempt may be dependent.

Since \(2^{a_k}\le2F_k(N)\), for each fixed \(k\ge15\) the
expected work of a node, including all its restarts, satisfies
\[
 \E T_{\rm node}(N)
 \ \le\ \operatorname{poly}(n_b)F_k(N)\exp(\epsilon H(N))
\]
eventually. For smaller inputs the mean is still finite by the
zero-index branch. A null set of infinite retries is allowed.

\subsection{From splits to prime output}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
On a verified split the controller computes the quotient and
processes both children depth first. A prime contributes one output
record. Each split is exact, each child is strictly smaller than the
parent, and the product of all pending and returned factors remains
\(N\). If the completed traversal has \(r\) leaves,
counted with multiplicity, each leaf contributes a factor of at
least two. Every internal node has exactly two children. Hence
\[
 2^r\le N,\qquad
 \#\{\text{nodes}\}=2r-1\le 2\log_2 N-1.
\]

The arithmetic and tape cost of keeping the pending binary
integers, reversing records and joining the output is polynomial
in \(n_b\). Freshness at stopping times applies also at entry to a
child. Induction on the input gives almost-sure termination and
finiteness of the expected time.

For the growth estimate fix \(k\) first. Given \(\nu>0\), the
node estimate and \(\log F_k/H\to P_k+\epsilon/2\) give an eventual
bound of \(\exp((P_k+3\epsilon/2+\nu)H)\). Take a maximum over
the finitely many smaller inputs. Since \(H\) is eventually
increasing, the larger of this constant and the displayed bound
at \(N\) bounds the conditional mean of every reached node.

Sum over the possible node visits. Polynomial factors disappear
after division of the logarithm by \(H\). Letting \(\nu\) decrease
to zero proves
\[
 \limsup_{N\to\infty}\frac{\log\E T_N}{H(N)}
 \le P_k+3\epsilon/2 .
\]
The machine on the left has not changed with \(k\). Now
\(A\to b_*,\ \epsilon\to0\), so the right side tends to
\(2b_*=(64/9)^{1/3}\). Choosing \(k\) and then the input threshold
also gives the claimed bound with arbitrary positive slack.

All halts are sound. For instance, if any finite run returned an
incorrect list, then all extensions of the bits read before its
first halt would have that same incorrect result. This is a
positive-probability cylinder, contradicting almost-sure correctness.
At least one transition is necessary to return a nonempty answer.
Restricting the eventual estimate to composites gives the stated
corollary.
\end{proof}

\clearpage
\appendix
\section{The numerical schedule}\label{sec:schedule}
All constants given by finite decimals below are rational numbers.
Ceilings, comparisons and cube tests can therefore be performed using
integers. For example the largest integer \(q\) with
\(9q^3\le 8(2^{3k+1})^3\) is the numerator of \(A\). The comparison
can be made one digit at a time. This avoids assuming a real arithmetic
instruction in the scheduler.

\subsection{Main boxes}
Let
\[
 \alpha_{\rm box}=.5001,\quad v=.5099,\quad
 w=\alpha_{\rm box}+v=1.01,\quad
 \eta_0=(1+\alpha_{\rm box}/\kappa)\delta^{-3}+\zeta,\quad
 e_A=\lceil At/\delta\rceil .
\]
At main level \(i\), the parent cutoff is \(Y_i=2^{e_i}\). The box
width \(V_i\) and the child cutoff \(Y_{i+1}\) are given by
\begin{align*}
 \theta_i&=
 \begin{cases}
  61/50& e_i>\lceil\sqrt d\rceil t,\\
  69/20& e_i\le\lceil\sqrt d\rceil t,
 \end{cases}\\
 V_i&=2^{\lceil\alpha_{\rm box} e_i+v e_A\rceil},&
 e_{i+1}&=\max\left\{e_A,
  \left\lceil\frac{\alpha_{\rm box}e_i+v e_A+\eta_0 t}
  {\theta_i}\right\rceil\right\}.
\end{align*}
Stop at \(e_A\). The two cases are called high and low. In the high
part the affine slope \(u=\alpha_{\rm box}/(61/50)\) is less than one,
and the intercept is \(O(t)\). In the low part the fixed point lies
strictly below \(e_A\). Indeed,
\[
 (69/20-w)A/\delta-\eta_0>.0666,\qquad
 w(1-20/69)A/\delta-20\eta_0/69>.0308
\]
by \(.96149971\le A\le.96149973\) and \(k\ge15\).
The first inequality gives a decrease of order \(t\) near the
endpoint. The second bounds the gap between the width exponent and
the unclamped child exponent. At the clamp use \(w>1\). In particular
\(V_i/2>Y_{i+1}\) eventually and the total depth is \(O(\log D)\).

For fixed \(i\), \(e_i/e_0\to u^i\). Thus the five windows in
Section~\ref{ar:relations} start at levels \(4,2,1,0,0\). To check
the assignment, insert \(t_j^2\) strictly between \(u^{i+1}\)
and \(u^i\). None equals \(\alpha_{\rm box}u^i\), so each source
band also stays clear of the denominator scale. The lower order
displacements \(c_j-e'_j\) and \(w_j\) cannot change the assignment.
The height estimates use \(2\kappa>1\) and \(\delta_u>2x\).
In particular \(Y_0\) is below the main sampling prime, while
\(B_R\) is below every auxiliary sampling prime, eventually.

\subsection{Auxiliary boxes and the constant}
The auxiliary constraint comes from
\cite[Lemma~7.2 and Section~A.4]{keybreak3}. We derive the limiting
value for this constraint and then check how the integer roundings
affect every level.

Measure a parent, a width and a child by coefficients \(P,e,T\)
in units of \(H\). The loss on a rational cofactor is
\(s_R=1/(3\delta_u A)\). The algebraic endpoint has logarithm
\((1/\delta_u+\delta_u e+o(1))W\), giving loss
\((1/\delta_u+\delta_u e)/(3T)\). At an internal label there are
\(\exp((2e-P+o(1))H)\) available points before density losses.
An incoming rational source must also allow for the child mark in
the pooled count. The two width conditions used are
\[
 2e\ge P+c_u+\zeta\quad\text{and}\quad
 2e\ge P+T+c_u+\zeta
\]
for an internal and a source box respectively. See
Appendix~\ref{ar:counts} for the conditioned populations.

To see why the endpoint is \(b_*\), temporarily take a continuous
base \(a\) and a degree parameter \(d'\). At the terminal internal
box \(P=T=e=a\), requiring total loss at most \(a\) gives
\[
 \frac{2}{3d'a}+\frac{d'}{3}\le a.
\]
For fixed \(a\) the left side is least at \(d'=\sqrt{2/a}\).
Equality at this minimum means \(d'=3a/2\) and \(9a^3=8\).
The number of pivot requests has rate \(a\), and their individual
cost approaches rate \(a\). This explains the choice \(2b_*\)
for the final bound. This optimisation only describes this choice
of schedules.

For the actual integer schedule put \(h=\epsilon^5\),
\([y]_h=h\lceil y/h\rceil\), and \(D_0=3(c_u-s_R-\zeta)\).
Starting at \(P=R\), take
\[
 T=\left[\frac{1/\delta_u+\delta_u(R+c_u+\zeta)/2}
                  {D_0-\delta_u/2}\right]_h,\qquad
 e=\left[(R+T+c_u+\zeta)/2\right]_h .
\]
For each subsequent \(P=T_{\rm previous}>A\), take
\[
 e=[(P+c_u+\zeta)/2]_h,\qquad
 T=\max\left\{A,\left[(1/\delta_u+\delta_u e)/D_0\right]_h\right\}.
\]
Use \(U_u(e)\) for the width and \(U_u(T)\) for a nonterminal child.
The first parent is \(B_R\) and the last child is \(B_A\).
In an internal row the upward child rounding keeps the sum of
losses at most \(c_u-\zeta\). For the source the extra width
costs at most \(\delta_u h/(3T)<\zeta\) in the loss.

\paragraph{Number of internal levels.}
Let
\(\tau=s_R-A/4=(8-9A^3)/(36A^2)\).
Since \(0\le b_*-A\le\epsilon^3/2\), we have
\(0\le\tau<\epsilon^3\), and
\(9A/4\le D_0=9A/4+3(\epsilon-\zeta-\tau)\le3A\).

Write \(T'\) for the rounded internal child before clamping.
The two upward roundings cost at most \((\delta_u+D_0)h\) after
clearing the denominator. Substitution gives
\[
 D_0(T'-A)
 \le \frac{\delta_u}{2}(P-A)+6A\tau
       -\frac94 A\epsilon+\frac{15}4 A\zeta+(\delta_u+D_0)h .
\]
Adding \(D_0\epsilon/2\) leaves a negative constant term, since
\(6\epsilon^3-3\epsilon/4+15\epsilon^2/4+9\epsilon^5/2<0\).
Consequently \(T'-A\le(P-A)/3-\epsilon/2\).

The first child is below \(R\), as follows by direct substitution
using the bounds on \(A,D_0\). While the excess is positive it
contracts by a factor of at least three. At excess at most
\(3\epsilon/2\) the next step clamps. The implementation allows
\((k+1)^2-1\) internal rows, more than sufficient since
\(3^{k+10}>2R/\epsilon\) for \(k\ge15\).

The width exceeds the
child by at least \(\epsilon/2\) at the clamp. Above the clamp
the gap is at least \((P-A)/6+\epsilon\).

\subsection{Search counters}
The separate raw and algebraic limits follow the quota method of
\cite[Lemma~E.10]{keybreak2}. Theorem~\ref{ar:caller} uses their
reciprocal-probability factors. In a main field they are
\(2^{\lceil a t\rceil}\) for the entries \(a\) below. In an
auxiliary field both are \(U_u(c_u)\). Put
\[
 s_I=\frac{1+\alpha_{\rm box}u/(2\kappa)}{3\delta R},\qquad
 s_T=\frac{1+(\alpha_{\rm box}-u)/(2\kappa)}{3\delta R}.
\]
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Main level & Algebraic allowance & Raw allowance\\
\midrule
High & \(61/150+\zeta\) & \(61/150+2\zeta+\max(s_I,s_T)/\delta\)\\
Low & \(69/60+\zeta\) & \(69/60+2\zeta+1/(3\delta^2 R)\)\\
\bottomrule
\end{tabular}
\end{center}
To pass from these factors to counters in either field,
write \(b_a,b_r\) for the algebraic and raw factors respectively
and put \(r=\ell(64\cdot 2^{n_b}(n_b+1))\). The three caps are
\[
 4096(128r+r)b_r\quad\text{raw draws},\qquad
 4096r b_a\quad\text{algebraic tests},\qquad
 128r\quad\text{candidates}.
\]
The extra factors are polynomial in \(n_b\).
The algebraic counter is charged only after the rational test.
The candidate counter is charged when a candidate is passed to
the recursive routine. Resetting these counters after a failed
child would destroy the bound. They remain in the parent frame
throughout its lifetime.

\section{Counting candidates on the field actually used}\label{ar:counts}

A child that occurs rarely among all possible requests may occur
often among the requests generated by the sampled polynomial. We
need to bound the proportion of candidates that lead to such children.
As in \cite[Sections D.1--D.3]{keybreak3}, we keep the polynomial
fixed during the descent.

The two conclusions below use different averages. For an auxiliary
request we can prescribe one source prime before drawing the field.
For the main field we count how many parents can lead to the same
child, summing over a band of source primes.

\begin{proposition}\label{ar:supply}
For each fixed late schedule, outside a set of probability \(o(1)\)
or on an earlier divisor exit, the main field has at least three
quarters usable primes in each prescribed band. For each fixed
\(B_A<p\le B_R\) prime, an independent auxiliary draw supplies its
pivot search with probability \(1-o(1)\), uniformly in \(p\), counting
divisor exits. The pool covers all these primes simultaneously with
probability \(1-o(1)\). Supply includes the three local density
inequalities in the proof of Theorem~\ref{ar:caller}, recursively
for the children of clean candidates.
\end{proposition}

\paragraph{Order of averaging.}
The three estimates use different sources of randomness.
\begin{enumerate}
\item First vary the rational address. We want enough points in a
box before we ask that their algebraic values factor suitably.
\item With the address fixed, vary the polynomial coefficients.
Lemma~\ref{ar:relative} gives the concentration needed on these
fibres. Lemmas~\ref{ar:mesh}--\ref{ar:angle} justify its two-point
estimate, including the nearly parallel case.
\item Finally sum over the incidences between parents and children
on the same field. Lemma~\ref{ar:propagate} bounds the loss at the
previous level. The proof of Proposition~\ref{ar:supply} iterates
this inequality back to the sources.
\end{enumerate}

\subsection{Rational populations}

The rational counts follow \cite[Section~B.1]{keybreak2}
and \cite[Appendix~B]{keybreak3}. We keep the original sampling
measure, including addresses at which the search is empty.
The restrictions on admissible roots and spacing address the
issues raised in \cite[Section~3]{sulmone}.

We use the unconditioned field draw throughout this appendix, with
the finite coefficient rejection symbol assigned zero contribution
to counts. Failed setup is accounted for once at the end. Fix
\(k\ge15\) and let \(N\) tend to infinity through the rough inputs.
Constants, including positive constants in exponential savings, may
depend on \(k\). They are uniform over the levels of that schedule.

Write \(Y,y,V\) for a box's parent bound, child bound and width.
In the main field these are \(Y_i,Y_{i+1},V_i\). In the auxiliary
case their log sizes in units of \(H\) tend to \(P,T,e\). We use
\(D^{O(1)}\) for factors bounded by a fixed power of \(D\), including
polynomials in \(n_b\).

\paragraph{Marking one root.}
Write \(g=(Q,r_f)\) for the rational draw. For a marked algebraic
prime \(q>B_A\) and residue \(s\bmod q\), let
\(R_{q,s}\) be the event
\[
 r_f-Qs\ne0\bmod q,\qquad F(s,1)=0\bmod q .
\]
The first condition is called admissibility. It is necessary for the
second since \(F(r_f,Q)=N\), \(q\nmid QN\). The measure used at a
mark, for any nonnegative function \(Z\) of the address and field,
is
\[
 \int Z\,d\mathcal M_q
  =\sum_{s\bmod q}\mathbb E_{g,F}\bigl[\mathbf1_{R_{q,s}}Z(g,s,F)\bigr].
\]
Use a single dummy residue, \(q=1\), and a sure event for an
unmarked count.

The reference address measure \(\nu_q\) draws
\(g\) and an independent uniform residue. Denote a full rational
address by \(z_0=(g,s)\). We condition on \(z_0,R_{q,s}\) only
at admissible addresses. In particular, the measure at a mark
counts each realised root once. It does not divide by the number
of roots of the polynomial.

For each admissible address the weight of its root equation is
\((1+o(1))/q\). Indeed the constant free coefficient enters with
unit multiplier \(2(Qs-r_f)\). The mass of any residue of a
discrete Gaussian of width \(\sigma_f\) differs from \(1/q\)
by \(O(1/\sigma_f)\), by integrating the discrepancy of at most
one in each interval of consecutive integers under the graph of
the weight.

More generally distinct evaluations modulo a prime have
a Vandermonde minor of full rank. For up to two parent equations
and one common child the product of the indices is at most
\(Y_1^2Y_2\) in the main field. The logarithmic margin in units of
\(\log Y_0\) is \(2\alpha_{\rm box}-2u-u^2>.0123\), where
\(u=.5001/1.22\).

In the auxiliary case the log index is \(O_k(H)\).
Thus the identical argument in all coordinates followed by CRT
gives relative flatness also on these joint events. A prescribed
rational prime does not impose a coefficient equation.

The finite Gaussian implementation may be compared before any
conditioning. Truncation at \(n_b^{10}\) times the width,
dyadic approximation of the weights and bounded rejection give
total discrepancy at most \(e^{-n_b^{10}}\) eventually. For example
the tail beyond \(n_b^{10}\sigma_f\) is bounded by
\(e^{-\pi n_b^{20}/2}\) times the ratio of the sums at widths
\(\sqrt2\sigma_f,\sigma_f\), which is bounded by integral comparison.
Uniform integer proposals on this support have inverse acceptance
\(O(n_b^{10})\), and polynomially many precision bits and trials
suffice.

Conditioning loses at most twice the reciprocal of the
original event probability, leaving error below \(e^{-n_b^9}\).
A failed draw has its own outcome. In particular
\[
 \mathcal M_q(\text{all})\le2,\qquad
 d\mathcal M_q(z_0)
   =q\Pr(R_{q,s}\mid g)\,d\nu_q(z_0)\le2\,d\nu_q(z_0)
\]
on rational addresses eventually. These estimates tolerate the
finite error even after multiplication by any \(\exp(O(\log N))\)
population bound.

\paragraph{Which points are counted.}
There are four uses of the rational count. An ordinary source
specifies \(p\) with no mark. An ordinary internal request has
one mark at its parent \(q\le Y\).

For incoming internal incidences
one marks a child \(q\le y\) and leaves the possible parents for
the algebraic test in the next subsection. For incoming source
incidences one marks \(q\le y\) and pools the rational tags of a
single main band, or keeps a single prescribed auxiliary prime.
In particular the argument never needs a main source with both
a fixed rational tag and a fixed child.

Let \(X=MV/8\). Use as numerators the smooth integers in
\([X/2,X]\) for an internal count, the smooth integers in
\([X/(2p),X/p]\) for a fixed rational source, and the union of
\(p\) times these latter sets for an incoming main source band
\(J\). In the union the tag is unique since \(p>B_R\).
Denote the upper endpoint by \(X'\), thus \(X'=X\) for the union.

Write \(\mathcal U,\mathcal B\) for the numerator and prime
denominator sets, deleting nonunits modulo \(q\) and the forbidden
denominator \(p\) where applicable. Their sizes are comparable to
\(\rho X'\) and \(V/\log V\), with
\(\rho=\sum_{p\in J}\rho_p/p\) in the pooled case.
An auxiliary incidence with \(p=q\) is empty by \(F(r_f,Q)=N\).
The rational reference is
\(m=|\mathcal U||\mathcal B|/(Mq)\).

The smoothness loss for \(\log X'\sim vW,\ \log B\sim bH\) is
\[
 -\log\rho_{\rm smooth}
 =(1+o(1))\frac{\log X'}{\log B}\log\frac{\log X'}{\log B}
 =(v/(3b)+o(1))H.
\]
Indeed the saddle point \(\beta\) of the truncated Euler product
satisfies \(\sum_{p\le B}\log p/(p^\beta-1)=\log X'\).
Partial summation gives \((1-\beta)\log B\sim\log U\) for
\(U=\log X'/\log B\asymp D^{1/3}\).

The Euler product contributes
\(O(U+\log\log B)\) to the log by the same summation. Tilting the
geometric prime valuations by \(\beta\) gives the matching lower
bound on a dyadic interval \cite{ht86,ht93}. The resulting loss
coefficients for high internal and routed source boxes are bounded by
\[
 \frac{1+\alpha_{\rm box}u/(2\kappa)}{3\delta R},
 \qquad
 \frac{1+(\alpha_{\rm box}-u)/(2\kappa)}{3\delta R}
\]
respectively. At low levels the bound is \(1/(3\delta R)\), and
in the auxiliary boxes it is \(1/(3\delta_u A)\).

Count \(v\equiv t b\bmod Qq\), where \(t=r_f-Qs\), divided by \(p\)
modulo \(Qq\) for an individual rational source. This recovers \(a\)
uniquely. At fixed \(Q\) the sampled \((r_f,s)\) inject into these
residues because the offset interval is shorter than \(Q\).

Before imposing primitivity let \(C_Q(t)\) be this count and
\(L_Q(t)\) its average over the unit coordinate modulo \(Q\) with
the coordinate modulo \(q\) fixed. Thus
\[
 L_Q(t)=\frac1{Q-1}\sum_{b\in\mathcal B}
             \#\{v\in\mathcal U:v\equiv tb\bmod q\}.
\]
For \(q>1\) use character orthogonality modulo \(q\).
We detail the analytic input since it will also be used with a
composite modulus having repeated prime factors.

\paragraph{Smooth integers in one character.}
For a nonprincipal character \(\chi\bmod m_0\), uniformly for
\(x\ge1\) and smoothness bound \(B\ge2\), we use
\begin{equation}\tag{B.1}\label{ar:character}
 \left|\sum_{\substack{n\le x\\ n\in\mathcal S_B}}\chi(n)\right|
 \ll x^{17/32}m_0^{1/32},
\end{equation}
where \(\mathcal S_B\) consists of positive \(B\)-smooth integers
including one.

We derive \eqref{ar:character} from the analytic hypotheses by the
partial Euler product method of
\cite[Proposition~5.1 and Lemma~5.3]{lagariasSound}. For the
underlying prime sum compare \cite[Theorem~13.7]{mvBook}.
Put \(\eta=1/128,\ \sigma=1/2+\eta,\ V_t=2+\log(m_0(2+|t|))\).
For a primitive inducing character \(\chi^*\) the fixed-strip
bound
\[
 \left|\sum_{p\le v}\chi^*(p)p^{-it}\log p\right|
 \ll_\eta v^{1/2+\eta/2}\log^2(2v)\,(V_t+\log(2v))
\]
suffices. To see it, \(L'/L\) on \(\Re s\ge1/2+\eta/2\)
is \(O_\eta(\log(m_0(2+|\Im s|)))\). In fact use a disc centred
at \(2+i\Im s\) with radius \(3/2-\eta/4\). Nonvanishing gives
an analytic logarithm, bounded at the centre by its Euler series.
Summing by parts with the bound \(m_0\) on partial character sums
gives polynomial growth of \(L\) there.

The real-part estimate
for the derivative of the logarithm on the smaller concentric disc
of radius \(3/2-\eta/2\) gives the assertion, with the absolutely
convergent series on the right. Truncated Perron inversion of
\(-L'/L(s+it)\) at \(\lfloor v\rfloor+1/2\), from
\(1+1/\log(2v)\) to \(1/2+\eta/2\) at height \((2v)^2\), now
gives the prime bound. The vertical integral loses at most a
logarithm in the height, the two horizontals cost
\(O_\eta(v(V_t+\log(2v))/(2v)^2)\), and the truncation is
\(O(v\log^2(2v)/(2v)^2)\) by summing inverse distances to the
half-integer. Removing proper prime powers costs
\(O(\sqrt v\log^2(2v))\).

Take \(F_B(s)=\prod_{p\le B}(1-\chi(p)p^{-s})^{-1}\).
For \(\Re s\ge\sigma\), the terms of order two and higher in its
logarithm cost \(O_\eta(1)\). The linear terms through \(V_t^2\)
cost \(O_\eta(V_t^{1-2\eta})\) absolutely.

Beyond this point
partial summation of the preceding prime bound against
\(v^{-\Re s}/\log v\) costs
\(O_\eta(V_t^{1-\eta}\log^2(2V_t))=o(V_t)\) on the strip
\(\sigma\le\Re s\le2\). The primes of the modulus missing from
the inducing character's Euler product cost \(o(V_t)\) as well,
by bounding the sum of \(p^{-\sigma}\) over at most
\(\log_2 m_0\) primes by the sum over that many consecutive integers
starting at two. Thus
\(|F_B(s)|\ll_\eta(m_0(2+|t|))^\eta\).

Use Perron inversion at \(\lfloor x\rfloor+1/2\), now with
height \(T=(2x)^2\), and shift to \(\sigma\).
The bound on the vertical integral is \(O_\eta(x^\sigma(m_0T)^\eta)\)
and that on the horizontals is \(O_\eta(x(m_0T)^\eta/T)\).
The same half-integer truncation estimate applies since all
coefficients have absolute value at most one.
As \(3\eta<1/32\), this proves \eqref{ar:character}.

\paragraph{Expected counts at a fixed residue.}
Use \eqref{ar:character} at each endpoint of the numerator interval.
For \(q=1\) the mean \(L_Q\) is exactly
\(|\mathcal U||\mathcal B|/(Q-1)\). For \(q>1\) its principal
term is \(|\mathcal U||\mathcal B|/((q-1)(Q-1))\).
For each tag of a pooled band, apply Cauchy--Schwarz to the characters.

Orthogonality gives
\[
 \sum_\chi\left|\sum_{b\in\mathcal B}\chi(b)\right|^2\le(q-1)|\mathcal B|(1+V/q).
\]
For one tag set \(x'=X/p\). Omitting the common divisor \(Q-1\),
the error is thus
\[
 \ll (x')^{17/32}q^{1/32}
           \sqrt{|\mathcal B|(1+V/q)} .
\]
Since \(q\le y<V\), division by the principal term for that tag
costs at most \(\exp(o(W))q^{17/32}(x')^{-15/32}\).
The estimate survives summation over tags by positivity.

For an
internal count sum the absolute errors at each denominator, giving
relative error \(\le\exp(o(W))q^{33/32}X^{-15/32}\), valid also
for \(q>V\). In the first case use \(p\le Y_i,\ q\le Y_{i+1}\),
\(\log V\ge\alpha_{\rm box}\log Y_i\), and \(e_i/e_0\to u^i\)
at the fixed routed levels. In the second use \(q\le Y_i\le Y_1\)
for every internal main request.
The savings in units of \(\log M\) are at least
\[
 15/32-\frac{17u+15(1-\alpha_{\rm box})}{64\kappa}>.207,\qquad
 15/32-\frac{(33-15\alpha_{\rm box})u}{64\kappa}>.279
\]
respectively. The second uses the fact that an internal main parent
is at most \(Y_1\).

Auxiliary moduli have logarithm \(o(W)\).
Thus \(L_Q\asymp m\) at admissible addresses. Subdividing both
coordinates into \(\Theta\) pieces, \(\log\Theta=D^{1/6}(\log D)^2\),
gives the corresponding upper bound \(O(m/\Theta^2)\) per cell,
by the interval bounds and the same absolute errors.

\emph{Second moment over the rational addresses.}
At a fixed \(Q\), let \(C(u,s)\) count the ratios \(v/b\)
modulo \(Q,q\), and \(A(u,s)\) the products \(vb\). Write
\(C_2(s),A_2(s)\) for the corresponding sums over units \(u\bmod Q\).
The equalities \(v_1/b_1=v_2/b_2\) are equivalent to
\(v_1 b_2=v_2 b_1\), and interchanging the two denominators
preserves the Cartesian product of the two sampling sets. Therefore
\(\sum C^2=\sum A^2\) and \(\sum C_2^2=\sum A_2^2\). Subtraction gives
\[
 \sum_{u,s}|C(u,s)-C_2(s)/(Q-1)|^2
 =\sum_{u,s}|A(u,s)-A_2(s)/(Q-1)|^2 .
\]
All numerators and denominators are units modulo \(Q\) by the
cutoffs and the factorisations specifying \(\mathcal U\).

Let \(a_j=\#\{(v,b):vb=j\}\), \(T_0=\lceil X'V\rceil\).
Each prime denominator divides \(j\) and determines \(v\),
so \(\sum a_j^2\le\log_2(2T_0)\sum a_j\).
For each residue \(s\bmod q\), including the zero coordinate modulo
\(Q\) and centring over all \(Q\) residues gives an upper bound
by least squares. Additive orthogonality makes this bound
\[
 \frac1Q\sum_{h=1}^{Q-1}|F_s(h/Q)|^2,\qquad
 F_s(t)=\sum_{\substack{j\le T_0\\j\equiv s\bmod q}}a_j e^{2\pi ijt}.
\]
Across the sampling primes the fractions are separated by at
least \(M^{-2}\). We give the short large-sieve argument for this
spacing. For the general separated-frequency estimates see
\cite{mvSieve,mvHilbert}.

For each sample point \(x\) integrate over
\([x,x+M^{-2}]\). The fundamental theorem of calculus bounds
\(|F_s(x)|^2\) by the interval mean of \(|F_s|^2\) plus the
integral of \(2|F_s F_s'|\) on the interval. The intervals have
disjoint interiors. By Cauchy--Schwarz and Parseval the sum is
at most \((M^2+4\pi T_0)\sum_{j\equiv s\bmod q}a_j^2\).

Using \(Q>3M/4\) and summing over \(s\) gives
\[
 \sum_Q\sum_t|C_Q(t)-L_Q(t)|^2
 \ll \frac{M^2+T_0}M\sum_j a_j^2 .
\]
Divide by the address count \(\asymp M^2q/\log M\) and by \(m^2\).
Up to polynomial factors this costs
\(\rho^{-1}(qM/(X'V)+q/M)\). In fact the strip forces
\(1/4<a/b<8/9\) by the bounds on \(Q,r_f,b\), so primality of
\(b\) gives primitivity with no further deletion.
The high main saving follows from \(2\alpha_{\rm box}>1\)
and \(M>Y_i\) by a power margin.

For auxiliary boxes use
\(2e-P-s_*>0\) internally and \(2e-R-T-s_*>0\) at the source,
where \(s_*=1/(3\delta_u A)+(1/\delta_u+\delta_u e)/(3T)\).
In the low main boxes \(2\log_2 V_i-e_i\ge(2w-1)e_A\)
since \(2\alpha_{\rm box}>1\). Even after the algebraic density
loss the saving in units of \(t\log2\) exceeds
\((2w-1)A/\delta-69/60-\zeta-1/(3\delta^2R)>.0311\)
up to \(o(1)\).

For clarity, the first term of the energy bound
uses \(pq/V^2\) at a single source, with \(q=1\) for a main source,
and \(q/V^2\) internally or at a pooled band. Deleting nonunits
costs at most \(X'/q+1\) for a smooth interval, negligible since
\(q\rho_{\rm smooth}\to\infty\) at every actual mark.
For a pooled set apply this deletion to each tag's smooth cofactor.

Choose the grid with \(\lceil\Theta\rceil\) parts on each axis.
The denominator in a cell has population
\(O(|\mathcal B|/\Theta)\) by the prime sum with RH error, since
\(\log\Theta=o(\log V)\). The smooth interval calculation below
gives \(O(|\mathcal U|/\Theta)\) for the numerator, termwise for
a pooled band. Thus the energy bound in a cell has the extra
factor \(\Theta^{-2}\) with the original \(m^2\) normalisation.

Chebyshev's inequality at a constant times \(m/\Theta^2\) and a
union bound over the cells cost \(O(\Theta^4)=e^{o(H)}\).
Call an admissible rational address good if the population
\(M_{z_0}\) lies between fixed positive multiples of \(m\) and
each cell has at most \(Cm/\Theta^2\) points, choosing the constants
from these mean bounds. With \(\mathcal A\) the remaining admissible
addresses, we have proved for some \(a_0>0\)
\begin{equation}\tag{B.2}\label{ar:energy}
 \nu_q(\mathcal A)+\int_{\mathcal A}(M_{z_0}/m)^2\,d\nu_q
 \ll e^{-a_0H}.
\end{equation}
Indeed \(M_{z_0}\le C m+|C_Q-L_Q|\) on the whole address
space. The last integral uses the full, untrimmed energy.

A probability bound alone would not control very large populations
on rare addresses. By the root likelihood bound \eqref{ar:energy}
also holds with \(\mathcal M_q\).

\subsection{A second moment with a common root}

The pair calculation follows \cite[Sections C.1--C.3]{keybreak2}
and \cite[Section C.1]{keybreak3}. We specify the lattice after
division by the parent prime, since its index enters the joint
probability of two candidates.

Write \(B_*=(10+m_b)^3\). Let \(P=(a,b)\) be an eligible primitive
point, \(h=2|G(P)|\), \(v=F(P)/q\), and put
\[
 T_P=\frac{\sigma_f h}{q}
 \left\|(a^{d_f-1},a^{d_f-2}b,\ldots,b^{d_f-1})\right\|_2,
 \qquad X_P=8n_b^{11}T_P .
\]
The test \(f_P(v)\) is the indicator of nonzero \(y\)-smooth
absolute value, or a weighted sum of the indicators
\(|v|\in l\mathcal S_y\) over a complete prime band \(J\) above
\(y\), where \(\mathcal S_y\) denotes positive smooth integers.
Weights have bounded ratio and maximum one. These indicators
are disjoint.

Use the point reference
\[
 R(x,h)=\frac{\Psi(x,y)}x
       \frac{\prod_{p\mid h,\,p\le y}(1-p^{-\beta(x,y)})}
            {\phi(h)/h},\qquad
 c_P=R(X_P,h)\quad\text{or}\quad
 \sum_{\substack{l\in J\\ l\nmid h}}\frac{w_l}l R(X_P/l,h).
\]
The unit correction comes from the compulsory residue modulo \(h\).
An odd prime dividing \(G(P)\) gives \(F(P)=N(b/Q)^{d_f}\)
modulo that prime, a unit. At two use binary irreducibility.
The Gaussian centre \(F_0(P)/q\) is \(o(T_P)\) by the centred
digit bound and \(\log\sigma_f/d_f\to\infty\).

On these ranges \(U=\log x/\log y\asymp d_f\) and
\((1-\beta)\log y\le32\log(8U)\). For the latter restrict the
saddle sum to \(2^{\lfloor(\log_2 y)/16\rfloor}<p\le y\), using
\(\sum_{p\le t}\log p/p=\log t+O(1)\). Differentiation gives
\(-d\log x/d\beta\gg\log x\log y\) since the primes below
\(y^{1/32}\) account for \(o(\log x)\). These estimates control
the saddle after division, in particular the smooth density rises
by at most \(D^{O(1)}\) on division by \(q\le y\).

To see the small-prime estimate in the derivative argument one
can use the interval \(y^{1/16}<p\le y\) directly, giving
\(y^{1-\beta}\le (2U)^{16}\) eventually. Thus the sum through
\(y^{1/32}\) is \(O(\sqrt U\log y)\). The unit multiplier in
\(R(x,h)\) is \(1+o(1)\) uniformly. Indeed for primes up to
\(D^4\) the log cost is
\(O((1-\beta)\log^2(2D))=o(1)\), and there are \(O(W)\)
larger prime divisors, each costing \(O(D^{-3})\).
The local calculation below gives for \(1\le b\le y^{C}\)
at any relevant endpoint \(x\)
\begin{equation}\tag{B.3}\label{ar:shift}
 \frac{\Psi(x/b,y)/(x/b)}{\Psi(x,y)/x}
   =(1+o(1))b^{1-\beta(x,y)} .
\end{equation}
This includes a prescribed parent division since
\(\log Y=O_k(\log y)\).

Endpoints for different points in a fixed box vary in logarithm
by \(O(d_f+\log n_b)\). As \(1-\beta=O(1/d_f)\), their densities
have bounded ratio.

In a band \(J=(P_0,2P_0]\), primes dividing
\(h\) remove at most \(O(W/\log P_0)\) of the
\(\asymp P_0/\log P_0\) primes. For weights chosen before the
field draw with \(0<\omega\le w_l\le1\), \(c_P\) is therefore
comparable to the density after one band division times
\(1/\log P_0\). All constants may depend on this fixed \(\omega\).

\paragraph{Size of the reference mean.}
Let \(c\) denote a deterministic reference comparable to all the
\(c_P\) in a test. The main recurrence gives
\(\log X_P/\log y\le(\theta_i+o(1))d_f\), as verified explicitly
below. The auxiliary log endpoint is
\((1/\delta_u+\delta_u e+o(1))W\). Using the same saddle
estimate as for the rational cofactor gives losses at most
\(\delta\theta_i/3\) and \((1/\delta_u+\delta_u e)/(3T)\),
respectively, in units of \(H\). Thus \(c\ge e^{-C_\rho H}\)
for some fixed \(C_\rho\), enlarged if necessary to cover each
retained scalar cell below.

In a high main box the log volume
after a single parent division is at least
\((2\alpha_{\rm box}-1)\log Y_i-O(H)\), which dominates \(H\).
In a low box use the margin \(.0311\) above. For auxiliary rows
use \(s_*<c_u\) and the two width inequalities of
Appendix~\ref{sec:schedule}, giving a margin at least \(\zeta\).

For an incoming internal test the complete prime band costs only
\(O(\log\log P_0)\) in log density, and the mark \(q\le y\)
costs no more in log volume than an individual parent \(l>y\).
Likewise pooling a main source band changes the rational log
density from that for one tag's cofactor by \(O(\log\log P_0)\)
and replaces the tag modulus by \(q\).

These comparisons prove
\(mc\ge e^{a_1H}\) for some \(a_1>0\) in every test. On a
good address \(m_*=\sum_P c_P\asymp mc\).

\begin{lemma}[Relative concentration]\label{ar:relative}
For \(Z=\sum_P f_P(F(P)/q)\) let \(\mu_{z_0}\) be its mean
over the coefficient draw at \(z_0\) conditional on \(R_{q,s}\).
For each of the indicated ordinary or complete-band tests, eventually
\[
 \mu_{z_0}=(1+o(1))m_* \quad\text{on good addresses},\qquad
 \mathcal M_q\left(\{z_0\text{ good}\}\cap
       \{|Z-\mu_{z_0}|>\mu_{z_0}/2\}\right)\le D^{-3B_*}.
\]
Moreover \(\int Z^2\,d\mathcal M_q\ll (mc)^2\), and for a fixed
constant \(C\) one has
\begin{equation}\tag{B.4}\label{ar:excess}
 \|(Z-D^C mc)_+\|_{L^2(\mathcal M_q)}
  \le mc\,D^{O(1)}(D^{-7B_*/2}+e^{-a_2H})
\end{equation}
for some \(a_2>0\). The last two assertions include the exceptional
rational addresses.
\end{lemma}

The proof occupies the rest of this subsection. Its structure is
as follows. The count at a point is replaced by a bounded function
of the small primes of its own value. Conditioning two points
on their determinant gives a common divisor, whose distribution
is explicit. The signed error of the replacement is small in
mean square over that divisor. We transfer each conditional mean
to a single progression before multiplying the two signed errors.
Close to parallelism we use a positive estimate and count the
pairs geometrically. The final estimate \eqref{ar:excess} will
permit a linear recursion for losses on the same field.

\paragraph{The joint evaluation lattice.}
For Gaussian mass on lattice cosets compare
\cite[Lemma~2.8]{micciancio}. Here we need uniformity as the
evaluation points and the parent modulus vary. For distinct points \(P_1,P_2\)
write \(\Delta=a_1b_2-a_2b_1\ne0\), a multiple of \(q\).
A unimodular substitution takes the points to \((1,0),(u',\Delta)\)
up to sign, \(\gcd(u',\Delta)=1\). The evaluations of the free form
are exactly \((j,(u')^{d_f-1}j+\Delta t)\), since the remaining
monomials have gcd \(|\Delta|\).

Fixing the root fixes \(j\bmod q\).
The divided values therefore lie on \(k'=|\Delta|/q\) rectangular
grids of periods \(m_i=h_i k'\). Their residues satisfy
\(v_2\equiv(u')^{d_f}v_1\bmod k'\). The largest divisor \(K\) of
\(k'\) prime to \(h_i\) is common to both points by proportionality.
The common content \(t=\gcd(v_i,K)\) occurs on the fraction
\(\phi(K/t)/K\) of grids, since the first residue advances by a
unit modulo \(K\).

On this image the weight is the bivariate Gaussian of the two linear
forms up to negligible relative error. Indeed the integer kernel
consists of forms divisible by the two primitive vanishing linear
factors. Multiplying their product by the monomial basis gives a
basis of length \(O(V^2)\).

Orthogonalise and sum down the resulting
triangular coordinates. For a shifted one-dimensional Gaussian of
width \(s\), Poisson summation bounds relative error by
\(2\sum_{j\ge1}e^{-\pi s^2j^2}\). Here \(s\gg\sigma_f/V^2\)
at every step. This estimate is uniform in the shifts.

If
\(\vartheta\) is the reciprocal sine of the angle of the evaluation
vectors, their first two normalised monomials give
\(\vartheta\ll V^2/|\Delta|\) since \(a/b\) stays bounded away
from one. Thus \(m_i\vartheta/T_{P_i}\le e^{-\Omega(W)}\)
even for a nearly parallel pair. More explicitly,
\(m_i\vartheta/T_{P_i}\ll V^2/(\sigma_f(V/2)^{d_f-1})\)
and \(d_f\log V\gg W\).

Here the angle estimate follows by
ordering the monomials as \((1,a/b,\ldots,(a/b)^{d_f-1})\)
after scaling. The norms are bounded and the determinant of the
first two coordinates has absolute value \(|\Delta|/(b_1b_2)\).
With correlation \(\varrho\) the bivariate weight, in coordinates
\(x_i=(v_i-F_0(P_i)/q)/T_{P_i}\), is proportional to
\[
 \exp\bigl(-\pi[x_1^2+\vartheta^2(x_2-\varrho x_1)^2]\bigr),
 \qquad \vartheta=(1-\varrho^2)^{-1/2}.
\]
Each of the \(k'\) grids is used with the sum of its weights.

Uniformity in the lattice argument comes from
\(\sigma_f/V^2\ge n_b^{10}\) in the main case and
\(\log\sigma_f\gg\sqrt{n_b}\), \(\log V=O_k(H)\)
in the auxiliary case, where \(H=o(\sqrt{n_b})\).
All relative lattice errors are therefore \(o(e^{-n_b^2})\).

A single point has the analogous one-dimensional Gaussian on a
progression of step \(h\). Its kernel basis uses just the one
vanishing factor. We shall use the one-point case also when the
address has no other point.

\paragraph{Choice of cells and cutoffs.}
Put \(L=\log(2D)\), \(z=\lceil D^{8B_*}\rceil\),
\(a_p=\lceil\log z/\log p\rceil\),
\(Q_z=\prod_{p\le z,\,p\nmid h}p^{a_p}\), \(S=(|v|,Q_z)\).
The integer \(Q_z\) is used only in the analysis. Starting at
\(X_P\), divide by \(1+\eta_g\) repeatedly, retaining complete
cells down to \(X_P y^{-C_0}\), and reflect onto the negative
axis. Use
\[
 \eta_g=\frac{D^{-10B_*}}{d_f\Theta^2},\qquad
 U_0=\left\lceil\exp(C_1(H+B_*\log D)\log(2z))\right\rceil .
\]
Choose \(C_0\) so that \(C_0\log y\ge(2C_\rho+10)H\)
eventually and \(C_1>2C_\rho+20\). The choices are consistent:
a fixed power of \(y\) changes the density by only \(D^{O(1)}\)
by \eqref{ar:shift}, so any fixed slack in \(C_\rho\) suffices.

For a cell \(I\) take the uniform law of its integers coprime to
\(h\), denoted by \(P_I\). Define
\[
 d_I(s)=\mathbb E_{P_I}(f_P\mid S=s)\mathbf1_{s\le U_0},
 \qquad U_P(v)=\min(d_I(S),2c_I),
\]
where \(c_I\) uses the lower magnitude endpoint \(x\) of the
cell in place of \(X_P\). Put zero on empty fibres and outside
the retained cells. In particular this replacement depends on
one point alone. Throughout the estimates \(m_0\) denotes either
its progression step \(h\) or the step \(hk'\) in a pair.
Set \(\vartheta=1\) in the single-point case.

\begin{lemma}[Uniform room in the progressions]\label{ar:mesh}
Let \(\nu=\lceil(\log Y/\lambda)B_*^4(\log D)^4\rceil\),
\(B_\nu=(1+z)^{\nu+1}\) and
\(E_\nu=(\sum_{p\le z}1/p)^\nu/\nu!\). For any fixed \(C_2>0\)
and any interval of length \(L_I\ge T_P y^{-C_2}/\vartheta\),
\[
 \frac{m_0 U_0 B_\nu}{L_I}
  +\frac{m_0^{33/32}X_P^{17/32}Y^{15/32}}{L_I}
 \le e^{-\Omega_k(W)},\qquad -\log E_\nu\gg\nu\log D\gg B_*H .
\]
In the last bound the ratio to \(B_*H\) tends to infinity.
These estimates hold for every retained cell and for the central
Gaussian intervals used below.
\end{lemma}
\begin{proof}
By the definition of \(\Theta\), \(\log\eta_g^{-1}=o(H)\).
Further \(\log U_0=O(HL^4)=o(W)\) and
\(\log B_\nu=O((\log Y)L^{20})=o(d_f\log Y)\).
The reciprocal prime sum is \(O(\log\log(2z))\).
Since \(\log\nu\gg\log D\) and \(\log Y\gg H\), Stirling gives
the stated estimate on \(E_\nu\).

The first ratio is at most
\[
 \frac{C V^2}{\sigma_f(V/2)^{d_f-1}}\,
                 U_0 B_\nu y^{C_2},
\]
using \(k'\vartheta\ll V^2/q\) or the single-point estimate
\(q\ll V^2\). This gives the first exponential saving since
\(\log V\asymp_k\log Y\).

For the second ratio use
\(m_0\vartheta\ll MV^3/q\) in a pair, and \(m_0\ll MV\)
at a single point. The same upper bound applies in the latter
case because \(q\ll V^2\). Since \(X_P=8n_b^{11}T_P\),
it suffices to bound
\[
 \left(m_0\vartheta\right)^{33/32} X_P^{-15/32}
                  \exp(O_k(\log Y+\log n_b)).
\]
The actual \(1/q\) in both \(m_0\vartheta\) and \(X_P\)
can only improve this comparison.

The reserve here is exactly the one in Appendix~\ref{sec:schedule},
\[
 \zeta=(2^{-k})^2\le2^{-30},\qquad
 \eta_*=(1+\alpha_{\rm box}/\kappa)\delta^{-3},\qquad
 \eta_0=\eta_*+\zeta .
\]
In particular the interior coefficient is \(\eta_0\). No
additional rate parameter is chosen. In binary log units
\[
 \frac{\log_2 M}{dt}\longrightarrow\delta^{-3},\qquad
 \frac{\log_2(\sigma_f M)}{dt}\longrightarrow\eta_*
\]
in the main field, since \(\sigma_f=V_0^2 n_b^{10}\)
and \(e_0/(dt)\to1/(2\kappa\delta^3)\).
The upper error \(\zeta dt\) in the second comparison is precisely
the slack in the box recurrence. With the width rounded by at most
one bit this gives
\(\log_2 X_P\le \theta_i d e_{i+1}+O(d+\log n_b)\).

For the progression estimate use the lower bound
\[
 \log_2 X_P
 \ge(\eta_*-\zeta)dt+d(\alpha_{\rm box} e_i+v e_A)
                 -O(e_i+e_A+d+\log n_b)
\]
and \(\log_2(m_0\vartheta)\le(\delta^{-3}+\zeta)dt+O(e_i+e_A)\).
Writing \(\alpha_{\rm box}e_i+v e_A=w e_A+\alpha_{\rm box}(e_i-e_A)\)
gives the lower bound on the negative binary logarithm
\[
 g\,dt+\frac{15\alpha_{\rm box}}{32}d(e_i-e_A)
                 -O_k(e_i+e_A+d+\log n_b),
 \qquad
 g=\frac{15(\eta_*-\zeta+w A/\delta)-33(\delta^{-3}+\zeta)}{32}.
\]
Inserting \(A\ge.96149971\) gives
\[
 g\ge
 \frac{15(\eta_*+1.01\cdot.96149971/.83)-33(.83)^{-3}}{32}
       -\frac32\,2^{-30}>.03862147 .
\]
Here \(\eta_*=(1+.5001\cdot415/359)(.83)^{-3}\), so this is
an inequality of rationals. As \(e_A\asymp t\), the error is
\(o(dt+d(e_i-e_A))\) uniformly, and \(dt\asymp W\).

For an auxiliary box, \(\log(m_0\vartheta)\le W/\delta_u+o(W)\)
and \(\log X_P=(1/\delta_u+\delta_u e+o(1))W\).
The saving in units of \(W\) is at least
\((15\delta_u e-18/\delta_u)/32+o(1)>.25\), using
\(\delta_u\ge1.44224,\ e\ge.96149\). This proves the lemma.
\end{proof}

\paragraph{Small prime patterns in a specified residue.}
A residue \(a\bmod m_0\) is allowed if \((a,h)=1\). Write
\(K\) for the largest divisor of \(m_0\) prime to \(h\), and
\(T_c=(|v|,K)\). Thus \((a,m_0)=(a,K)=t\) on an allowed
residue of content \(t\). The case \(m_0=h\) has \(K=t=1\).
Write \(\mathbb E_{I,a}\) for uniform averaging over the integers
of \(I\) in that residue.

\begin{lemma}[Uniformity of a pattern within a content]\label{ar:pattern}
Let \(U(v)\) be a nonnegative function of \(S\), vanishing for
\(S>U_0\). Uniformly over all allowed residues,
\[
 \mathbb E_{I,a} U
 =(1+O(\varepsilon_I))\,\mathbb E_{P_I}(U\mid T_c=t),\qquad
 \varepsilon_I=(\log(2z))^C(E_\nu+m_0 U_0 B_\nu/|I|)
                   +m_0/|I| .
\]
For some fixed \(C\) this error is \(o(e^{-2C_\rho H}D^{-12B_*})\).
The comparison holds also when the right side is zero.
\end{lemma}
\begin{proof}
Reflect a negative cell and its residue simultaneously.
Fix \(s\mid Q_z,\ s\le U_0\), and put \(g_0=(m_0,s)\),
\(m'=m_0/g_0\). Imposing \(s\mid v\) requires \(g_0\mid a\).
Otherwise the pattern is impossible. On writing \(v=su\), the
remaining congruence determines one residue of \(u\bmod m'\),
since \(s/g_0\) is a unit there.

For every prime \(p\mid Q_z/s\)
we require \(p\nmid u\). When \(p\mid m'\) this is forced or
forbidden according as \(p\nmid a/g_0\) or \(p\mid a/g_0\).
These decisions depend only on \(t\) since \(g_0p\mid m_0\).
Let \(\mathcal E\) consist of the remaining primes of \(Q_z/s\),
which are prime to \(m'\).

For a compatible pattern and a subset of \(\mathcal E\) with
product \(d'\), the condition \(d'\mid u\) gives one progression
of period \(sm'd'\) for \(v\). Its count is \(|I|/(sm'd')+O(1)\).
The two Bonferroni sums through consecutive orders \(\nu-1,\nu\)
bracket the desired count. Their main terms differ by at most
\[
 \frac{|I|}{sm'}\!
     \sum_{\substack{J'\subset\mathcal E\\|J'|=\nu}}
           \prod_{p\in J'}\frac1p
 \le \frac{|I|}{sm'} E_\nu .
\]
The corresponding product of avoidance probabilities is bracketed by the same two
sums, by applying the inequalities to independent divisibility
events of probabilities \(1/p\).

The total number of endpoint
errors is at most \(\sum_{i\le\nu}z^i\le B_\nu\).
Thus after division by \(|I|/m_0\) the ideal probability is
\[
 \pi_{s,t}=\frac{g_0}{s}\prod_{p\in\mathcal E}(1-1/p)
\]
with absolute error \(O((g_0/s)E_\nu+m_0 B_\nu/|I|)\).

For incompatible patterns both quantities are zero. Otherwise
the reciprocal product is at most \((\log(2z))^C\) by
\(\sum_{p\le z}1/p\le\log\log(2z)+O(1)\).
Since \(s/g_0\le U_0\), the relative error after division by
the actual count \(|I|/m_0+O(1)\) is \(O(\varepsilon_I)\)
even for the rarest compatible pattern. Lemma~\ref{ar:mesh}
gives the stated size.

Each \(\pi_{s,t}\) is the same for every allowed residue of that
content. Sum the relative inequalities with weights \(U(s)\ge0\),
then average over those residues with their actual cardinalities
as weights. This gives the conditional law under \(P_I\) with
the same relative comparison to the common ideal mean. Dividing
the inequalities costs at most \(2\epsilon/(1-\epsilon)\)
in relative error if the individual error is \(\epsilon<1\).
This step neither adds an error for every possible \(s\) nor
divides by the small probability of the content.
\end{proof}

\paragraph{The size of the proxy.}
For \(m_0=h\) the preceding calculation gives
\[
 P_I(S=s)=(1+O(\varepsilon_I))\,s^{-1}
              \prod_{p\mid Q_z/s}(1-1/p)
 \quad(s\mid Q_z,\ s\le U_0).
\]
For the smooth numerator, first impose \(s\mid v\) and remove
the primes dividing \(h\) and \(Q_z/s\) from \(v/s\).
Write \(x\) for the lower endpoint, let \(\beta=\beta(x,y)\),
and use the ordinary test for the moment. We claim
\begin{equation}\tag{B.5}\label{ar:tilt}
 d_I(s)=(1+o(1))R(x,h)s^{1-\beta}
       \prod_{p\mid Q_z/s}\frac{1-p^{-\beta}}{1-p^{-1}}
                    \qquad(s\le U_0,\ s\mid Q_z).
\end{equation}
For a band sum the corresponding formulas with \(x\) replaced
by \(x/l\) and weights \(w_l/l\) for \(l\nmid h\). Indeed \(l>y>z\)
is prime to \(Q_z\), and division of a multiple of \(l\) leaves
the pattern unchanged. The denominator remains the full original
cell count. In particular the extra \(1/l\) comes from the
length of the divided interval.

\emph{Uniformity in the endpoint.}
We use the saddle-point method of
\cite[Theorems 1 and 3]{ht86} and
\cite[Corollary~1.7 and Theorems 5.1--5.2]{ht93}.
Write \(Y'=\log y,\ U=\log x/Y'\)
at the endpoint after any prescribed parent division.
Give a smooth integer \(n\) mass proportional to \(n^{-\beta}\).
The characteristic function of \(\log n\) satisfies
\[
 \log\phi(t)=\sum_{p\le y}\sum_{j\ge1}
      p^{-j\beta}(e^{itj\log p}-1)/j .
\]
Removing primes in a coprimality condition deletes their summands.

The removed primes divide \(h\) or are unsaturated in \(Q_z\).
Their contributions to mean and variance are \(O((\log(2z))^3)\)
by partial summation up to \(z\) and the bound on the number
of prime divisors of \(h\) above \(z\). The original mean is
\(\log x\), variance \(s_0^2\asymp U(Y')^2\) by the derivative
estimate and cubic remainder \(O(U|tY'|^3)\) by geometric summation.

For \(|t|\le1/Y'\) the terms with \(j=1\) give
\(|\phi(t)|\le\exp(-c s_0^2t^2)\).
For \(1/Y'\le|t|\le\exp(U^{3/4})\) use the top band of log width
\(2w=Y'/(128\log(8U))\). There \(p^{1-\beta}\gg U\)
by the saddle equation and the bound on \(1-\beta\). The normalised
sum of \((\log p)/p\) twisted by \(p^{it}\) has modulus at most
\(|\sin(wt)/(wt)|+O(e^{-cY'})\), by the prime sum argument of
Section~\ref{ar:recognition}. Deleting divisors of \(h\) in that
band costs another exponentially small error.
Since \(1-|\sin v/v|\gg\min(v^2,1)\), the real part of the
logarithm is at most \(-cU/\log^3(8U)\).

For a cell of logarithmic length \(\lambda'\) add independent
Gaussian noise of standard deviation \(\lambda'/U^3\). Here
\(\log(1/\lambda')=o(U^{3/5})\). The Gaussian transform removes
frequencies above \(\exp(U^{3/4})\), and the preceding bounds make
the integral outside \(|t|\le\log(8U)/s_0\) negligible relative
to \(1/s_0\). Inside, the cubic remainder tends uniformly to zero.
The shift by \(\log s\le\log U_0=O(Y'\log^5(8U))\)
and the change of mean are \(o(s_0/\log(8U))\).

Fourier inversion thus gives density
\((1+o(1))/(\sqrt{2\pi}s_0)\) throughout the shifted interval.
Expand and contract both ends by \(\lambda'/U\) to remove the
noise, whose tail beyond that distance is \(O(e^{-U^4/2})\).
Undoing the tilt gives the factor \(s^{-\beta}\) and the deleted
Euler factors above.

For prefix normalisation integrate against
\(e^{-\beta v}\) for log distance \(0\le v\le\log^2(8U)\)
below the endpoint, using successive cells of the same log length.
The remaining tail is negligible since \(s_0\) is polynomial in
\(U\).

More explicitly, putting \(Z_\beta=\prod_{p\le y}(1-p^{-\beta})^{-1}\),
we obtain for \(0\le\log b\le O(Y'\log^5(8U))\)
\[
 \Psi(x/b,y)\sim
 \frac{Z_\beta(x/b)^\beta}{\beta\sqrt{2\pi}s_0}.
\]
Taking the ratio to the formula at \(b=1\) proves
\eqref{ar:shift}. For the cell after division by \(s\) and
deletion of a set of primes \(\mathcal D\) as above the formula is
\[
 (1+o(1))\frac{|I|}{x}\,
 \frac{Z_\beta(x/s)^\beta}{\sqrt{2\pi}s_0}
             \prod_{p\in\mathcal D}(1-p^{-\beta}).
\]
Dividing by \((1+o(1))|I|(\phi(h)/h)P_I(S=s)\) and using
\(\beta=1+o(1)\) proves \eqref{ar:tilt}. The same calculation
with no deleted factors gives the rational cell bound in the
preceding subsection.

Its hypotheses hold there with \(y\)
the rational cutoff, relative cell size comparable to \(\Theta^{-1}\),
and the same \(U\asymp D^{1/3}\). A dyadic interval follows by
summing such cells, or by subtracting the two prefix estimates.

The product of the unit corrections
differs from one by \(O((1-\beta)(\log z)^2)\).
For all \(s\le U_0\) the upper bound is
\(d_I(s)\le c_I\exp(O(L^5))\), by the tilted upper bound and
\((1-\beta)\log U_0=O(L^5)\). These comparisons hold on the
retained intervals since their relative lengths exceed \(y^{-5/12}\)
eventually.

A direct tail estimate is
\[
 \Pr(S>s)\ll(\log(2z))^{O(1)}s^{-1/\log(2z)}
                    +O(szh/|I|).
\]
Indeed a product exceeding \(s\) has a divisor in \((s,sz]\)
made of these primes. Sum reciprocal divisors after multiplying by
\((d/s)^{1/\log(2z)}\), and count the incomplete periods separately.
At \(s=\exp(L^{16})\) the bound absorbs the squared clipping
loss and the factor \(\exp(O(L^5))\). At \(U_0\) the absolute
error is \(o(c_I^2D^{-12B_*})\). Indeed \(\log z=O(L^4)\), so the first tail at
\(\exp(L^{16})\) is \(O(e^{-c'L^{12}})\), and the lower order
incomplete-period term is covered by Lemma~\ref{ar:mesh}.

For a single progression modulo \(h\) with Gaussian weight,
the mass of multiples of each such divisor \(d'\) is
\(O(1/d'+h/T_P)\) by summing the Gaussian with step \(hd'\).
This proves the same first tail bound with a negligible endpoint
term.

The part below \(X_P\exp(-L^{16})\) has probability at most
\(O(n_b^{11}\exp(-L^{16})+h/T_P)\), and the part above \(X_P\)
is negligible by Gaussian decay. On the remaining cells
\eqref{ar:shift} gives \(c_I/c_P=1+o(1)\), as
\((1-\beta)L^{16}=o(1)\). The same bound applies to
\(s^{1-\beta}\) for \(s\le\exp(L^{16})\).
Consequently, on the actual single-point law,
\begin{equation}\tag{B.6}\label{ar:typical}
 0\le U_P\le D^{C}c_P,\qquad
 \Pr\bigl(|U_P/c_P-1|>\gamma_D\bigr)=o(D^{-8B_*})
\end{equation}
for a uniform \(\gamma_D=o(1)\). These conclusions concern
individual points and require no joint independence.

\begin{lemma}[Projection to the common content]\label{ar:project}
For the conditional signed means \(A_t=\mathbb E_{P_I}(f_P-U_P\mid T_c=t)\)
one has
\begin{equation}\tag{B.7}\label{ar:projection}
 \sum_{t\mid K}\frac{\phi(K/t)}K |A_t|^2
       \ll c_I^2 D^{-8B_*+O(1)} .
\end{equation}
\end{lemma}
\begin{proof}
First bound every conditional mean of \(f_P\) by \(D^{O(1)}c_I\).
The number of integers with \(T_c=t\) among units modulo \(h\) in
the cell equals
\[
 \frac{|I|}{t}\frac{\phi(h)}h
     \frac{\phi(K/t)}{K/t}\left(1+O(hK/|I|)\right).
\]
Indeed the conditions have period \(hK\), and the incomplete
period has no more representatives than one full period.
For a smooth \(t\), drop all coprimality conditions in the numerator
after division by \(t\) and apply the cell estimate at \(x/t\),
or \(x/(tl)\) if a parent prime \(l\) is specified. A parent
dividing \(h\) cannot occur.

For nonsmooth \(t\) the ordinary
test vanishes. In a band the only possibility is that \(t\)
contains exactly one prime \(l\) above \(y\) to exponent one,
with \(l\in J\). The remaining variable after division by \(t\)
is smooth. There is no \(1/l\) saving in this case, but
\(\Psi(x/l,y)/(x/l)\ll c_I\log P_0\) since \(J\) is complete,
has bounded weight ratio and includes \(\gg P_0/\log P_0\)
primes avoiding \(h\). The remaining factors
\(t^{1-\beta}\) and \(hK/\phi(hK)\) are at most \(D^{O(1)}\)
by \(\log K=O(\log y)\) and \eqref{ar:shift}. This proves the
claimed bound, uniformly even on rare contents.

Let \(V_c=(|v|,(K,Q_z))\), determined both by \(S\) and by \(T_c\).
A disagreement \(T_c\ne V_c\) requires a prime \(p\mid K\)
above \(z\) dividing \(v\) or a prime \(p\le z\) with
\(p^{a_p+1}\mid v\). Each such divisor exceeds \(z\) and is
prime to \(h\). Counting its multiples in each unit residue
modulo \(h\) gives
\[
 P_I(T_c\ne V_c)\ll\omega(K)(1/z+h/|I|)
               \le D^{-8B_*+O(1)}.
\]
Put \(f_0=f_P\mathbf1_{S\le U_0}\),
\(a_t=\mathbb E_{P_I}(f_0-U_P\mid T_c=t)\).
Then \(|a_t|\le M_0=D^{O(1)}c_I\).
In the following identity we average under \(P_I\).
\[
 \mathbb E a_{T_c}^2
 =\mathbb E\bigl[a_{T_c}(a_{T_c}-a_{V_c})\bigr]
    +\mathbb E\bigl[(d_I(S)-U_P)a_{V_c}\bigr].
\]
For the second term first use that \(a_{V_c}\) is a function of
\(T_c\) to remove the first conditioning, then that it is a
function of \(S\) to insert the second.

The first term costs
at most \(2M_0^2P_I(T_c\ne V_c)\). The second is at most
\(M_0 c_I\exp(O(L^5))P_I(S>\exp(L^{16}))\) in absolute value
since clipping is inactive below this threshold. Lastly
\(\|\mathbb E(f_P-f_0\mid T_c)\|_2^2\le P_I(S>U_0)\).
Use the two tail bounds and the complete-period comparison for
the weights to obtain \eqref{ar:projection}.
\end{proof}

\begin{lemma}[From a content to an individual progression]\label{ar:progression}
For every allowed residue \(a\bmod m_0\) of content \(t\),
\[
 \mathbb E_{I,a}(f_P-U_P)=A_t+O(c_I D^{-12B_*}),\qquad
 \mathbb E_{I,a}(f_P+U_P)\ll D^{O(1)}c_I .
\]
\end{lemma}
\begin{proof}
The proxy part is precisely Lemma~\ref{ar:pattern}. For the
observed test write \(m'=m_0/t\), so that \(a/t\) is a unit
modulo \(m'\). Dividing by \(t\) and applying orthogonality gives
\begin{align*}
 \sum_{\substack{v\in I\\v\equiv a\bmod m_0}} f_P(v)
 &=\frac1{\phi(m')}\sum_{\substack{v\in I\\(v,m_0)=t}} f_P(v)\\
 &\quad+
 \frac1{\phi(m')}\sum_{\chi\ne\chi_0\bmod m'}
         \overline{\chi(a/t)}
         \sum_{n\in I/t}\chi(n) f_P(tn).
\end{align*}
The first term is exactly the pooled count divided by the number
of phases of that content. Indeed \((v,m_0)=t\) means
\((v,h)=1\) and \(T_c=t\).

For the second term reflection
preserves absolute errors. If \(t\) is smooth the ordinary inner
sum costs \(O((X_P/t)^{17/32}(m')^{1/32})\) by
\eqref{ar:character} at two endpoints. In a band, factor off
the parent prime \(l\). A prime dividing \(m'\) contributes zero
and the others cost an additional factor at most
\(\sum_{l\in J}l^{-17/32}\ll Y^{15/32}\).

If \(t\) is nonsmooth only the unique parent case from
Lemma~\ref{ar:project} can contribute, and \(n\) itself must
then be smooth. This proves the absolute error bound
\[
 O\bigl(X_P^{17/32}m_0^{1/32}Y^{15/32}\bigr)
\]
for the entire second term, also for an arbitrary subinterval
of \([-X_P,X_P]\) by splitting at zero. There is no loss of
\(\phi(m')\) in this estimate.

Each individual residue has \(|I|/m_0+O(1)\) representatives.
Averaging these cardinalities over the \(\phi(m')\) residues
of content \(t\) gives the same bound. After normalisation
the first term thus differs from the \(P_I\)-conditional mean
by \(O(m_0/|I|)\) in absolute value. Lemma~\ref{ar:mesh} makes
both this error and the normalised second term \(e^{-\Omega_k(W)}\).
Since \(c_I\ge e^{-C_\rho H}\) the claimed signed bound follows.
The positive bound follows from the content upper bound and
\(U_P\le2c_I\).
\end{proof}

To emphasise the order of these comparisons, \eqref{ar:projection}
alone does not imply a small error on every residue. The transfer
lemma identifies the signed mean on each residue with \(A_t\)
up to a uniform error. The quantity \(A_t\) can still be large
at a rare \(t\). The two grids in a pair will be averaged with
exactly the content weights of \eqref{ar:projection}.

\paragraph{A positive bound without an angle restriction.}
We treat nearly parallel points separately as in
\cite[Section~C.2]{keybreak3}. For such vectors the conditional Gaussian can be much
narrower than either marginal. We need a counting argument uniform
in the centre of an interval of this narrower width.
If \(I'\subset[-X',X']\) has length \(b'\) with
\(2y\le b'\le X'/2\) and \(\log(2X'y/b')=O_k(\log y)\), then
\begin{equation}\tag{B.8}\label{ar:anywhere}
 \#\{v\in I':0<|v|\in\mathcal S_y\}
 \ll b'\log(2y)\frac{\Psi(X',y)}{X'}
         \left(\frac{2X'y}{b'}\right)^{1-\beta(X',y)} .
\end{equation}
Here \(X'\) is a relevant scalar endpoint, possibly divided by
a band prime. For a smooth number larger in magnitude than
\(b'/y\), multiply its prime factors in any fixed order up to
the first product exceeding \(b'/y\). This gives a smooth
divisor \(d'\in(b'/y,b']\). There are at most \(2b'/d'\)
multiples of each such divisor in \(I'\).

Split the sum of
reciprocals into \(O(\log(2y))\) dyadic intervals and use
\eqref{ar:shift} at the upper endpoints between \(b'/(2y)\)
and \(2b'\). Smaller magnitudes cost at most \(2\Psi(2b',y)\)
and satisfy the same bound.

\begin{lemma}[Positive pair bound]\label{ar:angle}
At every admissible address, including the exceptional rational
addresses, each distinct pair of eligible points satisfies
\[
 \mathbb E\bigl[(f_{P_1}+U_{P_1})(f_{P_2}+U_{P_2})
                     \mid z_0,R_{q,s}\bigr]\ll D^{O(1)}c_{P_1}c_{P_2}.
\]
\end{lemma}
\begin{proof}
Consider one Cartesian grid, with steps \(m_i=h_i k'\).
Write \(T_i=T_{P_i}\), \(b_i'=F_0(P_i)/q\), \(\tau=T_2/\vartheta\)
and \(g_a(x)=\exp(-\pi x^2/a^2)\).
The joint weight at \((v_1,v_2)\) is
\[
 g_{T_1}(v_1-b_1')\,g_\tau(v_2-c(v_1)),\qquad
 c(v_1)=b_2'+\varrho T_2(v_1-b_1')/T_1 .
\]
For a progression of step \(m_0\) and Gaussian width \(a\) equal
to \(T_1\) or \(\tau\) as appropriate, the sum lies between
\(a/(2m_0)\) and \(2a/m_0\), uniformly in centre, by the Gaussian
summation estimate since \(m_0/a\le e^{-\Omega(W)}\).
The part beyond \(n_b a\) from the centre is at most
\(4(a/m_0)t_0\), \(t_0=e^{-\pi n_b^2/2}\), by comparison with
\(t_0g_{2a}\).

Use the central interval of length \(L_I=2n_b a\) in each
coordinate. For the second use only first coordinates inside
their central interval. Thus even the moving centre is bounded
by \((n_b+1)T_2\) in magnitude. These intervals lie in
\([-X_P,X_P]\) and have length at most \(X_P/2\).

We claim
that the unweighted sum of the test in each such progression
is at most \(D^{O(1)}c_P L_I/m_0\), uniformly in the moving
centre. Use the character expansion in Lemma~\ref{ar:progression}
on this interval. Its normalised error is still exponentially
small by Lemma~\ref{ar:mesh}.

In the principal term, after
dividing by the content \(t\), drop unit conditions for an upper
bound. For smooth \(t\) apply \eqref{ar:anywhere} to length
\(L_I/t\) with containing endpoint \(X_P\). After normalisation
by \(L_I/m_0\) the result is bounded by a constant times
\[
 \frac{m_0/t}{\phi(m_0/t)}\,\log(2y)
 \frac{\Psi(X_P,y)}{X_P}
 \left(\frac{2X_Pyt}{L_I}\right)^{1-\beta(X_P,y)} .
\]
For a band use \(L_I/(tl)\) and \(X_P/l\), gaining \(w_l/l\)
and keeping the same tilt argument.

For nonsmooth \(t\) with
one required parent use \(L_I/t\) and \(X_P/l\), which only
decreases the tilt argument. The missing \(1/l\) then costs a
polynomial by completeness of the band as in Lemma~\ref{ar:project}.

To verify the interval conditions, \(t\mid k'\), so
\[
 t\vartheta\ll V^2/q,\quad
 \frac{2X_Pyt}{L_I}\ll n_b^{11} yV^2/q,\quad
 \frac{L_I}{tl}\gg
 \frac{\sigma_f M V^{d_f-2}}{l}\exp(-O(d_f+\log n_b))\ge 2y
\]
eventually for any \(l\le Y\). The last inequality follows from
\(d_f\log V\gg W\) and \(\log Y=O_k(\log V)\).
Thus the tilt costs \(D^{O(1)}\). This proves the claim.
The proxy is bounded pointwise by \(D^{O(1)}c_P\).

In units of \((T_1/m_1)(\tau/m_2)\) the normalising mass on
the grid is at least \(1/4\). Summing the inner coordinate
first, the contribution with central first coordinate to the
numerator for \(f_{P_1}f_{P_2}\) is bounded by
\((D^{C}c_{P_1}+4t_0)(D^{C}c_{P_2}+4t_0)\), absorbing \(2n_b\)
in the polynomial. The remaining outer coordinates cost at most
\(8t_0\).

The one-coordinate argument bounds each marginal by
\(D^{O(1)}c_P\) (or use the single progression of step \(h\)).
The proxy bound handles the mixed terms after summation over
grids. All bounds survive the lattice and finite-sampler errors
since \(t_0=o(c_{P_1}c_{P_2}D^{-12B_*})\). This proves the
lemma without a lower bound on the angle.
\end{proof}

\begin{proof}[Completion of the proof of Lemma~\ref{ar:relative}]
Write \(Z'=\sum_P U_P\), with the arguments understood.
We first estimate the signed pair contribution for
\(\vartheta\le\Theta\). Consider two retained cells meeting
\(|x_i|\le n_b\) in the standardised coordinates of the joint
Gaussian. Their coordinate diameters are \(O(n_b\eta_g)\).
The two partial derivatives of the quadratic exponent have
absolute value \(O(n_b\Theta^2)\) throughout the product.
Its weight thus varies relatively by
\(O(n_b^2\Theta^2\eta_g)=D^{-10B_*+O(1)}\).
Every grid contains
\(\prod_i(|I_i|/m_i)(1+O(e^{-cW}))\) points there.

For the uniform law on each such rectangle the signed product
factors into its two means, since the two progressions form
a Cartesian product. By Lemma~\ref{ar:progression} these are
\(A_{i,t}+O(c_{I_i}D^{-12B_*})\), and the two absolute means
are bounded by \(D^{O(1)}c_{I_i}\). Consequently replacing the
Gaussian by the uniform law costs at most
\(D^{-10B_*+O(1)}c_{I_1}c_{I_2}\), including the variation
of mass between grids.

The main term averaged over grids is
bounded by
\[
 \left|\sum_{t\mid K}\frac{\phi(K/t)}K A_{1,t} A_{2,t}\right|
 \le \prod_{i=1}^2
       \left(\sum_{t\mid K}\frac{\phi(K/t)}K |A_{i,t}|^2\right)^{1/2}
 \ll D^{-8B_*+O(1)}c_{I_1}c_{I_2}
\]
by \eqref{ar:projection}. All these comparisons are relative to
the mass of the rectangle, so averaging over rectangles does not
multiply the error by the number of cells.

By \eqref{ar:shift},
\(c_{I_i}\ll D^{O(1)}c_{P_i}\).
The omitted marginal tails cost \(O(e^{-c n_b^2})\) at the
upper end and \(O(n_b^{11}y^{-C_0}+h/T_P)\) at the lower end
by single-point Gaussian summation. The choices of \(C_0\) and
\(C_\rho\) absorb these costs into the signed bound.

For a single point use the same argument with \(m_0=h,\ K=1\).
In that case \eqref{ar:projection} gives
\(\mathbb E(f_P-U_P)=O(c_PD^{-4B_*+O(1)})\).
Together with \eqref{ar:typical} this proves the asserted mean.

For \(\vartheta>\Theta\), the angle bound implies
\(|a_1/b_1-a_2/b_2|\ll1/\Theta\).
Use \(v_{\rm full}=r_fb-Qa\), equal to \(pv\) in a fixed source
and to the rational numerator itself for a pooled source or an
internal count. At each fixed first point the second must lie in
a strip
\[
 |v_{\rm full}-(r_f-Qa_1/b_1)b|\ll MV/\Theta .
\]
In each denominator grid interval of length \(O(V/\Theta)\)
this restricts the numerator to \(O(1)\) grid intervals, also
after division by a fixed \(p\). Hence at most \(O(\Theta)\)
cells are touched.

On a good rational address the number of
ordered pairs in this case is \(O(m^2/\Theta)\), and
Lemma~\ref{ar:angle} bounds their total absolute contribution.
On the diagonal use \(f_P^2\le f_P\) and
\(U_P^2\le 2U_P\) for large \(N\). Thus
\[
 \frac{\mathbb E[(Z-Z')^2\mid z_0,R_{q,s}]}{m_*^2}
 \ll \frac1{m_*}+\frac{D^{O(1)}}\Theta+D^{-8B_*+O(1)}
 \le D^{-7B_*}.
\]
Here \(B_*\log D=O((\log D)^4)=o(\log\Theta)\).

To centre at the realised mean, let \(J_0\) be the sum of \(c_P\)
over points violating \eqref{ar:typical}. Its expectation is
\(o(m_*D^{-8B_*})\) and \(J_0\le m_*\).
Then \(|Z'-m_*|\le\gamma_Dm_*+(1+D^C)J_0\).
This proves \(\mathbb E[(Z')^2]=O(m_*^2)\) on good addresses.
Except on probability \(O(D^{-7B_*})\), both \(|Z-Z'|\)
and \(|Z'-m_*|\) are at most \(m_*/8\), by Chebyshev and
Markov respectively. Since \(\mu_{z_0}/m_*\to1\) uniformly,
the half-mean assertion follows, with room for integration
against \(\mathcal M_q\).

Finally, on \(\mathcal A\) the diagonal and Lemma~\ref{ar:angle}
give the positive bound
\(\mathbb E(Z^2\mid z_0,R_{q,s})\le
D^{O(1)}(c M_{z_0}+c^2M_{z_0}^2)\), even if \(M_{z_0}=0\).
By \eqref{ar:energy} its integral divided by \((mc)^2\) is at
most \(D^{O(1)}((mc)^{-1}+e^{-a_0H})\), exponentially small in
\(H\). On good addresses \(Z'\le D^Cmc\) after increasing \(C\),
so the positive excess there is bounded pointwise by \(|Z-Z'|\).

Combining these two estimates proves \eqref{ar:excess} as well
as the full second moment. In particular no positive mean is
asserted at every residue. A mark \(q>V,\ s=0\), for example,
can leave the rational set empty.
\end{proof}

\subsection{Loss at a parent caused by unsuccessful children}

We adapt the weighted propagation argument of
\cite[Section~D.2]{keybreak2} and \cite[Sections D.1--D.3]{keybreak3}.
The weight counts incoming candidate occurrences, so a single
exceptional child may contribute more than once.

Fix one sampled field before any search coins are read.
Declare labels at or below \(B_A\) good.

Work backwards. If
\(l\le y\), copy the verdict from the next box. An active parent
\(y<l\le Y\) with root \(t\) is good if its numerical condition
and rational tests pass, \(\mu/2\le Z\le3\mu/2\) for its own
ordinary count, and at least \(\mu/4\) candidates are clean.
Here \(\mu\) is the coefficient mean on that very address.

For this lower bound require every distinct prime \(q>B_A\)
in the divided smooth algebraic value to have a good next label,
even when parity or a terminal bad-prime column would dispense
with the call. Require numerical goodness above base in the main
field. The auxiliary field uses the all-input gate. These are
analysis predicates and can inspect the entire fixed field.

For a bad-label event \(\mathcal B_{i,l}\), as a function of the
residue and field at level \(i\), put
\[
 E_i=\sum_{B_A<l\le Y}\frac{\mathcal M_l(\mathcal B_{i,l})}{l}
     =\sum_{B_A<l\le Y}\frac1l\sum_{t\bmod l}
                 \Pr(R_{l,t}\cap\mathcal B_{i,l,t}),
\]
with sums over primes. The endpoint has \(E_i=0\).
Only positive internal depths of the main schedule occur here.
For the auxiliary schedule take \(Y\) to be the current
internal parent bound.

\begin{lemma}[Loss in one descent step]\label{ar:propagate}
There are constants \(C,a>0\), independent of the depth, for which
\[
 E_i\le D^C\bigl(E_{i+1}+D^{-3B_*/2}+e^{-aH}\bigr).
\]
The same upper bound, with \(i\) the source box, applies to the
expected fraction of failed source primes in any one main band
and to the failure probability of one fixed auxiliary source.
\end{lemma}
\begin{proof}
Use the deterministic reference
\[
 X_i=16n_b^{11}\sigma_f M V^{d_f},\qquad
 c_i(v)=\frac{\Psi(X_i/v,y)}{X_i/v},\qquad
 T_i^{\rm rat}=\rho_i V^2/\log V ,
\]
where \(\rho_i\) is the internal rational density and \(v\)
accounts for prescribed algebraic divisions. The log difference
between \(X_i/q\) and \(X_P\) is \(O(d_f+\log n_b)\).
Thus \eqref{ar:shift} and the unit correction justify fixed-factor
comparison with this common reference. In particular
\[
 c_i(ql)/c_i(l)\ll D^{O(1)},\qquad
 c_i(q)/c_i(1)\ll D^{O(1)} \qquad(q\le y).
\]
The first bound uses the saddle at \(X_i/l\) after the parent
division. The ratio of the largest to smallest \(c_i(l)\)
on one octave is bounded by an absolute constant eventually.

\emph{A deterministic incidence inequality.}
At parent \((l,t)\) with good rational address, the mean is
at least \(c_0\bar\tau(l)\) for a fixed \(c_0>0\), where
\(\bar\tau(l)=T_i^{\rm rat}c_i(l)/l\).
If only the clean threshold fails, more than \(\mu/4\) candidates
are lost. Write \(X_{l,t;q,s}\) for the number of parent
candidates with \(q\mid F(P)/l\) and \(a/b=s\bmod q\).
The denominator \(b\) is prime and \(b>y\ge q\). Each incidence
has \(R_{q,s}\) since the parent and child primes are distinct
and \(q\nmid NQ\).

Let \(O_{l,t}\) denote direct numerical,
rational or ordinary failure. Field by field one has
\begin{align*}
 \frac{\mathbf1_{R_{l,t}}\mathbf1_{\mathcal B_{i,l,t}}}{l}
 &\le \frac{\mathbf1_{R_{l,t}}\mathbf1_{O_{l,t}}}{l}\\
 &\quad+\frac{4}{c_0l\bar\tau(l)}
       \sum_{q,s} X_{l,t;q,s}\mathbf1_{\mathcal B_{i+1,q,s}} .
\end{align*}
This overcounts a candidate with several bad children. A repeated
prime needs only one incidence. For each fixed \(l\) and point
there is at most one parent residue, since \(l\nmid b\) in the
actual parent search.

\emph{Accumulation at a fixed child.}
Sum the inequality over active \(l,t\), group by \(q,s\), and
bound the incoming weight \(I_q\) by dropping the parent
denominator restrictions after using that uniqueness. The part
from each octave \(J=(P_0,2P_0]\) is bounded by the sum over
child-marked eligible rational points of
\[
 \sum_{l\in J} a_l\,
       \mathbf1_{\{|F(P)|/q\in l\mathcal S_y\}},\qquad
 a_l=\frac1{l\bar\tau(l)}=\frac1{T_i^{\rm rat}c_i(l)} .
\]
We have put the fixed constant \(4/c_0\) outside \(I_q\).
The division by \(q\) occurs on the child's own root event.
The endpoints \(y,Y\) are powers of two, so every octave used
here is complete.

Divide its weights by \(a_J=\max_{l\in J}a_l\)
to apply Lemma~\ref{ar:relative}. Its rational reference is
\(m_J\asymp T_i^{\rm rat}/q\) and its point reference is
comparable to
\(c_J=\sum_{l\in J}(a_l/a_J)c_i(ql)/l\).
Consequently
\[
 \sum_J a_Jm_Jc_J\ll
    \frac1q\sum_{y<l\le Y}\frac{c_i(ql)}{l c_i(l)}
 \le D^{O(1)}/q .
\]
The deterministic cap in \eqref{ar:excess} sums to at most
\(D^{C'}/q\) after the weights are restored.

Using
\((\sum x_j)_+\le\sum(x_j)_+\) and the triangle inequality in
\(L^2(\mathcal M_q)\) gives
\[
 \|(I_q-D^{C'}/q)_+\|_2
 \le \frac{D^{O(1)}}q\bigl(D^{-7B_*/2}+e^{-a_2H}\bigr).
\]
This step needs no independence between octaves.
For any child event \(\mathcal B\), Cauchy--Schwarz applied to
the excess alone yields
\[
 \int I_q\mathbf1_{\mathcal B}\,d\mathcal M_q
 \le \frac{D^{C'}}q\mathcal M_q(\mathcal B)
    +\sqrt{\mathcal M_q(\mathcal B)}\,
                    \|(I_q-D^{C'}/q)_+\|_2 .
\]
Take \(\mathcal B=\mathcal B_{i+1,q}\) on the same field.

The first term sums to \(D^{C'} E_{i+1}\). In the second,
\(\mathcal M_q(\mathcal B)\le2\) and
\(\sum_{q\le y}1/q\le1+\log y\le D^{O(1)}\).
This is the reason the recurrence is linear in the next loss.
Bounding the whole integral by a second moment and a square root
of the event probability would not give this recursion.

\emph{Other terms.}
Pass-through labels cost at most \(E_{i+1}\).
At each prime, the direct rational and ordinary costs are
\(O(e^{-a_0H}+D^{-3B_*})\) in marked measure by
\eqref{ar:energy} and Lemma~\ref{ar:relative}. Their sum with
reciprocal weights costs only a further polynomial factor.
At exceptional numerical primes the marked mass is at most two.
Section~\ref{ar:recognition} gives \(O(P_0^{3/4})\) such primes
in an octave, costing \(O(P_0^{-1/4})\) after weighting.
Summation from \(B_A\) gives \(O(B_A^{-1/4})\). Together these
estimates prove the displayed recurrence, weakening the negative
powers to leave room for fixed factors.

\emph{Sources.}
At a main source average over the primes in a band \(J\), writing
\(\#J\) for the number of primes. The own-reference lower bound
uses \(\bar\tau_p=\rho_p V^2c_i(1)/(p\log V)\). The direct
numerical cost is the exceptional fraction
\(O(P_0^{-1/4}\log(2P_0))\), and the other direct costs use
the unmarked law. Each incoming candidate carries a unique tag
since \(p>B_R\) and its rational cofactor is \(B_R\)-smooth.

After the average its weight is at most
\(a=\max_{p\in J}1/(\#J\,\bar\tau_p)\).
The pooled child count now uses the ordinary smooth test with
reference \(c_i(q)\). The rational cofactor densities \(\rho_p\)
are mutually comparable by \eqref{ar:shift} in the rational
range. Thus
\[
 a\left(\sum_{p\in J}\frac{\rho_p}{p}\right)
        \frac{V^2}{q\log V}\,c_i(q)
   \ll\frac{c_i(q)}{q c_i(1)}\le D^{O(1)}/q .
\]
This is exactly the reference needed for the preceding excess
argument.

Pooling occurs before any moment is taken. For example
at the fifth window, with \(q\) near \(Y_1\), the logarithm
of \(V^2/(pq)\) divided by \(W\) tends to
\((2\alpha_{\rm box}-25/36-u)/(2x)<0\).
The individual doubly prescribed population could be empty.

For an auxiliary source \(p\) is fixed, and the two rational
references differ by a factor comparable to \(1/q\), by the
stronger source volume margin \(2e-R-T-s_*>0\).
When \(q=p\) the incidence is empty since the prescribed rational
root cannot be an algebraic root. These observations give the
same excess argument and prove both source assertions.
\end{proof}

\clearpage
\subsubsection*{Closing the induction on the original field}
\begin{proof}[Proof of Proposition~\ref{ar:supply}]
Put \(J_*\) equal to the total number of boxes, including a
source. It is \(O_k(\log D)\). Starting from \(E_{J_*}=0\)
and writing \(L_*=D^C\ge1\), Lemma~\ref{ar:propagate} bounds
each internal loss and the final source loss by
\[
 \bigl(D^{-3B_*/2}+e^{-aH}\bigr)\sum_{j=1}^{J_*}L_*^j
 \le J_* L_*^{J_*}\bigl(D^{-3B_*/2}+e^{-aH}\bigr)
 \le D^{-B_*}
\]
eventually. Indeed \(\log(J_* L_*^{J_*})=O_k((\log D)^2)\)
whereas \(B_*\log D\asymp(\log D)^4=o(H)\).

The expected failed fraction in each main band is bounded
before the private class draws. Markov's inequality at \(1/4\)
and the union bound over \(O(\log Y_0)\) bands leave failure
\(o(1)\) on the one main field.

For a fixed auxiliary prime the bad-set
probability may be weakened to \(D^{-1}\). With the bounded
one-slot setup error included the bound used for the pool is
\(16e^{-H}+D^{-1}\le 1/2\) eventually, uniformly in that prime.
The union bound \(B_R 2^{-n_b}=o(1)\) over targets after
independent pool draws proves simultaneous coverage.

The additional
setup loss from the derivative test is \(o(1)\) even summed over
all fields. A verified divisor at setup already wins. This uses
the original draw and so requires no assumption about the law
of a field conditioned on later acceptance.

Finally, on an ordinary good request put \(C_{\rm clean}\)
for the number of clean points. The defining thresholds give
\(C_{\rm clean}/Z\ge1/6\), hence at least \(1/8\).
The rational population is between fixed multiples of \(m\)
and the mean is comparable to \(mc\), so
\(C_{\rm clean}/|\mathcal R|\gg c\).

The raw count is at most \(32V^2/l\) by the lattice argument
of Theorem~\ref{ar:caller} (use \(l=p\) at a source).
Consequently \(Z/|\Omega|\gg\rho c/\log V\).

In the main case the losses of \(c\) and \(\rho c\) lie strictly
below the corresponding exponents of the counter table because
of the one and two copies of \(\zeta\), respectively. In the
auxiliary case both losses are at most \(s_*<c_u\).
These positive fixed margins absorb all constants and \(\log V\),
giving the specified \(\pi_{\rm alg}/4\) and \(\pi_{\rm raw}/4\).

The predicates were defined on every field before any search.
Thus a later adaptive choice of a good request retains these
deterministic counts with precisely that same field.
\end{proof}

\clearpage
\section{Finding the small part of an arbitrary cofactor}\label{ar:recognition}

Put \(t_x=\sqrt{\log x\log\log x}\),
\(h_y=\lceil\sqrt{\ell(y)\ell(\ell(y))}\rceil\) and \(z=2^{h_y}\).
Thus \(\log z\sim t_y\). The algorithm needs a complete list of
prime powers through \(y\), even when the unreported cofactor
is very large. A failed branch may return less, but every entry
is verified. We distinguish a uniform procedure from a faster one
that requires a condition on the primes to be extracted.
The two procedures and their use for partial extraction follow
\cite[Sections E.1--E.4]{keybreak2} and \cite[Section E.2]{keybreak3}.

\begin{lemma}\label{ar:extract}
Let \(b\) bound the bit lengths of the node input, the numerical arguments and the cutoffs. For integer confidence \(1\le L_c\le b\),
the all-input procedure costs at most
\(2^{h_y+\lceil1.001h_y\rceil}L_c\operatorname{poly}(b)\).
For sufficiently large \(y\) the probability of missing a required
prime power is at most \(2b\,2^{-128L_c}\).
There is a second procedure of cost
\(\exp((1.415+o(1))t_y)L_c\operatorname{poly}(b)\)
with exponentially small failure in \(L_c\) on the required clean
residuals. Its exceptional primes in \((X,2X]\) number \(O(X^{3/4})\).
\end{lemma}

\subsection{Confidence in the fixed machine}\label{ar:confidence}

For the adaptive use of bounded extraction compare
\cite[Lemma~E.11]{keybreak2}. We give the actual repetition counts
because the probability of missing a factor has to be small even
after summing over all reached screens.

The parameter \(L_c\) of Lemma~\ref{ar:extract} is an integer
repetition multiplier. The machine uses
\[
                         L_c=\ell(N)=n_b
\]
at every numerical extraction, including calls on smaller cofactors.
Here \(N\) is the input to the current factoring node. In particular,
a descent working on a norm \(a\) does not use \(\ell(a)\) in place of
\(L_c\). The same original bit length \(n_b\) is used when a report
starts a new extraction on the residual left by the first one.

\begin{center}\small
\begin{tabular}{@{}p{.28\linewidth}p{.44\linewidth}p{.21\linewidth}@{}}
\toprule
Caller & Numerical extraction & Arguments in the machine\\
\midrule
Preliminary branch
  & Genus two through \(Y_0\). The splitter may stop at the first verified
    proper divisor of \(N\).
  & \(a\le N,\ L_c=n_b\)\\
Private screen \(j\)
  & Genus two through \(\min(B_A,y_j)\), then elliptic through \(y_j\)
    on the residual.
  & \(a\le N,\ L_c=n_b\) in both passes\\
Rational, low main algebraic and auxiliary queries
  & Genus two through the cutoff \(y\) of that query.
  & \(a\le N^3,\ L_c=n_b\)\\
High main algebraic queries, including routed sources
  & Genus two through \(B_A\), then elliptic through the child cutoff
    \(y\) on the residual.
  & \(a\le N^3,\ L_c=n_b\) in both passes\\
\bottomrule
\end{tabular}
\end{center}

For a genus-two branch with extraction cutoff \(y\), the scalar
cutoff is \(2^{h_y}\). On an unresolved branch the controller
allots
\[
                 n_b\,2^{\lceil 1001h_y/1000\rceil}
\]
curve trials.

For an elliptic branch with current cofactor \(a\), it
uses scalar cutoff \(2^{\lceil7071h_y/10000\rceil}\) and allots
\[
   (\ell(a)+\ell(y)+1)^2 n_b\,
                  2^{\lceil500021213h_y/707100000\rceil}
\]
curve trials.

The elliptic triple draws three residues modulo \(a\).
For each coordinate it tries at most \(n_b^4\) fresh \(\ell(a)\)-bit
words, accepting the first below \(a\). An exhausted draw is a failed
curve trial. The bound \(n_b^4\) is the sampling limit and is distinct
from the repetition multiplier. Deterministic prime, power or divisor
returns can precede the curve trials. These are integer limits derived
from the input and cutoff.

In the general genus-two reader each
allotted packet consists of eight \(\ell(a)\)-bit words. It keeps the
first verified divisor and drains the remaining packets in that block,
without doing further curve tests after that divisor. This preserves
the prescribed unused suffix at the next call. The preliminary
splitter can stop on the first proper divisor. The fast elliptic
reader stops on the first verified divisor or on exhaustion.

Each curve trial costs its scalar-loop width times a polynomial in the
bit widths and \(n_b\). This includes counter updates, local arithmetic
and bounded rejection sampling. The extraction tree has at most
\(2\ell(a)\) nodes at which a branch can fail. The tape
implementation has polynomial overhead for saving, restoring and clearing the local state. Thus the
extra factors from \(L_c=n_b\), elliptic rejection sampling and the
branch count are polynomial in \(n_b\). The nonpolynomial factors in
the two transition bounds are respectively
\[
    2^{h_y+\lceil1001 h_y/1000\rceil},\qquad
    2^{\lceil7071h_y/10000\rceil+
       \lceil500021213h_y/707100000\rceil}.
\]
A combined report takes the sum of the two times.
Section~\ref{sec:prices} counts every visit, including a rejection.
Section~\ref{sec:uniform} includes the timer and cleanup even when
the machine interrupts a report.

\paragraph{Numerical omissions and the trial's success budget.}
The finite-word proof uses the dyadic one-branch omission bound
\(2^{-128L_c}\). Summing over the reached extraction tree gives
\(2\ell(a)2^{-128L_c}\) for a genus-two report. A combined report has
omission bound \(4\ell(a)2^{-128L_c}\) when every required prime above
the first cutoff meets the elliptic goodness condition. Condition on
the genus-two report first, and on its success apply the elliptic
estimate to the actual residual with fresh bits. An omitted required
prime in the first report is already charged to that report.
These bounds concern a required prime power left in a residual, and
apply under the corresponding hypotheses of Lemma~\ref{ar:extract}.

For the preliminary branch the bound \(2n_b2^{-128n_b}\) is at most
\(1/4\). This gives the \(3/4\) success floor used on sufficiently
large inadmissible composites.

On qualifying inputs the rational and algebraic reports each
have failure probability at most \(1/16\). For the auxiliary
genus-two report on qualifying smooth arguments the bound is
\(1/32\). The three search caps then give an exhaustion probability
of at most \(1/P_N\) on a supplied recursive request, where
\[
                      P_N=16\,2^{n_b}(n_b+1).
\]
This is a probability denominator proved from the search caps of
Appendix~\ref{sec:schedule}.

For a represented private norm the five screen omissions sum to at
most \(20n_b2^{-128n_b}\). A launch has at most \(n_b\) verified
prime-power entries, so the probability of failure on its full source list is
at most \(n_b/P_N\le1/(16\,2^{n_b})\). Condition on the class array
and then on each reached screen history to apply these estimates to
the actual factor list. Summing over the \(R_c-1\) raw private slots
gives a total probability of numerical or recursive failure bounded eventually
by
\[
 (R_c-1)\left(20n_b\,2^{-128n_b}+\frac{1}{16\,2^{n_b}}\right)
                  \le e^{-H}.
\]
Here \(\log(R_c-1)=O_k(H)\) and \(H=o(n_b)\). The bound is conditional
on a represented shared class. It is added to the row-shortage and
visit-cap errors before averaging over that shared draw.

On an
initialised covering auxiliary pool, the exhaustion risk on the
retained requests is at most \(B_R/P_N\le e^{-H}\), by summing
over their enclosing rational-prime alphabet. The machine only
visits the distinct requests from the retained rows. These losses
enter Theorem~\ref{ar:caller} before the fixed reductions giving
\(41013/(524288K_N)\).

\subsection{Smooth orders in short intervals}

Both procedures need smooth orders in short intervals. The
elliptic case is related to \cite[Proposition~E.5]{keybreak2}.
For general short-interval estimates compare
\cite[Lemma~1(i)]{drappeau} and \cite[Theorem~1.3]{younis}.
We include the count with the parity restriction needed here.

For
\(\log y\asymp t_X,\ U=\log X/\log y\), take
\(\omega=1/\log\log X\) and the least even \(j\ge U/(1-2\omega)\).
Write \(b_0=\log X/j,\ w=\omega\log y\). For primes with
\(|\log p-b_0|\le w\) put mass \(a_p=\log p/(2wp)\) at
\(\log p-b_0\). They are odd and at most \(y\).

The twisted prime sum under RH, followed by partial summation
as in \cite{lagariasSound}, gives for \(|\xi|\le X^2\)
\[
 \sum_p a_p e^{i\xi(\log p-b_0)}
 =\frac{\sin(w\xi)}{w\xi}+O(e^{-(2/5-o(1))b_0}).
\]
Indeed the shifted logarithmic derivative with the pole removed
gives error \(O(x^{3/5}\log^C(2x(2+|\xi|)))\) in the von Mangoldt
prefix. Prime powers cost \(O(\sqrt x\log^2 x)\). Divide by \(x\)
at both endpoints and integrate against \(x^{-2}\) in between.
The value at frequency zero is interpreted by continuity.

Take a cyclic mesh of circumference \(L_0=8\log X\) with
\(M=\lceil L_0X^4\rceil\) points, spacing \(\Delta=L_0/M\),
and round positions down. At frequencies \(\xi_h=2\pi h/L_0\)
with \(|h|\le M/2\) the additional error through \(X^2\)
is \(O(X^{-2})\). Denote the resulting transform by \(P_h\).

Smooth by the difference of an interval of \(m=\lfloor r/(2\Delta)\rfloor\)
points with itself, dividing its convolution by \(m\).
The Fourier weights are
\[
 H_h=\frac1{mM}\left|\sum_{a=0}^{m-1}e^{2\pi iha/M}\right|^2,
 \qquad H_0=m/M\asymp r/L_0,\quad \sum H_h=1 .
\]
The geometric sum bounds the total weight above \(X^2\) by
\(O(1/(rX^2))\). At zero displacement, the smoothed product mass
is \(\sum H_hP_h^j\). Through \(e^{c b_0}\) with fixed \(0<c<2/5\)
replacement by the sinc power costs \(o(H_0)\), since each weight
is \(\le H_0\). The real model terms are nonnegative and the zero
term is \(H_0\).

At higher frequencies through \(X^2\),
\(|P_h|^j\le X^{-c+o(1)}\). Choosing \(1/3<c<2/5\) proves a lower
bound \(H_0/2\) for \(X^{-1/3}\le r\le1/10\).

The mesh cannot wrap since \(jw=o(\log X)\), and the rounding
error \(j\Delta\) fits the remaining radius. Unique factorisation
bounds the mass per product by
\(j!((b_0+w)/(2w))^j e^r/X\). Consequently
\[
 \#\{n\in[Xe^{-r},Xe^r]: n\text{ odd and }y\text{-smooth}\}
 \ge rX\exp(-(1+o(1))U\log U).
\]

For \(r=1/(16\sqrt X)\) translate the mesh by \(a\Delta\),
\(|a\Delta|\le1\). The model terms through frequency one have
nonnegative real part and above one their total absolute value
is \(O(H_0 L_0 w^{-j})=o(H_0)\). Use \(3/8<c<2/5\).

Parseval on \emph{all} offsets bounds the mean square of the
middle frequencies by \(H_0 X^{-2c+o(1)}\), since
\(\sum H_h^2\le H_0\). Thus a fraction at most
\(X^{-2c+o(1)}/H_0\) of offsets can lose half the zero term.
Each deficient integer centre \(p\in(X,2X]\) consumes
\(\gg1/(X\Delta)\) distinct offsets with
\(Xe^{a\Delta}\in[p,p+1/2)\), for their products would lie in
\((p-\sqrt p,p+\sqrt p)\).

Hence there are \(O(X^{3/4})\)
deficient centres. In particular for
\(\alpha_E=.7071,\ \beta_E=1/(2\alpha_E)\) all other primes have
at least \(\sqrt p\exp(-(\beta_E+10^{-5})t_p)\) odd orders in that
interval smooth to \(\lceil\exp(\alpha_E t_p)\rceil\).
This is the numerical goodness required in the main field.

\subsection{Genus two and the all-input guarantee}

The genus-two procedure uses the hyperelliptic smoothness test of
Lenstra, Pila and Pomerance \cite[Theorem~1.1 and Corollary~1.2]{lpp1}.
We first count eligible orders, then relate those orders to the
models sampled by the algorithm.

At a prime \(p\) take \(X=p^2/2,\ y=e^{t_p},\
r=1/(8\sqrt p)\) in the first count and double the products.
There are at least \(p^{3/2}\exp(-(1+o(1))t_p)\) smooth orders
of valuation exactly one at 2 in
\([p^2-p^{3/2}/2,p^2+p^{3/2}/2]\). The parity constraint ensures
that a single odd scalar can distinguish two equally large fibres.

We record precisely the model count needed here. For \(p>8100\)
all but at most \(p\) integers \(m\) in this central interval
are attained by at least
\[
 \frac{p^{9/2}}{24000(\log p)^2(\log\log p)^2}
\]
squarefree quintics \(f\) over \(\mathbb F_p\), counting coefficients,
with \(C_1^2+C_2=2m+2p\), where \(C_i\) counts projective points
of \(Y^2=f(X)\) over \(\mathbb F_{p^i}\). This is the form of the
Lenstra--Pila--Pomerance theorem \cite[Thm.~1.1]{lpp2} used in
the proof.

To check the conversion to the group used by the machine,
there are \((C_1^2+C_2)/2\) rational effective divisors of degree
two, by counting unordered rational pairs and conjugate pairs.
The hyperelliptic pencil contributes \(p+1\) divisors to a single
class. Every other class contributes one by Riemann--Roch.
Equivalently one deletes conjugate pairs in Mumford reduction.
This gives \(m=(C_1^2+C_2)/2-p\).

For this paper the cited model count suffices. We describe how the
formal derivation distinguishes class counts from equation counts
and which parts of the geometry enter that derivation.

Take the polynomial
\[
 (X^2+p)^2-aX(X^2+p)+bX^2,
 \quad a\text{ odd},\quad |a|\le14\sqrt p/27,\quad
 \lceil-p/3\rceil-2p-1\le b\le\lceil-p/3\rceil .
\]
Its value at one is \((p+1)^2-a(p+1)+b\). Successive odd traces
move this interval by exactly its cardinality, covering the central
range. Exclude \(p\mid b\) and square values of
\(a^2-4b\) or \((b+4p)^2-4pa^2\).

For each trace the first square must have odd root in the interval
between the square roots at the endpoints. The second factors as
\((b+4p-d)(b+4p+d)=4pa^2\), so \(p\) divides one of the two
half-factors, leaving at most one possibility in the box.
Counting the odd roots and the two possible multiples of \(p\)
leaves room for ten further exceptional orders within the allowance
\(p\) \cite[§10]{lpp2}.

For a remaining pair the real quadratic trace order and the quartic
CM order are generated respectively by \(\pi+\bar\pi\) and
\(\pi,\bar\pi\), where \(\pi\) is a root. The polarized ideal
classes use a positive generator of the relative norm condition,
modulo changes of lattice by a principal scalar. The class number
comparison for the maximal orders gives, up to absolute factors,
the lower bound
\[
 \frac{\sqrt{|\Delta_K|/\Delta_{K^+}}}
      {\log|\Delta_K|\log\Delta_{K^+}}
\]
for the relative class number with regulator factors. It follows
by the residue formula applied to the quotient of the two zeta
functions, bounding the real quadratic residue above by the
harmonic sum through its conductor and the quartic residue below
by the zero estimate near one.

In the quartic argument a possible near-real zero descends to a
quadratic character, excluded by the stated hypotheses. Compare
\cite[Lemma~8]{stark}. The analytic calculation uses the completion
and Hadamard results in \cite{jensen,pnta}. For a cyclic quartic
the cyclotomic embedding and subfield product come from
\cite{kw,arcs}.

The order comparison
restores the ratio of the two indices via the units modulo the
conductor. In particular using only the maximal-order discriminant
and ignoring these indices need not give the required power of \(p\).

The trace discriminant is \(a^2-4b\) and the relative norm of the
discriminant of the quadratic generator is \((b+4p)^2-4pa^2\).
Thus the square root of the order discriminant ratio is
\(\sqrt{(a^2-4b)((b+4p)^2-4pa^2)}\asymp p^{3/2}\).
The conductor unit correction costs at most a constant times
\((\log\log p)^2\) in the denominator by the prime product estimate
for the distinct conductor primes \cite[§§4--6]{lpp2}.

The geometric step associates to each polarized lattice a marked
quintic. In terms of the periodic group of the lattice, the
principal polarization gives a symmetric theta divisor, translated
by a half-period to be Frobenius stable. Two translates meet in the
pair prescribed by the Abel sum, with a double point when the pair
coincides. This supplies the exceptional pencil and the singleton
fibres in the divisor count above. The six odd characteristics
are the branch points of the involution.

The trace gives an odd
number of rational points, hence a rational branch point. Sending
this branch to infinity in the degree-two quotient supplies
coordinates with poles of orders two and five. The invariant
coordinate generates the quotient, and squaring the anti-invariant
coordinate gives a degree-five polynomial with five distinct
finite branch roots. The two Frobenius counts are
\[
 C_1=p+1-a,\qquad C_2=p^2+1-a^2+2(b+2p).
\]
Substitution recovers the specified order.

The class separation
step is essential here. An isomorphism of the marked charts induces
an isometry of the polarized lattices, so different classes give
different marked orbits. This is the genus-two instance of the
polarized correspondence used in \cite{deligne,lpp2}.

On raw equations the changes \(X\mapsto uX+v,\ Y\mapsto wY\)
have group size \(p(p-1)^2\). Outside the ten reserved orders
the odd-count representatives have stabilizer of size at most
two. This last factor of order \(p^3\) converts the polarized
class estimate to the stated equation count.

For a composite \(a\) with at least two distinct prime factors,
draw eight independent \(\ell(a)\)-bit residues, rejecting a tuple
with an entry at least \(a\). Conditional on acceptance these are
uniform, independently at distinct prime components. Use them for
a monic quadratic \(u\), a linear polynomial \(v\) and a cubic \(h\),
putting \(f=uh+v^2\). Check the leading coefficient, both
discriminants and \(\operatorname{Res}(u,f)\) by gcd.

Each generic
Mumford pair on a specified quintic occurs exactly once since
\(h=(f-v^2)/u\). Excluded representatives number at most \(14p+3\).
Indeed degrees below two cost \(1+2p\), a repeated root costs
at most \(2p\) by the value and derivative equations, a rational
common root costs at most \(10p\), and a common irreducible
quadratic costs at most two.

Multiplying the order count, model
count and \(\gg p^2\) representatives and dividing by \(p^8\)
gives useful mass \(\ge\exp(-(1+o(1))t_p)\). The \(p\) exceptional
orders are negligible.

Apply the odd scalar \(\prod_{3\le l\le z}l^{\lfloor\log_l(16a^2)\rfloor}\)
over primes. It kills the odd part at a useful \(p\le y\), since
\(e^{t_p}\le z\). The two image points are the identity and a
nonidentity point of order two. Even after deletions each fibre
has at least a third of the full order.

At a second prime the
fixed computation either fails a guard or gives a fixed reduced
degree. In the first case a differing guard yields a divisor, and
in the second case at least one of the two target fibres forces
a different degree.

For the divisor representation and class-group interpretation
see \cite{mumford} and \cite[Section~4.3]{achter}. The machine
uses Cantor's operations \cite{cantor} with a check before each
division. Scale a leading coefficient \(A_0\) to one by
\(X'=A_0X,\ Y'=A_0^2Y\). For two pairs take the monic gcd
\(d=s_1u_1+s_2u_2+s_3(v_1+v_2)\) and form
\[
 U=u_1u_2/d^2,\qquad
 V=(s_1u_1v_2+s_2u_2v_1+s_3(v_1v_2+f))/d\bmod U.
\]
Multiplication of \((u_i,Y-v_i)\) and division by \(d\) gives
an ideal containing \(Y-V\) of norm \(U\), proving composition.
For degree above two replace \(U\) by the monic associate of
\((f-V^2)/U\) and reduce \(-V\) modulo it, giving degree at most
two.

Gcd checks at zero tests, divisions and inversions either
split the input or preserve all component computations. A failed
identity with nonzero residue divisible by every prime also gives
a proper gcd.

Trial-divide through \(z\) first. On any unresolved
branch containing a required prime the useful probability is then
at least \(2^{-\lceil1.0005h_y\rceil}\) eventually. The difference
\(\lceil1.001h_y\rceil-\lceil1.0005h_y\rceil\) is at least seven
for \(h_y\ge16000\). Write \(p_0=2^{-\lceil1.0005h_y\rceil}\).
With \(t=L_c2^{\lceil1.001h_y\rceil}\) trials the miss probability
is consequently at most
\[
 (1-p_0)^t\le \exp(-tp_0)\le \exp(-128L_c)\le 2^{-128L_c}.
\]
Recurse on verified splits and compress
perfect powers. At most \(2b\) branch or leaf tests and at most
\(z\operatorname{poly}(b)\) work per trial prove the first bound.

\subsection{The faster elliptic test}

For the fast gate use triples \((A,x,y')\), determining the constant
coefficient \(B=y'^2-x^3-Ax\) of a short Weierstrass curve.
For any set \(S\) of orders in
\((p+1-\sqrt p,p+1+\sqrt p)\) the number of nonsingular triples
with order in \(S\) is at least
\[
 c(|S|-2)p^2\sqrt p/\log p
\]
for an absolute \(c>0\) \cite[Prop.~1.16(a)]{lenstra87}.
Indeed each ordinary trace \(t=p+1-m\) has discriminant
\(|t^2-4p|\asymp p\). For context, the ordinary trace existence
statement is the prime-field case of \cite[Thm.~4.1]{waterhouse}.

The formal proof constructs an ordinary model by complex
multiplication, as in the prescribed-order approach
\cite{broker,elkies}. It counts quotients using explicit
isogenies \cite{velu}. For the geometry of this step see
\cite[Chapter~III, Section~3]{silverman} and
\cite[Lectures 5--7]{suthEC}.
The quadratic class number lower bound supplies weighted mass
\(\gg\sqrt p/\log p\).
A short-model orbit has \((p-1)/|\operatorname{Aut}(E)|\)
coefficient pairs, each with \(m-1\) affine marks. This explains
both powers of \(p\) in the raw triple count.

Moving the centre from \(p\) to \(p+1\) loses at most one order.
For a good target the probability of a smooth order is therefore
\(\gg e^{-(\beta_E+10^{-5})t_p}/\log p\).

Apply each prime \(r\le2^{\lceil\alpha_E h_y\rceil}\) successively
\(\lfloor\log_r(y+1+\lfloor2\sqrt y\rfloor)\rfloor\) times.
At the target prime the marked affine point first becomes infinity
at some stage \(r\).

At a second prime \(q\) choose an order prime
to \(r\) from each disjoint adjacent pair of integers near \(q+1\).
This gives \(\gg\sqrt q\) centred orders, so the triple bound supplies
probability \(\gg1/\log q\). On such a curve multiplication by \(r\)
is bijective, precluding that same first transition. A discrepancy
forces a gcd in guarded affine arithmetic \cite{lp92}.
Consequently
\[
 (\ell(a)+\ell(y)+1)^2L_c\,2^{\lceil(\beta_E+3\cdot10^{-5})h_y\rceil}
\]
trials amplify the split probability to the required confidence.

Since \(\alpha_E+\beta_E+3\cdot10^{-5}<1.415\), this proves the
second cost bound in Lemma~\ref{ar:extract}. A recursive call containing
any required prime has least prime at most the cutoff. Goodness is
required only of the primes to be extracted. Use the all-input
gate through \(\min(B_A,y)\) before a high gate, and alone at
rational, low and auxiliary cutoffs. This ensures the second
prime in the fast comparison is also large. It explains why no
hypothesis about the factorisation of a large residual is needed.

\clearpage
\section{Simultaneous separation by quadratic characters}\label{ar:probes}

The test detects nonsquares by reduction at prime ideals
\cite{adleman}. We follow the simultaneous construction of
\cite[Sections G.2--G.4]{keybreak2}, using a different estimate
for the supply of detecting primes.

The field is fixed when probes are drawn. They must work for all
later choices of rows. A bound for an independently chosen product
would be insufficient because the matrix itself contains the probes.

Fix one \(f\) and abbreviate \(K=K_f,\ d=d_f,\ A_0=a_f,\ D_0=|D_f|\).
Let \(\beta=A_0\alpha_f\), with monic polynomial
\(g(X)=A_0^{d-1}f(X/A_0)\). Write \(G_0=|\operatorname{disc}g|\),
\(X_0=\lceil\sqrt{G_0}\rceil\). Consider the group \(\mathcal H\)
of classes modulo \(K^{\times2}\) with even valuations at every
prime ideal away from \(D_0\).
\begin{lemma}
The following bounds apply simultaneously to all nonsquare classes
\([a]\in\mathcal H\) and their fields \(L=K(\sqrt a)\).
\[
 |\mathcal H|\le H_0=2^dD_0^dX_0(1+\ell(X_0))^{d-1},
 \qquad |\Delta_L|\le\Delta_0=G_0^2\,8^d D_0^d .
\]
\end{lemma}
\begin{proof}
\emph{Number of square classes.}
Halving valuations away from \(D_0\) maps \(\mathcal H\) into
the two-torsion of the ideal class group with these bad primes
inverted. The kernel consists of localised units modulo squares.
The unit theorem bounds its size by \(2^{d+d\omega(D_0)}\).
The localised class group is a quotient of the ordinary one.

By Minkowski every ordinary class has an integral representative
of norm at most \(X_0\), using \(|\Delta_K|\mid G_0\).
The prime Euler factors bound the ideal coefficients by the
\(d\)-fold divisor function, whose sum through \(X_0\) is at most
\(X_0(1+\log X_0)^{d-1}\) by repeated harmonic summation.
Combining the bounds gives
\[
 |\mathcal H|\le
 2^{d+d\omega(D_0)} X_0(1+\log X_0)^{d-1}\le H_0 ,
\]
since \(2^{\omega(D_0)}\le D_0\) and \(\log X_0\le\ell(X_0)\).

\emph{Relative discriminant.}
Locally remove a square from \(a\) so the remaining valuation
is zero or one. The quadratic order in these coordinates has
discriminant \(4a\), divisible by the relative discriminant
\(\mathfrak d_{L/K}\). Odd primes away from \(D_0\) contribute
nothing, and the odd part has norm at most \(D_0^d\).

At each prime \(\mathfrak p\) above two the exponent is at most
\(2v_{\mathfrak p}(2)+1\). The norm of the factor from \(4\) is
\(4^d\), and the product of the norms of distinct primes over two
is at most \(2^d\). The tower formula
\cite[Lectures 6 and 12]{suthNT} now gives
\[
 |\Delta_L|
 =|\Delta_K|^2\,\mathrm N_{K/\mathbb Q}\mathfrak d_{L/K}
 \le G_0^2\,8^d D_0^d .
\]
\end{proof}

For an a priori coordinate bound \(V_*\) on the field's occurrences
put \(V_{\rm n}=(1+|A_0|)^d(1+\sum_i|f_i|)(1+V_*)^d\).
This exceeds the absolute norms of \(A_0\) and every integral
numerator \(A_0a-b\beta\). Use
\[
 T=10+n_b+d+\sum_{u\in (H_0,\Delta_0,D_0,G_0,V_{\rm n},n_b+1)}
            \ell(2u),\qquad x=2^{T^8},
\]
where the sum counts entries with multiplicity. Each term in \(T\)
is polynomial in the input length by the coefficient and width
bounds and the determinant formula for the discriminant.

\begin{proposition}
For every sufficiently large input and every continued family of
fields, the bounded probe construction returns a table separating
all required classes with probability at least \(63/64\).
The work per field is \(d!\operatorname{poly}(n_b)\).
\end{proposition}
\begin{proof}
\emph{A prime estimate uniform in the field.}
For comparison, the classical effective Chebotarev approach uses
estimates such as \cite[Theorem~9.2]{lagariasOdlyzko} and
\cite[Theorem~8.2]{winckler}. Here the
zero-free region \(\Re s>31/32\) for the pole-removed Dedekind
zeta function \cite{dedekind,dzLean} yields for a number field \(E\)
\[
 |\Psi_E(y)-y|\le C(1+[E:\mathbb Q]+\log|\Delta_E|)
                      (y+1)^{127/128}+3,
 \quad
 \Psi_E(y)=\sum_{(\mathrm N\mathfrak p)^j\le y}
                  \log\mathrm N\mathfrak p .
\]
Here \(C\) is absolute, a point that matters for a varying field.
One obtains the estimate by bounding the logarithmic derivative
of \((s-1)\zeta_E(s)\) on the line \(63/64\).

The discs of radius
\(131/128\) about \(2+it\) stay inside the zero-free region and
leave a fixed inner margin at that line. The functional equation,
the Euler bound at the right edge and the strip bound for the
pole-removed function bound its logarithmic growth there by
\(O(\log|\Delta_E|+(1+[E:\mathbb Q])\log(3+|t|))\).
The Euler product at the centre also supplies a lower bound there.
The real-part bound for an analytic logarithm on the disc then
bounds its derivative on the inner disc by the same order.

In Perron inversion for \(\sum\log\mathrm N\mathfrak p\,
(y-(\mathrm N\mathfrak p)^j)_+\) the kernel
\(y^{s+1}/(s(s+1))\) makes this integrable. Moving to \(63/64\)
takes the residue \(y^2/2\) and leaves an error
\(O((1+[E:\mathbb Q]+\log|\Delta_E|)y^{1+63/64})\).
Sandwich the original increasing sum between backward and forward
differences with step \(y^{127/128}\). This gives the displayed
power saving without any further zero hypothesis on these fields.

\emph{Density of detecting primes.}
Apply the estimate at \(x\) and \(x/2\) in \(K\) and \(L\).
The errors are \(o(x)\) uniformly by the choice of \(T\).
Powers and higher residue degrees contribute
\(O(d\sqrt x\log^2 x)\). Ramified primes in question are below
the interval by the discriminant bound.

A degree-one prime of
\(K\) splitting in \(L\) gives two degree-one primes of \(L\)
and an inert prime gives none. The log weight in \(K\) is
\(x/2+o(x)\), of which \(x/4+o(x)\) is split. Since log weights
vary by a factor \(1+o(1)\), at least a third of the degree-one
primes detect each fixed nonsquare by a negative quadratic symbol.

These primes correspond to pairs consisting of a rational prime
\(l\in(x/2,x]\) and a root of \(f\bmod l\). Indeed \(l\) exceeds
\(G_0\) and \(|A_0|\), and multiplication by \(A_0\) identifies
the roots with those of \(g\). On any supported square class one
may remove an even uniformizer power before taking its symbol.

The actual occurrences are units there by \(V_{\rm n}\), so their
symbols are obtained by direct substitution. Independence of the
representative also follows directly. For integral units \(a,b\)
at the probe with \(a/b=u^2\), the element \(ub\) satisfies
\((ub)^2=ab\) and is integral by integral closure. Reducing gives
equal symbols.

\emph{Sampling prime and root pairs.}
Propose a uniform integer in the interval and a uniform index
through \(d\). Reject composites and indices beyond the ordered
list of roots. The ideal proposal has equal mass per pair and
acceptance \(\gg1/(dT^8)\). Use
\[
 k_{\rm pr}=20d\big(\ell(2H_0)+\lceil\log_2(64(n_b+1))\rceil+1\big)
\]
probes, with \(n_b^2d\,d!\,T^8(1+\ell(64k_{\rm pr}))\) proposals
per probe. The ideal union bound per field is
\(H_0(2/3)^{k_{\rm pr}}\), leaving slack after summation over the
\(n_b+1\) fields.

\emph{Finding all the roots.}
The gcd with \(X^l-X\), computed by modular powering, is the
product of the distinct linear factors. Split it with random
polynomials and quadratic symbols, the degree-one case of
Cantor--Zassenhaus \cite{cantorZassenhaus}. At two roots interpolation
gives independent uniform values, so opposite nonzero symbols occur
with probability \((l-1)^2/(2l^2)\ge2/9\).

With \(n_b^2\) attempts per node and per binary rejection draw the
probability of discrepancy is \(e^{-\Omega(n_b^2)}\) up to polynomial
factors per proposal. Couple before conditioning on acceptance,
since exhaustion can depend on the number of roots.

The logarithm
of the number of proposals is \(O_k(H)=o(n_b^2)\). All discrepancies
and cap failures together are \(o(1)\), proving the claim.
\end{proof}

\section{From a marked row to a modular square root}\label{sec:linear}
The pivot rows are independent on the high rational columns.
Every nonzero dependence therefore contains a private row.
Section~\ref{ar:descent} bounds the probability that a uniformly
marked private row can occur in such a dependence. We now fix a
feasible mark, construct a dependence containing it and recover
the modular square root.

\subsection{A sparse dependence containing the mark}
Let \(M\) be the total number of rows after adjoining the pivots,
\(C_0\) the number of used columns, and \(S\) the number of
incidences in the binary matrix \(B\). Let \(l\) read the marked
coordinate. Suppose \(l\) is nonzero on \(\ker B^t\). A uniform private
mark need not have this property. Section~\ref{ar:descent} bounds
the probability that it does, and the solver checks the returned
vector in all cases. We use the following version of the
Wiedemann method \cite{wiedemann}, adapted to a marked
coordinate as in \cite[Lemma~G.9]{keybreak2} and
\cite[Section~F.2]{keybreak3}.

\begin{lemma}\label{lem:sparse}
Given such a mark, one trial returns a binary vector in \(\ker B^t\)
with marked bit one except with probability at most \(1/(16M)\).
The number of physical transitions is at most
\[
 O\big((M^2+M(S+C_0)+1)\operatorname{poly}(\log(2+M+C_0+S))\big)
\]
for the sparse computation on the prepared occurrence list.
\end{lemma}
\begin{proof}
\emph{Random preconditioning.}
Take a field of characteristic two of size \(Q'=2^j\) with
\(j=\lceil\log_2(64M^2)\rceil\). The controller enumerates the
low \(j\) coefficients of monic degree-\(j\) polynomials in binary
order. For a candidate \(f\) it checks
\[
 \gcd(f,X^{2^i}-X)=1,\qquad 1\le i\le\lfloor j/2\rfloor .
\]
Every reducible candidate has an irreducible factor of degree
\(i\le j/2\). Such a factor divides \(X^{2^i}-X\)
\cite{gathenPanario}.
This finds an irreducible polynomial in fewer than \(128M^2\)
tests of polynomial cost in \(j\). The basis consists of powers
of the residue class of the indeterminate.

Draw independent uniform diagonal entries for matrices \(D_1,D_2\)
of orders \(M,C_0\), then a column \(v\) and a row \(u\) of length
\(M\). Thus the random packet after the mark has exactly
\((3M+C_0)j\) bits. Define \(T=D_1BD_2B^t\).

In the proof factor \(B=B_1B_2\) through a space of dimension
\(r=\operatorname{rank}B\), with both factors of rank \(r\).
Each of \(B_1^tD_1B_1\) and \(B_2D_2B_2^t\) is invertible except
with probability at most \(r/Q'\). Indeed, putting ones on the
indices of an invertible minor and zeros elsewhere gives a diagonal
direction with nonsingular image. Adding a scalar multiple of this
direction to any diagonal gives a determinant polynomial of degree
\(r\) with nonzero leading term. A uniform shift preserves uniformity,
so root counting gives the bound \cite{schwartz}.

\emph{Projection onto the kernel.}
On joint success \(\ker T=\ker B^t\) and
\(\operatorname{im}T=\operatorname{im}(D_1B_1)\) are complementary.
The assertion follows by applying \(B_1^t\) to the latter space.
It also holds for rank zero. Denote the projection onto the kernel
by \(\pi\). Then \(l(\pi v)\ne0\) except with probability \(1/Q'\).
On this event the minimal polynomial of the vector under \(T\) is
\(p_*(X)=Xq(X)\) with \(q(0)\ne0\), and
\(q(T)v=q(0)\pi v\).

\emph{Detecting the full recurrence.}
Observe \(s_i=uT^iv\), \(0\le i<2M\). If \(m=\deg p_*\), the
\(m\)-by-\(m\) Hankel matrix \((s_{i+j})_{0\le i,j<m}\) is
nonsingular except with probability at most \(m/Q'\). Indeed one
can choose a row taking values \(0,\ldots,0,1\) on the first
\(m\) independent Krylov vectors. The resulting matrix has an
antidiagonal of ones with zeros before it. The preceding
random-shift argument applies again. In particular a recurrence
of degree less than \(m\) is then impossible.

\emph{Euclidean recovery.}
To recover the forward recurrence, including its factor \(X\),
put \(P=\sum_{i<2M}s_iX^{2M-1-i}\). We have
\(p_*P=a_*X^{2M}+s\) with \(\deg s<m\).
Apply Euclidean division to \(X^{2M},P\) and stop at the first
remainder \(r'=bP-aX^{2M}\) of degree below \(M\), including zero.
The successive coefficient rows are unimodular, so \((a,b)=1\).
The degree of \(b\) equals \(2M\) minus the preceding remainder
degree, by induction on the updates. Thus \(\deg b\le M\).

Eliminating \(P\) gives
\[
 b s-p_*r'=(p_*a-ba_*)X^{2M}.
\]
The degree of the left side is less than \(2M\), whence \(b\mid p_*\).
If \(\deg b<m\), the coefficients of \(bP\) at
\(X^{2M-1-i}\), \(0\le i<m\), place the nonzero coefficient
vector of \(b\) in the Hankel kernel. Therefore the monic
normalisation of \(b\) is \(p_*\). Compare the shift-register
formulation in \cite{massey}.

\emph{Verification.}
Evaluate \(q(T)v\) by a second pass, check the kernel and mark,
and take a binary component with marked bit one. Since \(B\)
is binary, taking the component commutes with \(B^t\). The
candidate is checked directly. The total failure probability
is at most \((2r+1+m)/Q'\le1/(16M)\).

\emph{Tape cost of a matrix product.}
Sort the incidences in both directions. Use a stable
binary partition for each key bit starting at the least significant
end \cite{tal}. After \(i\) passes the records are ordered modulo
\(2^i\), with the original order on ties. This follows by induction
on the new leading bit.

To multiply, merge against the indexed input
vector, repeat its current value for repeated requests, sort the
contributions by destination and fold by XOR \cite{bender}.
A template inserts zeros at missing destinations. A reverse scan
accounts for the order of a right fold and preserves the templates.

For key width \(w\) with \(M,C_0\le2^w\), a vector record has
\(w+j+3\) cells and a support record \(2w+3\). With the markers
for the current bit, separators and end, one stable sorting pass
uses at most \(3L+3\) stack ticks on \(L\) cells. The seven-tape
product including restoration therefore uses at most
\[
 80(S+M+C_0+1)(w+j+3)^2
\]
physical transitions.
Multiplication by a diagonal entry uses the binary masks for the
images of the basis vectors. Their construction and reuse require
only polynomial work in \(j\) per entry.

\emph{Total cost.}
There are \(O(M)\) products. In the Euclidean stage the sum of the
quotient degrees telescopes. Even counting one extra coefficient
per quotient gives \(O(M)\) coefficient sweeps in total. Each sweep
touches \(O(M)\) coefficients, including the update of the second
coefficient row, and each coefficient operation has polynomial
cost in \(j\). This proves the claimed time including reversal,
division, replay and verification.
\end{proof}

\subsection{Clearing the order denominators}
We follow the denominator clearing in the public square certificate
\cite[Sections G.5--G.6]{keybreak2}. For algebraic square roots in
the number field sieve see also \cite{thome}.

Work in one selected field and write \(a=a_f,\ d=d_f\),
\(\beta=a\alpha_f\), \(g(X)=a^{d-1}f(X/a)\). The polynomial
\(g\) is monic integral. Expand all multiplicities, and for an
occurrence \(u_i-v_i\alpha_f\) write \(z_i=au_i-v_i\beta\).
If \(P_+,P_-\) denote the products of the positive and negative
integral occurrences and \(n_+,n_-\) their lengths, put
\[
 U=P_+ a^{n_-},\qquad V=P_-a^{n_+}.
\]
Then the desired field value is \(U/V\), and
\(UV=\prod_i a z_i\) has the same square class. In particular
signs on occurrences do not affect the parity calculation.

At a good prime, simplicity of the specified slope can be checked
directly. For \(t=v_i\beta,\ x=au_i\) put
\(h(X)=v_i^d g(X/v_i)\). Then
\[
 h(x)=(x-t)(h'(t)+(x-t)c)=a^{d-1}F(u_i,v_i)
\]
for integral \(c\). At any matching prime ideal the parenthesis
is a unit because \(v_i\) and \(g'(\beta)\) are units there.
This gives the valuation used by the column for that slope.
Nonmatching primes contribute zero. The column conditions and
Appendix~\ref{ar:probes} make \(UV\) a square in the field.

Let \(w^2=UV\). It is essential to clear a possible index in
\(\Z[\beta]\). The element \(w\) is integral, and for any integral
\(\gamma\) the polynomial
\[
 \sum_\sigma\sigma(\gamma)\prod_{\tau\ne\sigma}(X-\tau(\beta))
\]
has integral coefficients fixed by the Galois group of the normal
closure, hence coefficients in \(\Z\).

Evaluation at \(\beta\)
gives \(g'(\beta)\gamma\). In particular, in \(O=\Z[X]/(g)\)
there is a representative \(p\) with
\[
 p^2=(g')^2 Z_0=:\Gamma,\qquad Z_0=UV\bmod g.
\]
At \(m_0=a m_f\bmod N\) it follows that
\(p(m_0)/(g'(m_0)V(m_0))\) is a square root of the evaluated
ratio. Check the polynomial root and both denominators. A proper
gcd is a split. An invalid answer is rejected.

\subsection{Recovering the root with bounded precision}
We use conjugate interpolation to bound the coefficients
\cite[Lemma~G.5]{keybreak2}. The algorithm itself recovers the
coefficients by lifting modulo powers of two.

Put \(R_0=1+\sum_{j<d}|g_j|\), \(M_0=\sum_{j<d}|(Z_0)_j|\) and
\(B_h=d(1+M_0R_0^d)(1+R_0)^d\). Each root \(t\) of \(g\) has
\(|t|\le R_0\), and \( |p(t)/g'(t)|^2=|Z_0(t)|\).
Interpolation in the distinct roots gives
\[
 p(X)=\sum_{g(t)=0}\frac{p(t)}{g'(t)}
                 \prod_{\substack{g(t')=0\\t'\ne t}}(X-t').
\]
Thus \(B_h\) bounds every coordinate of the reduced representative,
without a loss for small distances between conjugates.

The reduction of \(g\) modulo two is irreducible and separable.
Every \(z_i\) has nonzero reduction by primitivity, oddness of
\(a\) and \(d>1\), hence \(\Gamma\) is a unit modulo two.
Enumerate the \(8^d\) triples \(w_0,y,b\) of binary coordinate
vectors. Require \(\Gamma-w_0^2\in4O\), then put
\(c=(\Gamma-w_0^2)/4\) and test
\[
 y^2+w_0y=c\bmod 2O,\qquad w_0 b=1\bmod 2O.
\]
The reductions of \(p\), \((p-w_0)/2\) and the inverse of \(w_0\)
give one such triple.

Starting at \(q=2\), replace the two variables
by the centred representatives
\[
 y'=y+b(c-y^2-w_0y),\qquad
 b'=b\bigl(2-(w_0+2y')b\bigr)\pmod {q^2O}
\]
and square \(q\). For \(v=(p-w_0)/2\) the two identities
\begin{align*}
 c-y^2-w_0y &=(v-y)(v+y+w_0),\\
 1-(w_0+2y')b'&\equiv(1-(w_0+2y')b)^2\pmod{q^2O}
\end{align*}
propagate the root and inverse conditions. Doubling the precision
until \(q>2(B_h+1)\) suffices.

Centre and verify the square of \(w_0+2y\)
in the integral order. A valid starting triple recovers the exact
root. Multiplication by the rational square root, obtained by
halving the even signed exponents and doing modular powering,
completes the public reconstruction.

If \(L\) bounds the number of selected occurrences, the coefficient
bit lengths are \(O((L+1)\operatorname{poly}(n_b))\). Indeed each
additional factor has polynomial bit size and reduction uses a
degree-\(d\) monic polynomial of polynomial height in bits.
Multiplying a long coefficient by each new short coefficient costs
linear time in its current length times a polynomial in the short
length, using shifted additions. Summing over the growing product
gives \(O((L+1)^2\operatorname{poly}(n_b))\).

A quadratic cost
in the long length at every multiplication would instead give a
cubic bound. The final products, divisions and precision doublings
are quadratic in the largest bit length up to polynomial factors.
The number of doublings is \(O(\log(2+\ell(B_h)))\) and
\(\log(8^d)=o(H)\). Since \(L\) has rate at most \(A\) and
there are at most \(n_b+1\) fields, the full cost has rate
at most \(2A\).

\section{How the tape bounds are obtained}\label{sec:tapes}
The transition counts in Proposition~\ref{prop:ontime} include the
time to locate a record. We describe the local storage first, then
the passes that read a growing archive.

\subsection{Local computation and stopping}
On a stack the current symbol is the top. A push moves left to a
blank cell, then writes. A pop clears the current cell, then moves
right. Idle and replace operations can be padded.

A fixed finite
control holds the pending operations and the next state between
the two transitions. In the random case the decision to ask for a
bit and the pending operations depend only on the original state,
the scanned symbols and, when requested, that bit. A finite program
can link subroutines by fixed assignments of distinct ports to tapes.
The link is static even when a routine is invoked many times.

Finite trees are represented in preorder, with \(1\) for a leaf and
\(0\) followed by two encodings for a pair. A local evaluator can
use linked records for closures and arguments. A computation with
at most \(c\) visits on trees of total input and exported width
\(h\) has a fresh sequential implementation costing
\(O((c+h+1)^3)\) ticks.

For clarity, allocate a bounded number of
cells of the abstract store per input symbol and per visit.
There are \(O(c+h+1)\) such records. Store references as unary
offsets, giving a whole-store length \(O((c+h+1)^2)\).

A sweep
can locate a record by consuming one tally per delimiter, copying
the addressed fields and restoring the scanned part. The same
estimate covers a push, a lookup and the restoration of a saved
return address.

Import and export require a bounded number of
visits per symbol of their trees. Clear the entire temporary store
at return. The bound applies to the actual exported tree. It would
not justify expanding every captured environment.

For a finite-prefix reader, a deterministic observer distinguishes
a complete read from a shortage. On a shortage append exactly one
fresh bit to a buffer and repeat. The bounded observer uses at most
\(10c+2\) calls and a buffer of at most \(10c+1\) bits at visit
bound \(c\).

Compare the incomplete run with the same run supplied its missing
tail. Each newly requested constructor requires a visit, with
the fixed tags for the input spine. The final buffer is precisely
the prefix up to the first completion. The controller never obtains
the rest of the random tape as an argument.

\paragraph{Cost of drawing and storing the probes.}
For probe sampling the visit bound is a polynomial in \(n_b\)
times the larger of the main and auxiliary degree factorials.
Indeed the proposal counts in Appendix~\ref{ar:probes} have this
form, and the bounded numerical routines per proposal have
polynomial cost in the input width. Stirling's estimate gives
\[
 \log(d!)/H\to\delta/3,\qquad
 \log(d_u!)/H\to\delta_u/3=A/2 .
\]
The last equality is needed before taking the fourth power.
Repeated observation costs one factor for the calls and three for
the local evaluator, giving rate \(2A\). The fixed setup preceding
it uses short data, including enumeration of \(2^{O(d+d_u)}\)
binary candidates, of rate zero.

Replaying the whole prefix for every subsequent relation would be
too expensive. The controller instead counts the probes in each
field, generates their indices and materialises the replies once.
A countdown generates the indices in decreasing order, so pushing
places them in increasing order on the receiving stack.

A single
query can rerun the computation on the saved transcript, returning
only the prime and its root. This time the transcript is present,
so one cubic bound suffices. There are polynomially many requests,
each with polynomial output width. Their total rate is \(3A/2\).
The duplicate prefix is then erased and the short table is retained.

\subsection{Frames and the private log}
At a source request let \(r,a,c\) be the remaining raw, algebraic
and candidate counters. Let \(W_0\) bound the width of a local
record, and \(R_0,A_0,C_0\) bound the work per call of
the respective kinds. Apart from separately charged child traversals
one frame admits the following bound for a fixed exponent \(j_0\):
\[
 (r+1)(W_0+2)^{j_0}+rR_0+aA_0+cC_0.
\]
To verify it, save the local record once, invoke a trial, and read
the two charge flags before its outcome. On rejection decrement
\(r\), and decrement \(a,c\) precisely for the flags that fired.
The decrease in the displayed bound is at least the cost of the trial.

Testing the outcome reads only
the header. A successful payload remains in place while the two
prefixes are discarded. An exhausted frame exits without another
trial.

Entry to a child pushes a suspended parent and reduces
the remaining rank. Returning restores that same parent. Induction
on rank and then on the residual counters sums the displayed charges
over the reached tree. The size of a live path and the number of
candidate subtrees are of rate zero by the depth argument in
Section~\ref{sec:prices}. This justifies the use of a fixed set
of tapes for arbitrarily many calls.

A numerical screen loops over short operations. For example the
genus-two call draws eight binary coordinates, builds its guarded
pair of polynomials, and makes the prescribed chain of additions.
A failed inversion is routed to the gcd test. The current point,
modulus, coordinates and loop counters have polynomial bit width.
Traversing the primes or scalar schedule is charged to the loop
bound of Lemma~\ref{ar:extract}.

The elliptic case uses the same
discipline for each bounded draw and point operation. The factor
list scan splits only on verified factors and returns prime powers
with their actual multiplicities. Its live local state includes
the remaining cofactor. It never includes the archive of previous
private trials.

There are three possible actions at a private slot. A failed or
discarded draw can advance the counter, a divisor can force an
early exit, and a retained row can advance the row count or
complete the panel. Store the observations, retained records
and private scalars on different stacks in reverse chronology.
The current slot makes no copy of the accumulated stacks.

Count the local work once per slot and each screen once per
visit. Each launch makes at most \(n_b\) prime requests.
Stopping early can only decrease these counts. Summing these inequalities
gives the screen and launch bounds in Section~\ref{sec:prices}.
At the end a single reversal per stream restores chronology,
including the original slot numbers. The endpoint comparison
uses precisely the scalars stored at those numbers.

\subsection{From the archive to the solver}
We implement the ordering passes by stable binary partition
\cite[Appendix~B.1]{tal}. Appendix~\ref{sec:linear} gives the
corresponding sparse-product bound.

Scan the retained rows for high rational primes. The field queue
processes the ordered requests while preserving the field table
and either reports a split or produces the pivot records. Pack the
private rows followed by the pivot rows.

Give a matrix index to
\emph{every} row, even if all its flags cancel. Preserve separately
the original private slot number for subsequent lookup. In a
local pass per row cancel equal flags modulo two, measure the
largest key, then sort and assign dense column ranks.

If the
maximum code width is \(d_0\) and there are \(M\) rows,
\(\ell(M)+d_0+1\) bits suffice for the temporary ranks, because
the surviving keys in one row are distinct. This constructs the
matrix of Lemma~\ref{lem:sparse} with no externally supplied
column numbering. All record widths have rate zero and the
number of records has rate at most \(A\). Thus both \(M\) and
the total incidence count have rate at most \(A\).

A matrix index addresses the retained archive, whose size has rate
\(A\). The private scalar log, by contrast, can have rate
\(A+\zeta/4+S_5\). A draw that supplies no retained row can still
leave a scalar record. Scanning that log separately for each
selected row would lose the time bound.

Instead the machine filters
the archive, sorts the selected absolute slot numbers and merges
them in strictly increasing order with one chronological scan of
the log. Apart from polynomial factors in the record widths the
merge is linear in the combined lengths. The log has rate below
\(2A\), and even quadratic work on the retained indices fits
\(2A\).

For every second selected private scalar the machine inserts
one copy of the common norm \(m\) into the product. With \(2j\)
selected slots this yields the private root \(m^j\prod h_i\).
The machine also groups and reduces the signed rational contributions.

For the field
part a descriptor carries the slot, modulus, evaluation point,
low coefficients of the monic polynomial and signed leading
coefficient. Filter the selected bodies by slot, expand the
multiplicities and multiply the streamed factors in order.
The modular accumulator survives between field calls.

There are
at most \(n_b+1\) descriptors, and a factor return can stop the
loop early. The deterministic arithmetic and the rewind costs
are covered by Appendix~\ref{sec:linear}. The final comparison
therefore receives the two roots for the same choice of rows.

In this construction the rate-zero local bounds multiply the
number of calls made. The accumulated streams appear only in
the scans where their full lengths have been allowed for.
The outer timer, the candidate checks and the stack erasure on an
interrupted run are charged even when none of the algebraic
invariants of an accepting computation hold.

\section{The theorem checked by Lean}\label{sec:interface}

The release uses Lean 4.36.0 and the pinned Mathlib sources
\cite{lean4,mathlib}. The statement to compare is
\code{OneNorm.completeFactorisation} in \code{Challenge.lean}.
It quantifies over a machine, its initial control and its elapsed
time before introducing either analytic hypothesis. Its two clauses
for time prescribe the first halt count on terminating runs and
infinity on all other runs. The witness in \code{Solution.lean}
comes from \code{verification/PaperTheorem.lean}.

The theorem \code{PaperTheorem.complete} in that file refers to
a closed controller. It asserts finiteness of its tape index,
alphabet with blank, and control state type. No integer input,
analytic hypothesis, precision or time bound occurs as a parameter
of that controller.

\paragraph{Analytic interface.}
The internal theorem \code{BitTapeSharpVerified.complete} uses
RH together with critical-strip zero location for all Dirichlet
characters and nonvanishing for \(\Re s>1/2\), with the principal
pole excluded. These are the all-character formulations in
\cite{grh,rubinstein}. To pass from the primitive formulation of
Section~\ref{sec:result}, write an imprimitive \(L\)-function
as its inducing primitive function times the omitted Euler factors.
For \(\Re s>0\),
\(\lvert\chi^*(p)p^{-s}\rvert\le p^{-\Re s}<1\), so the factors
cannot introduce a zero there.

For a principal character the
same argument reduces to \(\zeta(s)\). In the open strip this
proves the required zero location. For \(\Re s\ge1\) use the
unconditional nonvanishing theorem, with the same exception at
the pole.

Conversely restriction to primitive nonprincipal
characters is immediate. The equivalence under RH is checked by
\code{PaperTheorem.dirichletAssumptions\_iff}. The two hypotheses
are explicit arguments. No proof of either is assumed as a new
Lean axiom.

\paragraph{Input and observations.}
Each two-way tape scans one cell. A transition may write, move one
cell in either direction or stay on each tape. The control can
request one fresh fair bit. The cursor encodes how many bits have
been consumed and is invisible to the transition table.

At time
zero the input starts at its low bit and occupies exactly
\(\ell(N)\) cells. All other tapes are blank.

Each output prime
uses the same digit order, with a one before each digit and a
zero in tag position at the end. Thus the factors \(2,2,3\)
give three successive records \(10110,\ 10110,\ 11110\).
Their order is immaterial to the product. Every halt restores
the input and leaves all private tapes empty.

\paragraph{Time and expectation.}
For \(w\in\{0,1\}^{\N}\) use the product of uniform two-point
measures. Whether the first halt occurs by step \(j\) depends
only on the first \(j\) bits. The time is measurable, and the
theorem identifies its value with the first halting index on
every terminating run and with infinity on every other run.
It bounds the nonnegative extended integral before taking the
real integral. Thus converting infinity to a real value on the
exceptional null set cannot conceal an infinite mean.

The statement \code{PaperTheorem.eventualBound} gives the estimate
for every positive slack independently of the limsup notation.
The ratios are eventually nonnegative and bounded above.
The composite filter is nontrivial since it contains arbitrarily
large even composites. Its bound is \code{PaperTheorem.compositeBound}.

The proof establishes an existence and complexity statement.
Finite-control tables can be specified mathematically without
extracting an executable table. In particular the upper bound
gives neither a practical crossover point nor an estimate at a
specified finite input size.

\section{Sources of the construction and the formal proof}\label{sec:sources}

\subsection{The factoring algorithm}

The coefficient comes from the heuristic analysis of the general number
field sieve by Buhler, Lenstra and Pomerance \cite{blp}. Coppersmith
studied reuse across polynomials \cite{coppersmith}. Lee and Venkatesan
distinguish obtaining a congruence of squares from obtaining a factor
\cite[Theorems 2.1 and 2.3]{leeVenkatesan}. The distinction matters
here because the algorithm selects a dependency using public data.
The factoring-connection project and Cogentic's construction are
precedents for keeping roots private during public relation processing
\cite{nielsen,cogentic}. In particular, compare Cogentic's Definitions
4.5 and 6.1 and Lemma 4.6. Brox's parameter study \cite{brox} concerns
that line of work.

The closest algorithmic sources are the two KeyBreak manuscripts
\cite{keybreak2,keybreak3}, denoted II and III below. The following
locations identify what carries over to the present argument.
\begin{itemize}
\item II, Appendix B and III, Appendices A--B give the random field,
search boxes and rational populations. The Gaussian comparison and the
pair calculation follow the programme of II, Appendix C and III,
Sections C.1--C.2. For the lattice Gaussian principle see also
\cite[Lemma 2.8]{micciancio}. The physical cells here require their own
divided lattice and determinant estimates.
\item III, Sections D.1--D.3 analyse recursive reuse of a field.
II, Appendix E and III, Appendix E supply the two recognition procedures,
partial extraction and local search quotas. The summation over dyadic
prime bands in II, Section F.2 is important to the cost of finding a
private row. Sulmone's corrections \cite[Section 3]{sulmone} concern
admissible roots, progression spacing, inequality directions and empty
search domains. The joint calculation must also allow two parents
and a shared child.
\item The prime probes, square certificates and marked sparse solver
adapt II, Sections G.3--G.11 and III, Sections F.2 and H.1. The
auxiliary constraint in III, Lemma 7.2 survives. The two private
completions in III, Definition 7.1 account for two units of logarithmic
mass on the scale $\frac12\log N$. Here the five windows cover one
unit. The algorithm already knows the common norm and cancels it
using a parity column and the power of the common norm in the private root.
\end{itemize}

The private construction draws on factoring by ambiguous form classes
\cite{schnorrLenstra,lp92}. For reduction, genera and the ideal
classes of nonmaximal orders see Cox \cite[Sections 2, 3 and 7]{cox}.
Lagarias \cite{lagariasForms} gives complexity bounds for reduction
and composition. For division by two in quadratic class
groups and a related use of form square roots in an indefinite cycle
see \cite{bosma,bradford}. Bach and Kalai studied
sampling integers together with their factorisations
\cite{bach88,kalai}.

The proposal here uses Kalai's decreasing chain.
Charles's sampler \cite{charles} concerns ideals of bounded norm in
a fixed number field. Here rejection and reduction must give the
required class law in a varying quadratic order and preserve the
relative signs conditional on the published ideal. For related questions
of class sampling see \cite[Section 4]{seres}, and for conditional
class-number bounds compare the corrected version of \cite{lls}. Modular square
roots use the Tonelli--Shanks method \cite{tonelli,shanks}.

\subsection{Arithmetic arguments}

Hildebrand and Tenenbaum give the classical saddle point and local
estimates for smooth integers \cite{ht86,ht93}. The pertinent
comparisons are Theorems 1 and 3 of the first paper and Corollary 1.7
and Theorems 5.1--5.2 of the survey. For twisted products and prime
sums see \cite[Proposition 5.1 and Lemma 5.3]{lagariasSound} and
\cite[Theorem 13.7]{mvBook}.

Montgomery and Vaughan's large sieve and
Hilbert inequality \cite{mvSieve,mvHilbert} provide comparisons for the
separated frequency estimates. The proof derives the bounds at the
actual endpoints. In particular, it uses bounded shifts and a divisor
cover for arbitrary starting points, and counts eligible orders with
the required parity directly. Compare the alternative estimates in
\cite[Lemma 1(i)]{drappeau} and \cite[Theorem 1.3]{younis}.

The elliptic test traces back to Lenstra \cite[Proposition 1.16]{lenstra87}
and Lenstra and Pomerance \cite[Theorem 7.1]{lp92}. For ordinary traces
compare Waterhouse \cite[Theorem 4.1]{waterhouse}. The proof constructs
a curve by complex multiplication and reduction, then counts using
prime-to-characteristic quotients. Background for these steps includes
the prescribed-order construction \cite{broker,elkies}, the geometry
of isogenies \cite{silverman,suthEC} and V\'elu's formulae \cite{velu}.

Lenstra, Pila and Pomerance introduced the hyperelliptic smoothness
test \cite{lpp1}. Their second paper \cite[Theorem 1.1]{lpp2} gives
the quintic multiplicity estimate that motivates the uniform test.
Its Sections 2--4 and 8 and Deligne's description of ordinary abelian
varieties \cite{deligne} guide the lattice argument.

The formal
construction proves the needed point counts and separation for its
periodic groups and marked quintics. It does not require a general
classification theorem as a premise. For the divisor representation,
its class-group interpretation and the composition and reduction
algorithm see \cite{mumford,achter,cantor}.

The field probes use the idea of detecting nonsquares by prime
ideals \cite{adleman}. For the different and ideal norms see
\cite[Lectures 6 and 12]{suthNT}. Classical comparisons for the
prime counts and exceptional zeros are Lagarias and Odlyzko
\cite[Theorem 9.2]{lagariasOdlyzko}, Winckler
\cite[Theorem 8.2]{winckler} and Stark \cite[Lemma 8]{stark}.
The probe argument here derives a weighted estimate using the
Dedekind zero-free region described below. The quartic argument
for the genus-two count separately treats descent to a quadratic
subfield. For the algebraic square root step see Thom\'e \cite{thome}.

\subsection{Algorithms and imported proofs}

The deterministic witness search uses the Euler--Jacobi criterion
\cite{solovayStrassen}. For conditional small-witness bounds compare
\cite{miller,bach90}. The proof derives its own cutoff.

The Frobenius tests use the finite-field factorisation principles
surveyed in \cite{gathenPanario}. The probe routine uses the
equal-degree splitting method of Cantor and Zassenhaus
\cite{cantorZassenhaus} on a product of distinct linear factors.
Its repetition limit is chosen in Appendix~\ref{ar:probes}.

The sparse solver uses scalar Krylov sequences as in Wiedemann
\cite{wiedemann}. It bounds failure by polynomial root counts
\cite{schwartz} and recovers the recurrence by polynomial Euclidean
division. For shift-register synthesis compare \cite{massey}.

Tal \cite[Appendix B.1]{tal} describes stable splitting and merging on
tapes. Bender et al.\ \cite[Sections 3.2--3.3]{bender} describe sorting
entries by source and contributions by destination for sparse
products. The transition counts here include the actual head movements.

The development uses Lean 4, Mathlib and Batteries
\cite{lean4,mathlib,batteries}. The intermediate all-character
formulations follow the statements in the Alp{\"o}ge--Claude release
\cite{grh,rubinstein}. No proof of RH or Dirichlet GRH is imported.
Under RH, \texttt{PaperTheorem.dirichletAssumptions\_iff} proves the
equivalence with the primitive nonprincipal hypothesis used here.

The arithmetic proof imports the zero-free result of
Cureton and Thorner \cite[Theorem 1.1]{dedekind} through its Lean
formalisation \cite{dzLean}. Away from the pole it excludes zeros
of Dedekind zeta functions for $\Re s>31/32$. The formalisation uses
Yamaguchi's class field theory \cite{yamaguchi} and includes code
adapted from Tau Ceti, LeanPool, the Imperial College FLT project and
OpenAI \cite{tauCeti,leanPool,imperial,openaiMath}.

The completion
and analytic estimates use Ono's RiemannJensen development
\cite{jensen}, including its port of the completed zeta package
from \cite{flt}, and Prime Number Theorem and More \cite{pnta}.
For cyclic quartics the proof uses the two-power embedding from
Roblot's Kronecker--Weber development \cite{kw} and the cyclotomic
subfield factorisation from Mennillo's arcs-bound \cite{arcs}.

\clearpage
\section{From the mathematical lemmas to Lean}\label{sec:lemma-map}

The names below are searchable in the Lean sources. Where the paper
combines several estimates, we give the steps in proof order and
indicate which bound each supplies. Some asymptotic statements in the
paper summarise inequalities inside a proof.

\begingroup
\raggedright
\subsection*{The public statement and the private samples}
\reader{Theorem~\ref{thm:main} and Appendix~\ref{sec:interface}}
\decl{OneNorm.completeFactorisation} collects the full statement.
\decl{PaperTheorem.dirichletAssumptions_iff} relates the two forms of
the analytic hypotheses. Start at \decl{PaperTheorem.complete} for
the machine and correctness, \decl{PaperTheorem.eventualBound} for
the time bound and \decl{PaperTheorem.compositeBound} for its
restriction to composites.

\reader{Lemma~\ref{ar:switch}}
\decl{KalaiClassLaw.completed_class_mass} gives the class law.
\decl{KalaiCompositeHalving.actual_class_fibre_half} counts successful
choices, including early exits, in a class fibre.
\decl{MainPrivateObservedLedger.exact_trace_half} gives the half
bound for eligible arrays on any fixed public trace.

\reader{Lemma~\ref{ar:private}}
For distinct classes and the product count see
\decl{PrivateWindowPopulations.samplerClasses} and
\decl{PrivateWindowMinimum.covered}. The rich coset is obtained in
\decl{LatePrivateSourceCoverage.actual}. The successive screen bounds
are \decl{MainPrivatePrefixMass.prefix_bound} and
\decl{MainPrivatePrefixRate.uniform_rate}. The estimate for \(K_N\)
is \decl{MainPrivateGenusLimit.roughLimit}.

\reader{The bounded class sampler and screens}
See \decl{ExactClassProposalBounds.native} for the mass of a
canonical representative, \decl{BoundedClassDraw.original} for
bounded retries and \decl{ReachedPrintedClassBudget.retention}
for the array comparison. The list invariant and the final veto
are \decl{MainPrivateScreenReports.advance_exact},
\decl{MainPrivateScreenReports.launchable} and
\decl{BitPrivateBandTest.ready_iff}.

\reader{Section~\ref{ar:descent} and Theorem~\ref{ar:caller}}
\decl{RetainedPivotMarkCore.eighth} bounds the fraction of bad marks.
\decl{BitArithmeticVerifiedSources.numerical} gives the combined
lower bound \(41013/(524288K_N)\) before the global cutoff.

\reader{Proposition~\ref{prop:ontime} and Appendix~\ref{sec:tapes}}
\decl{BitTape.Pre.fits} covers the preliminary branch.
For the main branch see \decl{BitTape.PreHit.Main.Bundle.budget}
and \decl{BitTapeSharpBridgeVerified.credit}. The latter uses the
passage from the private record to the public computation in
\decl{BitTape.Private.Capture.Boot.complete} and
\decl{BitTape.Sharp.public_paid}. For the output encoding see
\decl{BitTape.Packing.spec}. The branch choice enters in
\decl{BitTape.Mix.route}.

\reader{Section~\ref{sec:uniform}}
\decl{BitTape.Panel.positive}, \decl{BitTape.Panel.selected} and
\decl{BitTape.Panel.average} give positivity, the contribution of a selected index
and the mean cap bound. The unused coins after failure are treated
in \decl{BitTape.Retry.fail_map}. See \decl{BitTape.Retry.summary}
for repeated trials, \decl{BitTape.Node.cost} for one node and
\decl{BitTape.DFS.limsup_printed} and \decl{BitTape.DFS.certify}
for the full recursion.

\clearpage
\subsection*{Probability comparisons in Theorem~\ref{ar:caller}}

\reader{Lemma~\ref{ar:localquota}. Local exhaustion}
The application to the list of source requests is in
\decl{LatePrivateSourceList.completed}. Its total omission bound
is \decl{LateSlotFailureBudget.affordable}. For pivot searches on
a reached archive see \decl{LateOpenedAuxiliaryQuota.fixed}.

\reader{Lemma~\ref{ar:adaptive}. Fixed endpoints}
For a fixed shared class and fixed public choices,
\decl{MainPrivatePostQuota.fibre} counts the full mass of replies
that give a factor directly and at least half the mass of replies
that give a certificate.
It uses \decl{KalaiPhysicalPrivateRow.adaptive_physical_success},
the same sign comparison as the fixed-trace result above.
\decl{MainPrivatePostQuota.fixed_shared_reply} therefore bounds
the success mass below by half the combined mass of these replies.

The continuation may depend on the log at the row quota.
\decl{MainPrivateEpochProbability.fresh_post} averages over its
fresh coins, applying the continuation bound only to logs that
reach the quota. For the unused suffix of a finite reader see
\decl{FairStoppedSuffix.Reader.uniform_suffix}.

\reader{Lemma~\ref{ar:rare}. Conditional losses}
\decl{LatePrivateQuota.native} bounds the shortage and the six visit
events. The functions \decl{LateEpochMargins.pre} and
\decl{LateEpochMargins.post} specify the conditional bounds.
\decl{LateEpochMargins.eventual} proves that half their product
eventually exceeds or equals \(1/4\).
\decl{LatePrivateAverage.fromReached} averages over the earlier
public choices and the shared class. \decl{LateOpenedEpochRate.actual}
applies it with the varying raw limit \decl{LatePrivateCutoffs.raw}
and counters \decl{LatePrivateCutoffs.caps}. Here \(k\) indexes
the schedule. In the fixed-trace lemma the same letter denotes
any exponent \(b\) with \(\operatorname{cap}(N)\le 2^b\).
\decl{KalaiOuterAcceptance.scale_covers} supplies this bound
independently of the schedule.

\reader{Lemma~\ref{ar:setup}. Field and probe choices}
See \decl{LateOriginalSetupFloor.actual} for the setup probability
and \decl{LateOpenedProbeMask.usableFloor} for the average over
probes. The two enter \decl{BitAbsoluteSeededSuccess.setupContribution}.

\reader{Lemma~\ref{ar:packet}. Finite proposals}
\decl{OriginalRationalFieldDraw.finiteLaw} identifies the law on
success. \decl{OriginalRationalFieldCap.single} bounds one pair's
failure. The product estimate \decl{LatePacketSurvival.original}
gives \decl{LateSharpPacketRate.live}. For the stopped calculation
see \decl{LateStoppedFactorRate.attached} and
\decl{BitAbsoluteSeededSuccess.packet}.

\reader{Lemma~\ref{ar:literal}. Actual public return}
\decl{BitEpochSuccessFibre.row_price} compares successful replies.
\decl{BitEpochSuccessFibre.rows_bound} averages the literal
calculation over compatible classes at fixed endpoints.
\decl{BitEpochSuccessDisintegration.shared} includes early exits.
\decl{BitEpochSuccessBit.numeric} supplies the half factor for the
calculation on encoded classes.

\reader{Lemma~\ref{ar:bounded}. Adaptive requests}
The induction in \decl{AdaptiveClassDraw.lower} is applied with
\decl{ReachedPrintedClassBudget.retention} in
\decl{BitEpochSuccessContinuation.good_lower}. This gives
\(3/8\) of the comparison mass. \decl{BitSeededSuccess.lower}
passes to one finite word.

\clearpage
\subsection*{The numerical schedule and shared fields}
\reader{Appendix~\ref{sec:schedule}}
For the margins and the decrease to a child see
\decl{NativeLateMainSchedule.interior},
\decl{LateAuxiliarySchedule.reserve} and
\decl{LateAuxiliarySchedule.physicalDrop}. The two cutoff rates are
\decl{LatePrivateCutoffs.counter_limit} and
\decl{LatePrivateCutoffs.raw_limit}. Follow
\decl{PrintedScheduleCoefficient.upper} and
\decl{PrintedScheduleCoefficient.endpoint} for the limiting
coefficient and \decl{BitYCutoff.f_limit} for the integer deadline.

\reader{Rational populations in Appendix~\ref{ar:counts}}
The passage from ratios to products and the prime large sieve are
\decl{NativeWeightedRationalEnergy.markedRatioToProduct} and
\decl{PrimeSieve.primeLargeSieve}. The resulting energy estimate
and its sampled version are
\decl{NativeWeightedRationalSieve.originalEnergy} and
\decl{RationalSampling.sampledEnergy}. For a single short interval
see \decl{SmoothShortSieve.numeratorShort} and
\decl{ShortFormula.ratio}.

\reader{Lemmas~\ref{ar:mesh} and~\ref{ar:pattern}}
The room for the progression estimates enters via
\decl{NativeLateMainSchedule.interior} and
\decl{LateAuxiliarySchedule.reserve}. See
\decl{SmoothShortSieve.numeratorShort} and
\decl{ShortFormula.ratio} for the finite sieve estimates and
\decl{PhasePooling.proxyTransfer} for the proxy in a given phase.

\reader{Lemmas~\ref{ar:project} and~\ref{ar:progression}}
For the projection in~\eqref{ar:projection} and its error terms
use \decl{DeterminantTransfer.periodEnergy} and
\decl{PhysicalDeterminantPrices.physical}. The central progression
bound is assembled in \decl{PhysicalCentralRows.fromGRH}.

\reader{Lemma~\ref{ar:angle} and the second moment}
Follow the positive estimate in \decl{PhysicalPositiveLaw.fromCentral}
and the near-angle count in \decl{LateInternalNearBounds.actual}.
The combination appears in \decl{PhysicalAllAngle.fromRH}.

\reader{Lemma~\ref{ar:relative}, tail probabilities}
The failure event is \decl{FiniteRealizedTail.failure}. The bounds
for a main source, an internal search and an auxiliary search are,
respectively, \decl{NativeLateMainOwnRealizedTail.original},
\decl{LateInternalRealizedTail.original} and
\decl{LateAuxiliaryRealizedTail.allRows}.

\reader{Lemma~\ref{ar:propagate} and Proposition~\ref{ar:supply}}
For the cost of failed children see
\decl{LateInternalOriginalDebit.all},
\decl{LateRecursiveTreePrice.cumulative} and
\decl{LateMainSourceDebit.original}. The average over source primes
is \decl{LateMainSourceIncidence.averaged}. The simultaneous band
estimate is \decl{LateMainSourceAllOctaves.actual}. In the proof of
\decl{LateAuxiliaryPoolSupply.oneSlot} the two error terms sum to
at most \(16\exp(-H)+D^{-1}\). Its conclusion retains the weaker
bound \(1/2\) used in \decl{LateAuxiliaryPoolSupply.cover}.

\clearpage
\subsection*{Extraction, probes and the sparse solve}
\reader{Lemma~\ref{ar:extract} and the elliptic test}
The genus-two input and point count are
\decl{BitGenusCM.CM.jacobian_input} and
\decl{BitGenusVerifiedHandoff.pointCount}. See
\decl{GuardedCantorRecognition.branchStageBudget} for the work and
\decl{SmallFactorTreeGuarantee.allInputs} for the whole tree.
\decl{MainExecutedRationalGate.allReports} specialises the tree
estimate to failure probability at most \(1/16\) for a rational report.
For the elliptic family follow \decl{BitEllipticCMTrace.existence}
and \decl{BitVeluFamilyCompositeSource.target}. The exceptional
primes and the failure bound on the remaining inputs are treated in
\decl{NumericalPrimeBands.octave} and
\decl{FastEllipticTargetBranch.cleanBranchFailure}.

\reader{The confidence budget}
For the counts see \decl{SmallPart.trials},
\decl{FastEllipticSchedule.width} and \decl{FastEllipticSchedule.trials}.
The probability comparisons use \decl{LatePrivateReports.jointPrice},
\decl{LatePrivateSourceList.completed},
\decl{LateSlotFailureBudget.affordable} and
\decl{LateOpenedAuxiliaryQuota.reported}.

\reader{Appendix~\ref{ar:probes}}
The two bounds of the lemma are
\decl{ProbeGlobalDiscriminant.printed_class_bound} and
\decl{ProbePolynomialDiscriminant.supported_quadratic_discriminant_bound}.
For the proposition see \decl{BitArithmeticVerifiedSources.region}
and \decl{BitArithmeticVerifiedSources.weighted} for the prime
estimate, \decl{LateUniformPhysicalProbes.actual} for simultaneous
separation and \decl{BitYProbeCount.price_poly} for the work.

\reader{Lemma~\ref{lem:sparse} and reconstruction}
\decl{SparseForwardRecovery.exact_recovery} gives the algebraic
recovery step. See \decl{SparseFiniteSolver.printed_price} for
the failure bound over field elements and \decl{BitTape.Law.raw_failure}
for the corresponding count on binary words. See \decl{BitTape.Pipeline.physical} and
\decl{BitTape.Pipeline.priced} for the run and its cost. For clearing
denominators, lifting and comparing signs see
\decl{FieldReconstruction.certificate},
\decl{HenselCertificate.reconstruct} and
\decl{LiteralPublicFieldRoot.answer_reference}.
\par\endgroup

\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\begingroup
\linespread{1.10}\small\raggedright
\let\origthebibliography\thebibliography
\renewcommand{\thebibliography}[1]{\origthebibliography{#1}\setlength{\itemsep}{4pt}\setlength{\parsep}{0pt}}
\bibliographystyle{plain}
\bibliography{CompleteFactorisation20261216}
\endgroup
\clearpage
\section*{Author's note on the experiment}
\phantomsection
\addcontentsline{toc}{section}{Author's note on the experiment}
This has been as much an experiment in finding the limits of AI tools as it has
been a mathematical endeavour for me. I am a software engineer, and my last
exposure to university-level mathematics was 25 years ago. I have never
conducted academic research, and I have never published a paper.

When I started on this experiment, a large part of my goal was to see if someone
with effectively high-school level maths could ``vibe'' a significant mathematical
result without themselves understanding the maths in detail. While I
directed the process, my mathematical understanding does not extend to, and has
never extended to this level.

It is noteworthy that this work was entirely achieved using the spare capacity
from my \$200 per month OpenAI subscription, that I primarily use for work.

So above all, this is a testament to the incredible power of the AI toolset
that is now available to those interested in and capable of making use of it.

\end{document}